\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The boundary of the convex core of anti-de Sitter spacetimes with particles and of quasi-Fuchsian manifolds},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\AdS}{\mathrm{AdS}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Teich}{\mathcal{T}}
\newcommand{\ML}{\mathcal{ML}}
\newcommand{\Bend}{\mathcal{B}}
\newcommand{\Fill}{\mathcal{F}}
\newcommand{\Conn}{\mathcal{C}}
\newcommand{\Coll}{\mathcal{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ang}[2]{\langle #1,#2\rangle}
\newcommand{\uS}{\widetilde S}

\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\dist}{dist}

\title[Convex cores of anti-de Sitter spacetimes]{The boundary of the convex core of anti-de Sitter spacetimes with particles and of quasi-Fuchsian manifolds}
\author{Tejasvi Singh Tomar}
\date{}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
We study globally hyperbolic maximal compact anti-de Sitter spacetimes of dimension $2+1$, possibly with particles, that is, cone singularities of angle less than $\pi$ along timelike lines. Every pair of hyperbolic metrics on the boundary of the convex core is realized by exactly one spacetime, and so is every pair of bending laminations that fill the surface. A metric $m$ on one boundary component and a bending lamination $l$ on the other one are realized if and only if $i(l,\nu)<L_\nu(m)$ for all measured laminations $\nu\neq0$, and then by exactly one spacetime. Without particles, these are questions of Mess, and the statement for pairs of laminations is due to Prosanov, Schlenker and Smith. The main step shows that $1$ and $-1$ are not eigenvalues of the differential of a composition of two non-trivial left earthquakes at a fixed point. We deduce from a theorem of Dular and Schlenker that a marked quasi-Fuchsian manifold of a closed surface is determined by the metric on one side of the convex core together with either the bending lamination or the conformal structure at infinity on the other side. These are questions of Mess as well, and the first one was asked again by Mesbah.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The two boundary components}\label{sec:questions}
Let $S$ be a closed oriented surface of genus $g$ and let $P=\{p_1,\dots,p_n\}\subset S$, $n\ge0$. We consider spacetimes of dimension $2+1$ and constant curvature $-1$, called anti-de Sitter spacetimes, that are homeomorphic to $S\times\R$ and have cone singularities of angles $\theta_1,\dots,\theta_n\in(0,\pi)$ along the timelike lines $\{p_i\}\times\R$. The singular lines model massive point particles. As in the work of Bonsante and Schlenker~\cite{BS09}, the spacetimes are globally hyperbolic, maximal and compact, and they contain a locally convex Cauchy surface that is orthogonal to the particles.

The two parts of the holonomy of such a spacetime $M$ define a left and a right hyperbolic metric on $S$ with cone points of angle $\theta_i$ at $p_i$. Let $\Teich$ be the Teichm\"uller space of these metrics. Mess~\cite{Mes07} proved for $n=0$, and Bonsante and Schlenker~\cite{BS09} for angles in $(0,\pi)$, that the marked spacetimes are parametrized by the pairs $(x,y)\in\Teich\times\Teich$ of the left and the right metric. If $x=y$, the spacetime is called Fuchsian.

Every spacetime $M$ contains a smallest convex subset, its convex core. For a Fuchsian spacetime it is a totally geodesic surface. In all other cases its boundary consists of a future and a past component, which are orthogonal to the particles. They carry hyperbolic metrics $m_+,m_-\in\Teich$, and they are bent along measured geodesic laminations $l$ and $\mu$, respectively. For $n=0$ Mess~\cite{Mes07} asked whether $M$ is determined by the metrics $m_+$ and $m_-$, and whether it is determined by the laminations $l$ and $\mu$. In the presence of particles both questions were asked in~\cite[Sec.~3.3]{BBD12}. We prove that the answer to both of them is positive. We then treat the pair that consists of the metric on one side and the lamination on the other side.

Two measured laminations $l$ and $\mu$ of $S\setminus P$ \emph{fill} $S$ if $i(\nu,l)+i(\nu,\mu)>0$ for every non-zero measured lamination $\nu$ of $S\setminus P$, where $i$ is the intersection number. It is not enough to test this for closed curves $\nu$: if $l=\mu$ is a minimal lamination that meets every closed curve, then $l$ and $\mu$ do not fill $S$ in this sense, and they are not the bending laminations of a spacetime. We assume throughout that $\dim\Teich=6g-6+2n\ge2$. The torus without cone points carries no hyperbolic metric and is excluded. For the sphere with three cone points the dimension is zero, there is at most one spacetime for given angles, and it is Fuchsian.

\begin{theorem}\label{thm:introA}
The map that sends a marked spacetime with particles to the pair $(m_+,m_-)$ of metrics on the boundary of its convex core is a homeomorphism from $\Teich\times\Teich$ onto itself. It is of class $C^1$, and it restricts to a $C^1$ diffeomorphism of the complement of the diagonal onto itself.
\end{theorem}

\begin{theorem}\label{thm:introB}
The map that sends a marked spacetime with particles to the pair $(l,\mu)$ of its bending laminations is a homeomorphism from the space of non-Fuchsian spacetimes onto the space of pairs of measured laminations of $S\setminus P$ that fill $S$.
\end{theorem}

For $z\in\Teich$ and $\nu\in\ML$ let $L_\nu(z)$ be the length of $\nu$ in the metric $z$, where $\ML$ is the space of measured laminations of $S\setminus P$.

\begin{theorem}\label{thm:introE}
Let $z\in\Teich$ and $l\in\ML$. There is a spacetime with particles for which $z$ is the metric on the past boundary component of the convex core and $l$ is the bending lamination of the future one if and only if
\begin{equation}\label{eq:introK}
i(l,\nu)<L_\nu(z)\qquad\text{for all }\nu\in\ML\setminus\{0\}.
\end{equation}
In this case it is unique, and it depends continuously on $(z,l)$. The same holds with the roles of past and future exchanged.
\end{theorem}

We describe what was known. For $n=0$ the existence of a spacetime with given metrics is due to Diallo~\cite{Dia13}, and the existence of a spacetime with given bending laminations is due to Bonsante and Schlenker~\cite{BS12}. They also state the existence for the bending laminations with particles of angle less than $\pi$; see~\cite[Thms.~1.10 and~1.11 and Sec.~6.3]{BS12}. For the metrics with particles existence is proved in~\cite[Thm.~2]{TomP}. Without particles, Theorem~\ref{thm:introB} was proved by Prosanov, Schlenker and Smith~\cite[Thm.~1.1.7]{PSS26}, and we give a different proof. Theorem~\ref{thm:introA} is then contained in~\cite{TomK}, where the uniqueness theorem of~\cite{PSS26} is used. The proof in this paper does not depend on it. If $\theta_i=2\pi/k_i$ with integers $k_i\ge3$, both theorems also follow from the case $n=0$: the hyperbolic orbifold $S$ has a finite regular cover by a closed surface, and by the uniqueness on the cover a spacetime whose data are invariant under the deck group is itself invariant.

For $n=0$ Mess~\cite[end of Sec.~7]{Mes07} asked whether a spacetime is determined by the metric on one side of the convex core and the bending lamination on the other side. Mesbah asked in his thesis~\cite[Question~3.2.23]{MesT} whether for every hyperbolic metric and every measured lamination there is a unique spacetime with this metric and this bending lamination on the two sides of the convex core. Theorem~\ref{thm:introE} answers both questions: the spacetime is unique, and it exists exactly under the condition~\eqref{eq:introK}. Fillastre and Smith~\cite{FS16} consider parametrizations of spaces of spacetimes by pairs of such data in a general setting. The weaker inequality $i(l,\nu)\le L_\nu(z)$ was known in this case, by results of Bonsante, Mondello and Schlenker~\cite{BMS15} and of Belraouti~\cite{Bel15}; see Section~\ref{sec:mixedstatement}. A datum on the convex core or on a convex surface can also be combined with the left metric $x$. For smooth convex surfaces this was done by Chen and Schlenker~\cite{CS24}, and for polyhedral ones by Prosanov~\cite{Pro25}. For quasi-Fuchsian manifolds the metric on one side and the lamination on the other side were studied by Lecuire~\cite{Lec06} and by Mesbah~\cite{Mes23}.

\subsection{Quasi-Fuchsian manifolds}\label{sec:introhyperbolic}
Let $S$ be closed of genus at least two. The convex core of a quasi-Fuchsian hyperbolic manifold homeomorphic to $S\times\R$ has the boundary metrics $m_\pm\in\Teich$ and the bending laminations $b_\pm$, and the ends have conformal structures $c_\pm\in\Teich$ at infinity. We consider these manifolds up to isometries isotopic to the identity. Mess~\cite[end of Sec.~7]{Mes07} asked whether the manifold is determined by $m_-$ and $b_+$, by $c_-$ and $m_+$, and by $c_-$ and $b_+$. Mesbah asked the first and the third question again~\cite[Questions~0.2 and~0.3]{Mes23}. Chen and Schlenker~\cite[Thm.~1.5]{CS22} proved that all pairs $(c_-,m_+)$ occur and left uniqueness open. Dular and Schlenker proved recently that the differential of the map $(m_+,m_-)$ is injective at every quasi-Fuchsian manifold that is not Fuchsian~\cite[Thm.~1.2]{DS26}. We deduce the following theorem from their result.

\begin{theorem}\label{thm:introF}
A quasi-Fuchsian manifold is determined by the pair $(m_-,b_+)$, and it is determined by the pair $(c_-,m_+)$. The two maps are homeomorphisms from the space of quasi-Fuchsian manifolds onto $\Teich\times\ML_{<\pi}$ and onto $\Teich\times\Teich$, respectively, where $\ML_{<\pi}$ is the set of measured laminations in which every closed leaf has weight less than $\pi$. At a manifold that is not Fuchsian no non-zero infinitesimal deformation preserves one of the pairs $(m_-,b_+)$, $(c_-,m_+)$ and $(c_-,b_+)$ to first order.
\end{theorem}

That the images are as stated was known by~\cite{Lec06,Mes23} and~\cite{CS22}. That a quasi-Fuchsian manifold is determined by $(c_-,b_+)$ is a theorem of Dular~\cite[Thm.~6.1]{Dul25}, which answers the third question. If $b_+$ is supported on simple closed curves, it is due to Lecuire~\cite[Lemma~2.2]{Lec06}. A more detailed statement is Theorem~\ref{thm:hyperbolic}.

\subsection{Earthquakes and infinitesimal rigidity}\label{sec:introrigidity}
Theorems~\ref{thm:introA} and~\ref{thm:introB} are statements on earthquakes. Let $E_L^l\colon\Teich\to\Teich$ be the left earthquake along $l$ and $E_R^l$ its inverse. Bonsante and Schlenker~\cite{BS09} proved that any two points of $\Teich$ are joined by a unique left and by a unique right earthquake. If $M=(x,y)$ has the metrics $m_\pm$ and the laminations $l$ and $\mu$, then $m_+$ and $m_-$ are the midpoints of the two earthquake paths between $x$ and $y$, and
\[
y=E_R^{2l}(x)=E_L^{2\mu}(x).
\]
Thus $x$ is a fixed point of $E_L^{2l}\circ E_L^{2\mu}$. The following theorem is the main step in their proofs.

\begin{theorem}\label{thm:introC}
Let $l$ and $\mu$ be measured laminations of $S\setminus P$ that are not both zero, and let $x\in\Teich$ be a fixed point of $E_L^l\circ E_L^\mu$. Then $l$ and $\mu$ fill $S$, and $1$ is not an eigenvalue of the differential of $E_L^l\circ E_L^\mu$ at $x$.
\end{theorem}

It follows that no infinitesimal deformation of a non-Fuchsian spacetime preserves the two metrics or the two bending laminations; see Proposition~\ref{prop:C1} and Corollary~\ref{cor:local}. Theorem~\ref{thm:introB} shows moreover that $E_L^l\circ E_L^\mu$ has exactly one fixed point if $l$ and $\mu$ fill $S$ (Corollary~\ref{cor:onefixed}). Theorem~\ref{thm:introA} says that the map from $(x,y)$ to the two midpoints is a homeomorphism (Corollary~\ref{cor:midpoints}). Questions~3.2 and~3.4 in~\cite{BBD12} ask for these two statements when $S$ has no cone points, and they were answered in~\cite[Cor.~1.1.9]{PSS26} and~\cite[Cor.~1.4]{TomK}, respectively. The corresponding step for Theorem~\ref{thm:introE} is Theorem~\ref{thm:mixeduniqueness}: also $-1$ is not an eigenvalue of this differential, and all its eigenvalues lie on the unit circle. The case $P=\emptyset$ of Theorem~\ref{thm:introC} is contained in~\cite[Thm.~1.2 and Cor.~1.4]{TomK}, where the uniqueness theorem of~\cite{PSS26} enters into the proof.

The proof of Theorem~\ref{thm:introC} contains a monotonicity property. Suppose that the past bending lamination is $\mu=\sum S_ic_i$ with a pants decomposition $c$, and let $L_i$ be the length of $c_i$ on the past boundary. If the future lamination $l$ is fixed and $\mu$ varies among the laminations supported on $c$, then
\begin{equation}\label{eq:intromonotone}
\sum_idL_i\,dS_i<0
\end{equation}
under a condition on $l$ and $c$ that holds for a dense set of pairs; see Corollary~\ref{cor:monotone}. If the bending angles increase, the edges become shorter in this sense. Choi and Series~\cite{ChS06} proved a statement of this type for hyperbolic $3$-manifolds.

The last result is quantitative. Let $\chi(S,\theta)=2-2g-\sum(1-\theta_i/2\pi)$, and let $v_0=\min_i\mathrm{arccosh}(1/\sin(\theta_i/2))$, or $v_0=\infty$ if $n=0$.

\begin{theorem}\label{thm:introD}
Let $l$ and $\mu$ be the bending laminations of the spacetime $(x,y)$, and let $L$ be the length of $l$ or that of $\mu$ in the metric $x$. Then
\[
i(l,\mu)\ge c\,L\min(1,\beta L),\qquad c=\frac r{32},\quad\beta=\frac r{-64\pi\chi(S,\theta)},\quad r=\min\Bigl(\frac{v_0}4,\frac14\Bigr).
\]
\end{theorem}

Bonsante and Schlenker~\cite[Prop.~4.1]{BS12} proved such an estimate for closed surfaces, with constants that are not explicit. In the presence of particles the constants depend only on the angles and on $\chi(S,\theta)$. The angles are less than $\pi$ in this paper because the geometry of the convex core and of simple geodesics that we use has been established in this case.

\subsection{Idea of the proof}\label{sec:idea}
We explain the proof of Theorem~\ref{thm:introC}. The space $\Teich$ carries a symplectic form for which the earthquake flow along $l$ is the Hamiltonian flow of the length function $L_l$. Let $x$ be a fixed point of $E_L^{2l}\circ E_L^{2\mu}$ and let $y=E_L^{2\mu}(x)$. We ask whether a tangent vector can return to itself if it is carried from $x$ to $y$ by the earthquake along $\mu$ and back to $x$ by the one along $l$.

Suppose first that $\mu$ is supported on a pants decomposition $c$. There are coordinates of $\Teich$ of the form $(\ell,t)$, where $\ell_i$ is the length of $c_i$ and the twist along $c_i$ is the translation of $t_i$, in which all length functions are convex and the symplectic form is constant. They are the shear coordinates of a lamination with finitely many leaves that contains $c$. In these coordinates the earthquake along $\mu$ is a translation, and it does not change tangent vectors. A returning vector would therefore be a periodic solution of the linearized flow of the convex function $L_l$, seen as a system of classical mechanics with the position $\ell$ and the momentum $-t$. By convexity the action functional of this system is negative on every non-zero constant path. If the system has no conjugate points, a solution with equal ends minimizes the action among all paths with these ends, and in particular its action is at most that of the constant path. Its action is thus negative, and this means that the momentum at the end differs from the one at the beginning, by an amount whose sign is known. Hence no vector returns. The same computation proves~\eqref{eq:intromonotone}.

A conjugate point would be a combination of twists along the curves $c_i$ that is carried by the earthquake along $l$ to another combination of such twists. To exclude it we let $l$ be supported on a pants decomposition $a$ as well and follow the space spanned by the twist vectors of $c$ along the whole earthquake path of $l$. This is a path of Lagrangian subspaces, and by convexity it always turns in the same direction. In the coordinates of $a$ its limits for time $\pm\infty$ can be computed from the leading terms of traces. The relative position of the two limits is given by the concavity of a function of the edge lengths of right-angled hexagons and of similar polygons with cone points. For hexagons this concavity is a result of Luo~\cite{Luo07}. A count of intersections then leaves no room for a conjugate point.

General laminations are limits of pairs of this kind. Rigidity could be lost in the limit, since the pants decompositions become more and more complicated and their coordinates degenerate. We compare the flat connections that belong to these coordinates. The convexity of all length functions at once bounds these connections, and a compactness argument bounds the Hessians of the lengths from below, both independently of the pants decomposition. If $1$ were an eigenvalue in the limit, then the eigenvalue would pass through $1$ with a definite speed when the length of the earthquake along $l$ is varied, and it would do so already for the approximating pairs. This has been excluded for all lengths.

Theorem~\ref{thm:introA} follows from Theorem~\ref{thm:introC} by a covering argument. If $\dim\Teich=2$, the complement of the diagonal is not simply connected, and we compute the degree near the diagonal. Theorem~\ref{thm:introB} is proved in the same way, where the number of sheets is found by looking at small laminations. The covering arguments require that the two maps are proper. For the metrics we use the results of~\cite{Dia13,TomP}, whose proofs take place in the spacetime. For the laminations we use Theorem~\ref{thm:introD}, which is proved by comparing the two boundary components of the convex core. The other arguments for these two theorems concern the surface and its Teichm\"uller space, together with the results of~\cite{BS09} on earthquakes. In particular, we prove on the surface that $l$ and $\mu$ fill $S$, by following the endpoints of one geodesic (Proposition~\ref{prop:fill}).

For Theorem~\ref{thm:introE} we have to exclude the eigenvalue $-1$. If $l$ and $\mu$ are supported on pants decompositions as above, then we prove the statement for the earthquake along $l$ with any starting point and any length. In this form it can be deformed. We let the starting point tend to $-\infty$ on the earthquake path of $l$, where the coordinates of $a$ and of $c$ are related by a linear map up to an exponentially small error. The two limits for $\pm\infty$ differ by the matrix $K_+-K_-$ that occurs in the count of intersections, and its positivity shows that $-1$ does not occur if one starts at $-\infty$. A comparison of Maslov indices then gives the statement for all starting points. That the condition~\eqref{eq:introK} is necessary is shown in the spacetime. The length of $\nu$ decreases strictly along the surfaces of constant curvature in the past of the convex core, and its limit is at least $i(l,\nu)$. Theorem~\ref{thm:introE} then follows by a covering argument, since the condition defines a contractible set.

The proof of Theorem~\ref{thm:introF} is different and uses the complex structure of the space of quasi-Fuchsian manifolds. We consider a quadratic form on its tangent space that pairs the variations of the metrics with those of the bending laminations. By the theorem of Dular and Schlenker it is non-degenerate outside the Fuchsian locus, and at suitable points close to this locus we compute that it is definite. It is therefore definite everywhere outside this locus, whereas it vanishes on every deformation that preserves $m_-$ and $b_+$. For the pairs that contain $c_-$ we use in addition that the part of the form that belongs to one end is positive on the deformations that preserve the conformal structure of this end. The global statement follows by approximation with surfaces of constant curvature, as in~\cite{DS24,DS26}.

\subsection{Related work}\label{sec:related}
The questions of Mess are analogous to conjectures of Thurston on quasi-Fuchsian hyperbolic manifolds. Dular and Schlenker proved that a convex co-compact hyperbolic manifold is determined by the bending lamination of its convex core, if it is not Fuchsian~\cite{DS24}, and by the metric on the boundary of the convex core~\cite{DS26}. The existence results are due to Bonahon and Otal~\cite{BO04} and to Labourie~\cite{Lab92}, and we refer to~\cite{DS24,DS26} for the history. Dular~\cite{Dul26} extended the result on the bending lamination to geometrically finite manifolds. For quasi-Fuchsian manifolds with particles, Lecuire and Schlenker~\cite{LS14} proved existence for both problems, and uniqueness for bending laminations that are supported on closed curves; they ask for uniqueness in general in~\cite[Sec.~7.1]{LS14}.

In the flat case a spacetime corresponds to a tangent vector of Teichm\"uller space, and the pair of laminations determines it because the sum of two length functions has a unique critical point. This is proved in~\cite[Thm.~1.12 and Appendix~B]{BS12} for closed surfaces, with the result of Kerckhoff~\cite{Ker92} on the critical point, and by Rosmondi~\cite{Ros17} for surfaces with geodesic boundary, if the lengths of the boundary curves are prescribed. The thesis~\cite{RosT} treats the bending laminations of anti-de Sitter spacetimes for surfaces with geodesic boundary, again with prescribed boundary lengths, with existence for all filling pairs that satisfy a necessary condition at the boundary and uniqueness for small laminations.

The convexity of length functions along earthquakes is due to Kerckhoff~\cite{Ker83,Ker92}. In shear coordinates it was proved by Bestvina, Bromberg, Fujiwara and Souto~\cite{BBFS13} for laminations with finitely many leaves and by Th\'eret~\cite{The14} for all maximal laminations of closed surfaces. That the Weil--Petersson form is constant in shear coordinates is a theorem of S\"ozen and Bonahon~\cite{SB01} for closed surfaces.

\subsection{Organization}\label{sec:organization}
Sections~\ref{sec:surfaces} and~\ref{sec:form} contain the facts on surfaces with cone points, earthquakes and spacetimes that we use. In Section~\ref{sec:filling} we show that the bending laminations fill the surface. The coordinates associated to a pants decomposition are constructed in Section~\ref{sec:charts}, and Section~\ref{sec:uniform} contains the uniform estimates. Section~\ref{sec:twists} is devoted to conjugate points. Theorem~\ref{thm:introC} is proved in Section~\ref{sec:rigidity}, where it is contained in Theorem~\ref{thm:rigidity} and Corollary~\ref{cor:fixed}. Theorem~\ref{thm:introA} is restated and proved as Theorem~\ref{thm:metrics}, Theorem~\ref{thm:introD} as Theorem~\ref{thm:estimate}, and Theorem~\ref{thm:introB} as Theorem~\ref{thm:laminations}. Section~\ref{sec:mixed} contains the proof of Theorem~\ref{thm:introE}, in the form of Theorem~\ref{thm:mixed}. Section~\ref{sec:hyperbolic} is devoted to quasi-Fuchsian manifolds. Apart from the symplectic form of Section~\ref{sec:form} and Corollary~\ref{cor:convex}(b), which is due to Kerckhoff for closed surfaces, it does not depend on the other sections.
\section{Hyperbolic surfaces with cone points}\label{sec:surfaces}

\subsection{Setting}\label{sec:setting}
Let $S$ be a closed oriented surface of genus $g$, let $P=\{p_1,\dots,p_n\}\subset S$ with $n\ge0$, and let $\theta_1,\dots,\theta_n\in(0,\pi)$. Put
\[
\chi(S,\theta)=2-2g-\sum_{i=1}^n\Bigl(1-\frac{\theta_i}{2\pi}\Bigr),\qquad m=3g-3+n .
\]
We denote by $\Teich$ the space of hyperbolic metrics on $S$ with cone singularities of angle $\theta_i$ at $p_i$, up to isotopies that fix $P$. By Troyanov~\cite{Tro91} it can be identified with the Teichm\"uller space of the pointed surface $(S,P)$ if $\chi(S,\theta)<0$, and it has dimension $2m$. If $(g,n)=(0,3)$, it is a point. We assume that $m\ge1$. Then $\chi(S,\theta)<0$ holds automatically. The case $m=1$ consists of the torus with one cone point and the sphere with four cone points.

A simple closed curve in $S\setminus P$ is \emph{essential} if it bounds neither a disc nor a disc with one point of $P$, and all simple closed curves below are essential. Curves and laminations are considered up to isotopy in $S\setminus P$. Let $\ML$ be the space of measured laminations of $S\setminus P$ with compact support, including the zero lamination, and let $i$ be the intersection number. The space $\ML$ is homeomorphic to $\R^{2m}$, and weighted simple closed curves are dense~\cite[Exp.~11, Thm.~1]{FLP}. The function $i$ is continuous on $\ML\times\ML$; see~\cite{Ree81,Bon86}. A \emph{pants decomposition} $c=(c_1,\dots,c_m)$ consists of $m$ disjoint simple closed curves in different isotopy classes. The components of its complement are pairs of pants, where a boundary component may be replaced by a cone point. Since every weighted multicurve can be completed to a pants decomposition with small additional weights, the laminations $\sum S_ic_i$ with a pants decomposition $c$ and all $S_i>0$ are dense in $\ML$.

Let $x\in\Teich$. We write $\Gamma=\pi_1(S\setminus P)$, $\uS_x$ for the universal cover of $S\setminus P$ with the metric $x$, $D_x\colon\uS_x\to\Hy^2$ for a developing map and $\rho_x\colon\Gamma\to\PSL_2(\R)$ for the holonomy. The holonomy determines $x$; see the proof of~\cite[Lemma~5.10]{BS09}. The metric completion of $\uS_x$ adds one point of infinite angle over each lift of a cone point. It is simply connected and locally $\mathrm{CAT}(-1)$, and hence it is a $\mathrm{CAT}(-1)$ space~\cite[Ch.~II.4]{BH99}. In particular, two different geodesics of $\uS_x$ meet in at most one point, and a complete geodesic at bounded distance from the axis of an element of $\Gamma$ is asymptotic to it.

By~\cite[Lemmas~1.1 and~2.2]{BS09} every lamination of $S\setminus P$ is realized by a unique geodesic lamination of $x$. The leaves do not come close to the cone points. Let $v_i$ be the number with
\[
\cosh v_i=\frac1{\sin(\theta_i/2)},\qquad v_0=\min_iv_i,
\]
where $v_0=\infty$ if $n=0$.

\begin{lemma}\label{lem:distance}
A simple closed geodesic has distance greater than $v_i$ from $p_i$. The leaves of the geodesic realization of a measured lamination have distance at least $v_i$ from $p_i$. If $q\in\uS_x$ has distance at least $v_0$ from the added points, then the open ball of radius $v_0$ around $q$ is isometric to a disc of $\Hy^2$.
\end{lemma}
\begin{proof}
Let $b$ be a simple closed geodesic and let $\delta$ be a shortest arc from $p_i$ to $b$. A neighbourhood of $b\cup\delta$ has a third boundary curve, which is isotopic to a simple closed geodesic $b'$ or surrounds one more cone point $p_j$. It does not bound a disc without cone points, because $b$ is essential. Thus $b$ and $p_i$ belong to a pair of pants with geodesic boundary, whose third end is $b'$ or $p_j$, and $\delta$ is the perpendicular from $p_i$ to $b$ in this pair of pants, because the perpendicular in a given homotopy class is unique in a $\mathrm{CAT}(-1)$ space. The perpendiculars between the three ends cut the pair of pants into two congruent convex polygons. Let $r$ be the length of $\delta$ and let $\Pi(r)$ be the angle of parallelism, $\sin\Pi(r)=1/\cosh r$. In the first case the polygon is a pentagon with angle $\theta_i/2$ at $p_i$. The lines that contain its sides on $b$ and $b'$ are disjoint, and they are seen from $p_i$ under the angles $\Pi(r)$ and $\Pi(r')$ to one side of their perpendiculars. Hence $\Pi(r)+\Pi(r')\le\theta_i/2$. In the second case the polygon is a quadrilateral with two right angles on $b$ and the angles $\theta_i/2$, $\theta_j/2$ at $p_i$, $p_j$. If $\Pi(r)\ge\theta_i/2$, then either the ray from $p_i$ through $p_j$ meets the line of $b$ behind $p_j$, or it is asymptotic to this line. The triangle with vertex $p_j$ that is cut off has the angle $\pi-\theta_j/2>\pi/2$ at $p_j$ and a right angle on $b$, which is impossible. In both cases $\Pi(r)<\theta_i/2$, and since $\theta_i/2<\pi/2$, this means $r>v_i$. Every leaf of a measured lamination is a limit of segments of simple closed geodesics, and the second statement follows.

For the last statement, the exponential map of $\uS_x$ at $q$ is defined on the disc of radius $v_0$ and is a local isometry. It is injective, since geodesics in a $\mathrm{CAT}(-1)$ space are unique.
\end{proof}

The hypothesis $\theta_i<\pi$ is used in Lemma~\ref{lem:distance}, in the description of pairs of pants, in Lemma~\ref{lem:arcs}, and in the results of~\cite{BS09}.

\subsection{Pairs of pants}\label{sec:pants}
A pair of pants with geodesic boundary and with cone points of angle less than $\pi$ in place of some of the boundary curves is the union of two congruent convex polygons, which are obtained by cutting along the perpendiculars between the three ends. The polygons are right-angled hexagons if there are three boundary curves, pentagons with one angle $\theta_i/2$ if there are two, and quadrilaterals with the angles $\theta_i/2$, $\theta_j/2$ and two right angles if there is one. The metric is determined by the lengths of the boundary curves, which can be arbitrary. Therefore each pair of pants has an isometric reflection, and for every pants decomposition $c$ the lengths $\ell_i$ and the twist parameters $\tau_i$ of the curves $c_i$ are global coordinates
\[
(\ell_1,\dots,\ell_m,\tau_1,\dots,\tau_m)\colon\Teich\longrightarrow\R_{>0}^m\times\R^m .
\]
We normalize $\tau_i$ such that a left twist by $u$ along $c_i$ adds $u$ to $\tau_i$, and such that for $\tau_1=\dots=\tau_m=0$ the reflections of the pairs of pants fit together to an isometry of the surface that reverses the orientation. The metrics have a real analytic family of holonomy representations in these coordinates.

We consider simple arcs in a pair of pants that join boundary curves, up to isotopies that move the endpoints in the boundary curves. If the boundary curves are numbered, we write $\langle ij\rangle$ for an essential arc from the $i$-th to the $j$-th one. The isotopy class is determined by the pair $\{i,j\}$. The maximal systems of disjoint arcs in different classes are the following, up to the numbering; see~\cite[Exp.~2, Thm.~6]{FLP}.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lll}
ends&maximal systems&complement of the arcs\\\hline
three curves&$\{12,13,23\}$, $\{11,12,13\}$&two hexagons\\
two curves, one cone point&$\{12,11\}$, $\{12,22\}$&a hexagon, a disc with cone point\\
one curve, two cone points&$\{11\}$&two discs with cone point
\end{tabular}
\end{center}

\begin{lemma}\label{lem:arcs}
Every class $\langle ij\rangle$ contains a unique geodesic arc orthogonal to the boundary. If $\alpha_i$ is half the length of the $i$-th boundary curve, then the length $\rho_{ij}$ of this arc satisfies the following formulas.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For three boundary curves and $\sigma=\frac12(\alpha_1+\alpha_2+\alpha_3)$,
\[
\cosh^2\frac{\rho_{12}}2=\frac{\cosh\sigma\cosh(\sigma-\alpha_3)}{\sinh\alpha_1\sinh\alpha_2},\qquad
\cosh^2\frac{\rho_{11}}2=\frac{4\cosh\sigma\prod_{j=1}^3\cosh(\sigma-\alpha_j)}{\sinh^2\alpha_1}.
\]
\item For two boundary curves and a cone point of angle $\theta$, with $\varkappa=\cos(\theta/2)$ and $C_\pm=\cosh(\alpha_1\pm\alpha_2)$,
\[
\cosh^2\frac{\rho_{12}}2=\frac{\varkappa+C_+}{2\sinh\alpha_1\sinh\alpha_2},\qquad
\cosh^2\frac{\rho_{11}}2=\frac{(\varkappa+C_+)(\varkappa+C_-)}{\sinh^2\alpha_1}.
\]
\item For one boundary curve and cone points of angles $\theta,\theta'$, with $\varkappa=\cos(\theta/2)$ and $\varkappa'=\cos(\theta'/2)$,
\[
\cosh^2\frac{\rho_{11}}2=\frac{\sinh^2\alpha_1+\varkappa^2+\varkappa'^2+2\varkappa\varkappa'\cosh\alpha_1}{\sinh^2\alpha_1}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Uniqueness follows from the $\mathrm{CAT}(-1)$ property. For $i\neq j$ the arc is a side of the polygons. The arc $\langle11\rangle$ is symmetric under the reflection. It crosses the side $e$ of the polygon that is opposite to the side $f_1$ on the first curve, and one half of it is the perpendicular between $f_1$ and $e$. This perpendicular exists: the endpoints of $e$ are not closest to $f_1$, because at a vertex on another boundary curve the angle of the polygon is $\pi/2$ and at a cone point it is less than $\pi/2$, so that the distance to $f_1$ decreases from each endpoint towards the interior of $e$.

The hexagon formula $\cosh\rho_{12}=(\cosh\alpha_3+\cosh\alpha_1\cosh\alpha_2)/(\sinh\alpha_1\sinh\alpha_2)$ and its analogue for the pentagon, with $\cosh\alpha_3$ replaced by $\varkappa$, give the formulas for $\rho_{12}$. In the hexagon and in the pentagon the perpendicular of length $h=\rho_{11}/2$ cuts off a right-angled pentagon, in which it is opposite to the adjacent sides of lengths $\rho_{12}$ and $\alpha_2$. Hence $\cosh h=\sinh\rho_{12}\sinh\alpha_2$, and the formulas for $\rho_{11}$ in~(a) and~(b) follow by insertion. In~(c) the perpendicular of length $h$ divides the quadrilateral into two quadrilaterals with three right angles. If $\alpha'+\alpha''=\alpha_1$ is the corresponding decomposition of $f_1$, then $\varkappa=\sinh\alpha'\sinh h$ and $\varkappa'=\sinh\alpha''\sinh h$. The addition formula for $\cosh(\alpha'+\alpha'')$ gives $\sinh^2h\,\sinh^2\alpha_1=\varkappa^2+\varkappa'^2+2\varkappa\varkappa'\cosh\alpha_1$.
\end{proof}

\subsection{A formula for traces}\label{sec:trace}
Let $a=(a_1,\dots,a_m)$ be a pants decomposition with the coordinates $(\ell,\tau)$, and let $b$ be a simple closed curve that is not one of the $a_j$. It crosses the curves $a_{j(1)},\dots,a_{j(r)}$ in this cyclic order, with $r\ge1$ and $\#\{k:j(k)=j\}=i(b,a_j)$. The arcs of $b$ between consecutive crossings belong to classes as in Lemma~\ref{lem:arcs}. Let $\rho_k$ be the length of the perpendicular in the class of the arc from the $k$-th to the $(k+1)$-st crossing. On the lift of $a_{j(k)}$ that is crossed we compare the foot of the perpendicular that arrives there with the foot of the one that leaves. Let $X_k$ be the signed distance from the first foot to the second one, positive to the left with respect to the direction of $b$. A left twist by $u$ along $a_j$ adds $u$ to all $X_k$ with $j(k)=j$, for both directions in which $b$ can cross $a_j$. Hence
\begin{equation}\label{eq:Xk}
X_k=\tau_{j(k)}+o_k(\ell)
\end{equation}
with an analytic function $o_k$.

\begin{lemma}\label{lem:trace}
We have
\begin{equation}\label{eq:trace}
2\cosh\frac{L_b}2=\sum_{\epsilon\in\{\pm1\}^r}\ \prod_{k=1}^re^{\epsilon_kX_k/2}\,h_k(\epsilon),\qquad
h_k(\epsilon)=\begin{cases}\cosh(\rho_k/2),&\epsilon_k=\epsilon_{k+1},\\ \sinh(\rho_k/2),&\epsilon_k\ne\epsilon_{k+1},\end{cases}
\end{equation}
where $\epsilon_{r+1}=\epsilon_1$. In particular, $L_b$ is a real analytic function on $\Teich$. If all $X_k$ tend to $+\infty$, or all to $-\infty$, then
\begin{equation}\label{eq:asymptotic}
L_b=\pm\sum_{k=1}^rX_k+2\sum_{k=1}^r\log\cosh\frac{\rho_k}2+O\bigl(e^{-\min_k|X_k|}\bigr)
\end{equation}
with the sign $+$ or $-$, respectively. The estimate holds for all derivatives with respect to $(\ell,\tau)$, uniformly for $\ell$ in compact sets.
\end{lemma}
\begin{proof}
Move an orthonormal frame along the path that follows alternately the perpendiculars and the lifts of the curves $a_j$. Let the first vector of the frame point to the left along the lift of $a_{j(k)}$ and the second one in the direction of travel. The holonomy of $b$ is conjugate, up to sign, to the product over $k$ of
\[
\begin{pmatrix}e^{X_k/2}&0\\0&e^{-X_k/2}\end{pmatrix}
\begin{pmatrix}\cosh(\rho_k/2)&\sinh(\rho_k/2)\\ \sinh(\rho_k/2)&\cosh(\rho_k/2)\end{pmatrix},
\]
where the off-diagonal entries may all have the opposite sign; in this case we conjugate by the diagonal matrix with entries $1$ and $-1$. All entries are positive, and the trace is the sum in~\eqref{eq:trace}. If $X_k\to+\infty$ for all $k$, the summand with $\epsilon=(1,\dots,1)$ dominates. The quotient of any other summand by it is an analytic function of $\ell$ times $\exp(-\sum_{\epsilon_k=-1}X_k)$. This proves~\eqref{eq:asymptotic} in the first case, and the second one is similar.
\end{proof}

\begin{lemma}\label{lem:dual}
For every $j$ there is a simple closed curve $q_j$ with $i(q_j,a_j)\in\{1,2\}$ and $i(q_j,a_k)=0$ for $k\neq j$. A subset of $\Teich$ is relatively compact if and only if the lengths of $a_1,\dots,a_m,q_1,\dots,q_m$ are bounded on it.
\end{lemma}
\begin{proof}
The component of $S\setminus\bigcup_{k\ne j}a_k$ that contains $a_j$ is a torus with one hole or a sphere with four holes, where a hole may be a cone point, and it contains such a curve $q_j$. Suppose that the lengths are bounded. If $\ell_j\to0$ along a sequence, then the perpendiculars that end at $a_j$ have lengths tending to infinity by Lemma~\ref{lem:arcs}. Since the summands of~\eqref{eq:trace} are positive, $2\cosh(L_{q_j}/2)\geq\exp(|\sum X_k|/2)\prod\cosh(\rho_k/2)$, and $L_{q_j}$ is not bounded, a contradiction. Hence the $\ell_j$ are bounded from below, and the same inequality with~\eqref{eq:Xk} bounds $|\tau_j|$.
\end{proof}

\subsection{Translations along several geodesics}\label{sec:finite}
Let $\gamma$ be a hyperbolic isometry of $\Hy^2$ with axis $A_\gamma$ and translation length $\ell_0$. Let $g_1,\dots,g_N$ be geodesics that cross $A_\gamma$ transversely at different points $p_1,\dots,p_N$, which lie in this order in a fundamental segment of $A_\gamma$ from $p_0$ to $\gamma p_0$. The geodesics $g_j$ may intersect each other. We orient $g_j$ to the left as seen from $p_0$. Let $\vartheta_j\in(0,\pi)$ be the angle at $p_j$ from the direction of $A_\gamma$ to that of $g_j$, and denote by $T_j^u$ the translation by $u$ along $g_j$. For $w_1,\dots,w_N\in\R$ let $\ell(s)$ be the translation length of
\[
\gamma_s=T_1^{sw_1}T_2^{sw_2}\cdots T_N^{sw_N}\gamma ,
\]
and let $\bar A=A_\gamma/\langle\gamma\rangle$ be the closed curve of length $\ell_0$ that contains the images of the $p_j$.

\begin{lemma}\label{lem:finite}
We have $\ell'(0)=\sum_jw_j\cos\vartheta_j$, and for every Lipschitz function $\Phi$ on $\bar A$
\[
\ell''(0)\ge2\sum_{j=1}^Nw_j\sin(\vartheta_j)\,\Phi(p_j)-\int_{\bar A}(\Phi^2+\Phi'^2)\,dt .
\]
\end{lemma}
\begin{proof}
This is~\cite[Lemma~4.2]{TomK}, where the $g_j$ are disjoint. We give the proof, which does not depend on this assumption. Parametrize $g_j$ by arc length with $g_j(0)=p_j$, put $g_{N+1}=\gamma g_1$, and for $v\in\R^N$ and $v_{N+1}=v_1$ let
\[
F(v,s)=\sum_{j=1}^N\dist\bigl(g_j(v_j-sw_j),g_{j+1}(v_{j+1})\bigr).
\]
Let $W_j=T_1^{sw_1}\cdots T_j^{sw_j}$. Since $W_jg_j(v_j-sw_j)=W_{j-1}g_j(v_j)$, the images under $W_j$ of the segments from $g_j(v_j-sw_j)$ to $g_{j+1}(v_{j+1})$ form a path from $g_1(v_1)$ to $\gamma_sg_1(v_1)$. Hence $\ell(s)\le F(v,s)$. For small $s$ the axis of $\gamma_s$ is close to $A_\gamma$ and crosses the geodesics $W_{j-1}g_j$ in this order, and therefore $\ell(s)=F(v(s),s)$ for some $v(s)$ close to $0$. Thus $\ell(s)$ is the minimum of $F(\cdot,s)$ near $0$. By the second variation formula the Hessian of $F$ at $(0,0)$ in the direction $(\dot v,1)$ is
\begin{equation}\label{eq:energy}
\sum_{j=1}^N\int_{p_j}^{p_{j+1}}(u^2+u'^2)\,dt,\qquad u''=u,
\end{equation}
where $u$ is the normal component of the Jacobi field, with the value $(\dot v_j-w_j)\sin\vartheta_j$ at the beginning and $\dot v_{j+1}\sin\vartheta_{j+1}$ at the end of the segment from $p_j$ to $p_{j+1}$. We regard $u$ as a function on $\bar A$ with the jump $-w_j\sin\vartheta_j$ at $p_j$. For $w=0$ the integral vanishes only if $\dot v=0$, so that the Hessian of $F(\cdot,0)$ is positive definite, $v(s)$ is smooth, and $\ell''(0)$ is the value of~\eqref{eq:energy} for one such $u$. Moreover, $\ell'(0)=\partial_sF(0,0)$ is the sum of the derivatives of the lengths of the segments when the initial points move with velocity $-w_jg_j'$, which is $\sum_jw_j\cos\vartheta_j$. Finally, $u^2+u'^2\geq2(u\Phi)'-\Phi^2-\Phi'^2$ almost everywhere, because $(u-\Phi')^2+(u'-\Phi)^2\ge0$. The integral of $(u\Phi)'$ over the complement of the $p_j$ is minus the sum of the jumps, $\sum_jw_j\sin(\vartheta_j)\Phi(p_j)$.
\end{proof}

If $a$ and $b$ are simple closed geodesics of $x$ and $x_u$ is the result of a left twist by $u$ along $a$, then $\rho_{x_u}(b)$ is conjugate to a product of this form, with $w_j=1$ and with $g_1,\dots,g_N$ the developed images of the lifts of $a$ that a fundamental segment of an axis of $b$ crosses. Lemma~\ref{lem:finite} therefore gives $dL_b/du=\sum_{p\in a\cap b}\cos\vartheta_p$ at $u=0$, where $\vartheta_p$ is the angle from $b$ to $a$. If $a$ and $b$ intersect, then $d^2L_b/du^2>0$; to see this, choose for $\Phi$ a small multiple of a nonnegative function with $\Phi(p_1)>0$.
\section{Earthquakes, the symplectic form and spacetimes}\label{sec:form}

\subsection{The symplectic form}\label{sec:omega}
For a simple closed curve $a$ let $e_a$ be the vector field on $\Teich$ that generates the left twist flow along $a$. In the coordinates of a pants decomposition that contains $a$ it is a coordinate field, $e_{a_j}=\partial/\partial\tau_j$. Wolpert~\cite{Wol83} proved, on surfaces without cone points, that $e_a$ is the Hamiltonian field of $L_a$ for a multiple of the Weil--Petersson form. For surfaces with cone points a symplectic form can be obtained from the work of Goldman~\cite{Gol84} on representation spaces; see also~\cite{Mon10}. For our purposes it is convenient to define the form by this property.

\begin{lemma}\label{lem:omega}
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $dL_b(e_a)=-dL_a(e_b)$ for all simple closed curves $a$, $b$.
\item At every $x\in\Teich$ the differentials $dL_b$ span $T^*_x\Teich$, and the vectors $e_b(x)$ span $T_x\Teich$.
\item There is a unique $2$-form $\omega$ on $\Teich$ with $\omega(e_b,\cdot)=dL_b$ for all simple closed curves $b$. It is smooth and non-degenerate, it is invariant under orientation preserving homeomorphisms of $(S,P)$ that preserve the angles, and it changes its sign under those that reverse the orientation.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) At a crossing point the angle from $b$ to $a$ is $\pi$ minus the angle from $a$ to $b$. The statement follows from the formula for $dL_b(e_a)$ after Lemma~\ref{lem:finite}. If $a=b$ or $a\cap b=\emptyset$, both sides vanish.

(b) Let $a$ be a pants decomposition with coordinates $(\ell,\tau)$, and let $q_j$ be as in Lemma~\ref{lem:dual}. The function $L_{q_j}$ does not depend on $\tau_k$ for $k\ne j$, and it is strictly convex in $\tau_j$. If $q_j'$ is the image of $q_j$ under a Dehn twist along $a_j$, then $L_{q_j'}$ is obtained from $L_{q_j}$ by the substitution $\tau_j\mapsto\tau_j\pm\ell_j$. By strict convexity the derivative with respect to $\tau_j$ is not zero for at least one of the two functions at $x$. The differentials of these $m$ functions and of $\ell_1,\dots,\ell_m$ span $T_x^*\Teich$. Now let $\beta\in T^*_x\Teich$ vanish on all $e_b(x)$. Since $\beta(\partial/\partial\tau_j)=0$, we have $\beta=\sum_j\beta_jd\ell_j$. For $b\in\{q_j,q_j'\}$ and $k\ne j$ we have $d\ell_k(e_b)=0$, and hence $0=\beta(e_b)=\beta_jd\ell_j(e_b)=-\beta_jdL_b(e_{a_j})$. The last factor is not zero for one choice of $b$, and $\beta_j=0$.

(c) If $\sum_bw_bdL_b=0$ at $x$ for a finite sum, then $dL_a(\sum_bw_be_b)=-\sum_bw_bdL_b(e_a)=0$ for all $a$, and $\sum_bw_be_b=0$ by~(b). Therefore $dL_b\mapsto e_b$ extends to a linear map $J_x\colon T_x^*\Teich\to T_x\Teich$, which is surjective by~(b). The form $\omega(J_x\beta,\cdot)=\beta$ is alternating by~(a). It is smooth, because $J_x$ is determined by finitely many of the pairs $(dL_b,e_b)$ near a given point. A homeomorphism of $(S,P)$ permutes the functions $L_b$ and the fields $e_b$, up to the sign of the latter if it reverses the orientation. The last statement follows from the uniqueness.
\end{proof}

It is shown in Lemma~\ref{lem:constant} below that $\omega$ has constant coefficients in suitable coordinates. In particular, it is closed. For a smooth function $f$ let $X_f$ be the vector field with $\omega(X_f,\cdot)=df$. Thus $X_{L_b}=e_b$.

\subsection{Length functions and earthquakes of measured laminations}\label{sec:lengths}
For $l\in\ML$ let $L_l(x)$ be the length of $l$ in the metric $x$. For fixed $x$ the function $l\mapsto L_l(x)$ is continuous, because the leaves stay in a compact subset of $S\setminus P$ and the measures on its unit tangent bundle defined by the geodesic realizations depend continuously on $l$. Let $E_L^l\colon\Teich\to\Teich$ be the left earthquake along $l$, as defined in~\cite[Sec.~3]{BS09}, and $E_R^l=(E_L^l)^{-1}$. We use the following two results of Bonsante and Schlenker. The map $l\mapsto E_L^l(x)$ is continuous for every $x$, by~\cite[Prop.~3.1 and Cor.~3.2]{BS09}. The second one is their earthquake theorem~\cite[Thm.~1.2]{BS09}: for all $x,y\in\Teich$ there is exactly one $l\in\ML$ with $y=E_R^l(x)$. Exchanging $x$ and $y$ one obtains the same statement for left earthquakes. The original earthquake theorem of Thurston~\cite{Thu86}, see also~\cite{Ker83}, is the one for $P=\emptyset$, and Kerckhoff~\cite{Ker85} proved the analyticity in the next two lemmas in this setting.

\begin{lemma}\label{lem:analytic}
The function $L_l$ is real analytic for every $l\in\ML$. The map $l\mapsto L_l$ is continuous for the $C^\infty$ topology on compact subsets of $\Teich$.
\end{lemma}
\begin{proof}
Let $x_0\in\Teich$ and let $\rho_z\colon\Gamma\to\SL_2(\C)$ be a holomorphic family of representations, for $z$ in a neighbourhood of $x_0$ in the complexified coordinates, that lifts $\rho_x$ for real $z=x$. We claim that there are a neighbourhood $U$ of $x_0$ in the complexified coordinates and a constant $C$ such that, for every simple closed curve $b$, the function $L_b$ extends to a holomorphic function on $U$ that is bounded by $CL_b(x_0)$. If this holds and $w_kb_k\to l$ in $\ML$, then the functions $w_kL_{b_k}$ are uniformly bounded on $U$ and converge at the real points to $L_l$. By Montel's theorem they converge with all derivatives, and $L_l$ is real analytic with the same kind of bound. The continuity of $l\mapsto L_l$ follows in the same way.

To prove the claim, let $K\subset S\setminus P$ be the compact set of points at $x_0$-distance at least $v_0$ from $P$, and $K=S$ if $n=0$. Let $V$ be the preimage of $K$ in the unit tangent bundle of $\uS_{x_0}$. For $u\in V$ let $g_u\in\PSL_2(\R)$ be the element that maps a fixed unit vector to the developed image of $u$. Choose a smooth function $\chi\ge0$ on $V$ with compact support such that $\sum_{\beta\in\Gamma}\chi(\beta^{-1}u)=1$ for all $u$. The matrices
\[
\Theta_u(z)=\sum_{\beta\in\Gamma}\chi(\beta^{-1}u)\,\rho_z(\beta)\rho_{x_0}(\beta)^{-1}
\]
are holomorphic in $z$, satisfy $\Theta_u(x_0)=1$ and $\Theta_{\gamma u}(z)=\rho_z(\gamma)\Theta_u(z)\rho_{x_0}(\gamma)^{-1}$, and, for $u$ in a given compact subset of $V$, are uniformly close to $1$ for $z$ near $x_0$. The determinant of $\Theta_u(z)$ is invariant under $u\mapsto\gamma u$ and thus uniformly close to $1$ for all $u\in V$. After division by its square root we may assume that $\det\Theta_u(z)=1$. Let $g_u(z)=\Theta_u(z)g_u$. Let $\gamma$ be the generator of the stabilizer of a lift of $b$, and divide a period of the $x_0$-geodesic into $N$ steps of equal length $\delta$ between $\min(1,s_0)$ and $2$, where $s_0$ is the length of the shortest simple closed geodesic of $x_0$. If $u_0,\dots,u_N=\gamma u_0$ are the tangent vectors at the division points, then
\[
g_{u_0}(z)^{-1}\rho_z(\gamma)g_{u_0}(z)=\pm\prod_{j=1}^NA_j(z),\qquad A_j(z)=g_{u_{j-1}}(z)^{-1}g_{u_j}(z),
\]
and $A_j(z)$ is the diagonal matrix with the entries $e^{\delta/2}$ and $e^{-\delta/2}$ up to an error $O(|z-x_0|)$,
which is uniform in $j$ and $b$. Indeed, $g_{\beta u}(z)=\rho_z(\beta)g_u(z)$ for $\beta\in\Gamma$, and therefore $A_j(z)$ does not change if $u_{j-1}$ and $u_j$ are replaced by $\beta u_{j-1}$ and $\beta u_j$; we may assume that both belong to a fixed compact set. For $z$ in a small ball $U$ all $A_j(z)$ map the set $\{|w|\le\eta\}$ of points $w=q/p$ of the projective line into its interior. Hence the product has a unique fixed point there, which depends holomorphically on $z$. The corresponding eigenvalue is a product of $N$ holomorphic factors close to $e^{\delta/2}$. Twice its logarithm is a holomorphic function that is bounded by $CN\le C'L_b(x_0)$, and it is equal to $L_b$ at real points.
\end{proof}

By Lemma~\ref{lem:analytic} there is for every $l\in\ML$ the real analytic vector field $e_l=X_{L_l}$, and $l\mapsto e_l$ is continuous in the $C^\infty$ topology on compact sets. If $w_kb_k\to l$, then $w_ke_{b_k}\to e_l$.

\begin{lemma}\label{lem:flow}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The earthquakes $E_L^{tl}$, $t\in\R$, with $E_L^{-tl}=E_R^{tl}$ for $t\ge0$, are the flow of $e_l$. The map $(l,x)\mapsto E_L^l(x)$ is continuous, and $l\mapsto E_L^l$ is continuous for the $C^\infty$ topology on compact sets.
\item If $l\neq0$, then $e_l$ has no zero. The function $L_l$ is invariant under $E_L^{tl}$, and
\begin{equation}\label{eq:lengthineq}
L_\nu(x)+L_\nu(E_L^l(x))\ge i(l,\nu)\qquad(\nu\in\ML).
\end{equation}
\item For every $x\in\Teich$ the maps $l\mapsto E_L^l(x)$ and $l\mapsto E_R^l(x)$ are homeomorphisms from $\ML$ onto $\Teich$. The map
\[
E\colon\Teich\times\ML\to\Teich\times\Teich,\qquad E(z,l)=(E_L^l(z),E_R^l(z)),
\]
is a homeomorphism.
\item For every $x\in\Teich$ and $\beta\in T_x^*\Teich$ there is $\nu\in\ML$ with $dL_\nu(x)=\beta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $w_kb_k\to l$. By Lemma~\ref{lem:finite} we have $|dL_a(w_ke_{b_k})|\le w_ki(a,b_k)$ for every simple closed curve $a$. By Lemma~\ref{lem:dual} the orbits of a compact set under the flows of $w_ke_{b_k}$, for bounded times, stay in a compact set that does not depend on $k$. These flows converge therefore to the flow of $e_l$ in $C^\infty$ on compact sets, and the latter is complete. On the other hand, $E_L^{tw_kb_k}(x)\to E_L^{tl}(x)$ by~\cite[Prop.~3.1]{BS09}. The continuity in $l$ follows from the continuity of $l\mapsto e_l$ and the same bound.

(b) If $e_l(x)=0$, then $E_L^l(x)=x$, and $l=0$ by the uniqueness in the earthquake theorem. The function $L_l$ is invariant because $dL_l(e_l)=\omega(e_l,e_l)=0$. For closed geodesics~\eqref{eq:lengthineq} is~\cite[Lemma~7.1]{BS09}, and both sides are continuous in $\nu$.

(c) The first two maps are continuous bijections between manifolds of the same dimension, and hence homeomorphisms by invariance of domain. Given $(x,y)$, there is exactly one $l'$ with $x=E_L^{l'}(y)$, and $l=l'/2$, $z=E_L^{l'/2}(y)$ is the only solution of $E(z,l)=(x,y)$. Since $E$ is continuous, it is a homeomorphism.

(d) Since $\omega$ is non-degenerate, it is enough to show that every $w\in T_x\Teich\setminus\{0\}$ is a vector $e_\nu(x)$. Choose a sequence $z_k\to x$ with direction $w$. Write $z_k=E_L^{t_k\nu_k}(x)$ with $t_k\to0$ and $\nu_k$ in a compact subset of $\ML\setminus\{0\}$, and pass to a subsequence such that $\nu_k\to\nu$. In a chart $z_k-x=t_ke_\nu(x)+o(t_k)$, and $e_\nu(x)\ne0$. Hence $w$ is a positive multiple of $e_\nu(x)$.
\end{proof}

We say that $l,\mu\in\ML$ \emph{fill} $S$ if
\begin{equation}\label{eq:fill}
i(\nu,l)+i(\nu,\mu)>0\qquad\text{for all }\nu\in\ML\setminus\{0\}.
\end{equation}
Let $\Fill\subset\ML\times\ML$ be the set of filling pairs. It is open, because the condition can be tested on a compact set of laminations $\nu$. It does not contain pairs with $l=0$ or $\mu=0$.

\begin{lemma}\label{lem:properlength}
Let $(l_k,\mu_k)\to(l,\mu)$ in $\Fill$ and let $x_k\in\Teich$ be a sequence that leaves every compact set. Then $L_{l_k}(x_k)+L_{\mu_k}(x_k)\to\infty$. In particular, $L_l+L_\mu$ is proper if $l$ and $\mu$ fill $S$.
\end{lemma}
\begin{proof}
Write $x_k=E_L^{t_k\nu_k}(x_0)$, where $\nu_k$ belongs to a compact subset of $\ML\setminus\{0\}$ and $t_k\to\infty$. We may assume that $\nu_k\to\nu\neq0$. By~\eqref{eq:lengthineq} the sum of $L_{l_k}(x_k)+L_{\mu_k}(x_k)$ and of a bounded sequence is at least $t_k(i(\nu_k,l_k)+i(\nu_k,\mu_k))$, and $i(\nu,l)+i(\nu,\mu)>0$.
\end{proof}

\subsection{Spacetimes with particles}\label{sec:spacetimes}
We consider convex globally hyperbolic maximal compact anti-de Sitter spacetimes with particles in the sense of~\cite[Def.~2.5]{BS09}. They are homeomorphic to $S\times\R$, with cone singularities of angle $\theta_i$ along the timelike lines $\{p_i\}\times\R$, and they contain a locally convex Cauchy surface that is orthogonal to the singular lines. We consider them up to isometries isotopic to the identity relative to the singular lines, that is, as marked spacetimes. Bonsante and Schlenker associate to such a spacetime a left and a right metric in $\Teich$, and they prove that this gives a bijection from the set of spacetimes onto $\Teich\times\Teich$~\cite[Thm.~1.4]{BS09}. We denote a spacetime by the corresponding pair $M=(x,y)$. It is \emph{Fuchsian} if $x=y$. Let $\Delta\subset\Teich\times\Teich$ be the diagonal and $X=(\Teich\times\Teich)\setminus\Delta$.

A spacetime $M$ contains a smallest convex subset with spacelike boundary, the convex core $C(M)$~\cite[Lemma~4.9]{BS09}. If $M$ is Fuchsian, it is a totally geodesic surface. Otherwise its boundary consists of a future component $S_+$ and a past component $S_-$, which are orthogonal to the particles. They carry hyperbolic metrics $m_+,m_-\in\Teich$ and are pleated along the measured laminations $l$ and $\mu$, respectively~\cite[Lemmas~5.2--5.4 and Prop.~5.5]{BS09}. By~\cite[Lemma~5.10]{BS09},
\begin{equation}\label{eq:mess}
x=E_L^l(m_+)=E_R^\mu(m_-),\qquad y=E_R^l(m_+)=E_L^\mu(m_-),
\end{equation}
as in the case without particles, which is due to Mess~\cite{Mes07}. With the opposite convention for the left and the right metric one has to exchange $x$ and $y$, and this does not affect the results below. Consequently
\begin{equation}\label{eq:system}
y=E_R^{2l}(x)=E_L^{2\mu}(x).
\end{equation}
Conversely, $l$ and $\mu$ are determined by $(x,y)$ and~\eqref{eq:system}, by the earthquake theorem. If $M$ is Fuchsian, we put $m_+=m_-=x$ and $l=\mu=0$. By~\eqref{eq:mess},
\begin{equation}\label{eq:Einverse}
(m_+,l)=E^{-1}(x,y),\qquad(m_-,\mu)=E^{-1}(y,x),
\end{equation}
and all these data depend continuously on $M$. We obtain two continuous maps
\[
I\colon\Teich\times\Teich\to\Teich\times\Teich,\quad I(M)=(m_+,m_-),\qquad
\Bend\colon X\to\ML\times\ML,\quad\Bend(M)=(l,\mu).
\]
\section{The bending laminations fill the surface}\label{sec:filling}

If a simple closed curve $c$ does not meet the bending laminations of a spacetime, then it is a closed geodesic in both boundary components of the convex core, and by the uniqueness of closed geodesics in $M$ the spacetime is Fuchsian. This is the argument of~\cite[Lemma~2.2]{BS12}. We need the statement for all $\nu\in\ML$ in place of $c$, and we prove it on the surface by following the endpoints of one geodesic along the two earthquakes.

\begin{proposition}\label{prop:fill}
Let $x\neq y$ and $y=E_R^{2l}(x)=E_L^{2\mu}(x)$. Then $l$ and $\mu$ fill $S$. In particular, $\Bend(X)\subset\Fill$.
\end{proposition}
\begin{proof}
Since $x\ne y$, we have $l\neq0$ and $\mu\ne0$. Suppose that $\nu\ne0$ and $i(\nu,l)=i(\nu,\mu)=0$. The point $x$ is moved to $y$ by the left earthquake along $2\mu$ and back to $x$ by the left earthquake along $2l$, and neither of them crosses $\nu$.

We look for a simple closed curve that crosses $\nu$ and $\mu$. The set of all $\beta\in\ML$ with $i(\beta,\nu)>0$ is open. It is also dense. Let $\alpha$ be a simple closed curve with $i(\alpha,\nu)=0$, and let $a$ be a simple closed curve with $i(a,\nu)>0$. If $i(a,\alpha)=0$, then $\alpha+\eps a$ belongs to the set for all $\eps>0$. Otherwise let $T_\alpha$ be the Dehn twist along $\alpha$. It preserves $\nu$, and the weighted curves $T_\alpha^N(a)/(Ni(a,\alpha))$ belong to the set and converge to $\alpha$. The same holds for $\mu$. Hence there is a simple closed curve $b$ with $i(b,\nu)>0$ and $i(b,\mu)>0$.

Let $g$ be a leaf of the lift of $\nu$ to $\uS_x$ that crosses a lift $r$ of the $x$-geodesic $b$ at a point $p$, and let $\gamma\in\Gamma$ generate the stabilizer of $r$, with translation in a chosen direction of $r$. Let $y_t=E_L^{t\mu}(x)$. The leaf $g$ does not cross the lift of $\mu$. It is therefore mapped isometrically to a leaf of the realization of $\nu$ in $y_t$, and we can choose the developing maps of $y_t$ such that they agree on $g$ with $D_x$. If $g$ carries an atom of $\mu$, we do this on a side of $g$ that we fix once and for all. Orient the circle $\partial\Hy^2$ counterclockwise. The lift with stabilizer $\langle\gamma\rangle$ of the $y_t$-geodesic $b$ crosses $g$, because geodesics of $S\setminus P$ cross only if their homotopy classes require it. The endpoints $\xi_+(t),\xi_-(t)\in\partial\Hy^2$ of its developed image are the attracting fixed points of the holonomies of $\gamma$ and $\gamma^{-1}$ in $y_t$, and they stay in the two open arcs of $\partial\Hy^2$ that are bounded by the endpoints of $D_x(g)$. We claim that both of them move counterclockwise, with
\begin{equation}\label{eq:motion}
\xi_\pm(t)\ge\xi_\pm(0)+c\,t\,i(b,\mu)\qquad(0\le t\le t_0)
\end{equation}
for some $c,t_0>0$, where the points are lifted to the universal cover $\R$ of the circle.

By the construction of earthquakes~\cite[Sec.~3]{BS09} the holonomy of $\gamma$ in $y_t$ is $\beta_t\rho_x(\gamma)$, where $\beta_t$ is a limit of products $T_1T_2\cdots T_N$. Here $T_j$ is the translation by $w_j\ge0$ along the image of a leaf of $\mu$ that crosses $r$ between $p$ and $\gamma p$, the leaves are listed in the order along $r$, the translations are directed to the left as seen from $p$, and $\sum w_j=t\,i(b,\mu)$. The axis of $T_j$ crosses $D_x(r)$ at an angle that is bounded from below. The point $\xi=\xi_+(0)$ lies on the side of the axis opposite to $D_x(p)$, on which $T_j$ moves the points of the circle counterclockwise. Let $\widetilde T_j$ be the lift of $T_j$ to $\R$ that has fixed points, and denote a lift of $\xi$ also by $\xi$. Then $\widetilde T_j\xi\ge\xi+c'w_j$. The maps $\widetilde T_j$ are increasing, and $T_1\cdots T_{j-1}$ belongs to a compact set of isometries. Hence
\[
\widetilde T_1\cdots\widetilde T_j\xi-\widetilde T_1\cdots\widetilde T_{j-1}\xi\ge c''(\widetilde T_j\xi-\xi)\ge cw_j,
\]
and in the limit $\widetilde\beta_t\xi\ge\xi+c\,t\,i(b,\mu)$. The axes may intersect each other; only their position relative to $D_x(r)$ was used. Since $\rho_x(\gamma)$ fixes $\xi$, the lift $f_t$ of $\beta_t\rho_x(\gamma)$ that is close to the lift of $\rho_x(\gamma)$ with fixed points satisfies $f_t(\xi)\ge\xi+c\,t\,i(b,\mu)$. For small $t$ the point $\xi$ lies in the basin of the attracting fixed point of $f_t$ near $\xi$, and the increasing sequence $f_t^k(\xi)$ converges to it. This proves~\eqref{eq:motion} for $\xi_+$. For $\xi_-$ we replace $\gamma$ by $\gamma^{-1}$. The translations are again directed to the left as seen from $p$, and they move the points behind their axes counterclockwise.

By the group law for $E_L^{t\mu}$ the claim can be applied at every time $t$. Thus $\xi_+$ and $\xi_-$ move counterclockwise for $0\le t\le2$, and strictly since $i(b,\mu)>0$.

We now follow the earthquake path $E_L^{tl}(y)$, $0\le t\le2$, which ends at $x$. The developing maps are again fixed on $g$, and both endpoints move counterclockwise or, if $i(b,l)=0$, stay fixed. At the end we have a developing map $D'$ for the metric $x$ with $D'(g)=D_x(g)$ and the same orientation. An isometry of $x$ that is isotopic to the identity relative to $P$ is the identity, and hence $D'=qD_x$ for some $q\in\PSL_2(\R)$. The isometry $q$ maps $D_x(g)$ to itself and preserves its orientation. It is the identity or a translation along $D_x(g)$, which moves the points of one of the two arcs counterclockwise and the points of the other one clockwise. But $q$ maps $\xi_\pm(0)$ to the final endpoints, and both endpoints have moved strictly counterclockwise within their arcs. This contradiction proves the proposition.
\end{proof}
\section{Flat charts of Teichm\"uller space}\label{sec:charts}

To every pants decomposition $c$ we associate global coordinates of $\Teich$ in which $\omega$ is constant, the lengths of the $c_i$ are linear, the twists along the $c_i$ are translations, and all length functions are convex. They are the shear coordinates of a geodesic lamination with finitely many leaves that contains $c$. The theory of Thurston and Bonahon~\cite{Bon96,SB01} contains these facts when there are no cone points. Bestvina, Bromberg, Fujiwara and Souto~\cite[Thm.~1.3]{BBFS13} proved the convexity in this case, and Th\'eret~\cite{The14} proved it for all maximal laminations of a closed surface.

\subsection{Asymptotic length functions}\label{sec:asymptotic}
Let $a$ be a pants decomposition with coordinates $(\ell,\tau)$ and let $b$ be a simple closed curve that is not one of the $a_j$. For $N\in\Z^m$ let $b^N$ be the image of $b$ under the product of powers of Dehn twists along the $a_j$ with
\[
L_{b^N}(\ell,\tau)=L_b(\ell,\tau_1+N_1\ell_1,\dots,\tau_m+N_m\ell_m).
\]
By~\eqref{eq:asymptotic} the functions $L_{b^N}-\sum_jN_ji(b,a_j)\ell_j$ converge as $\min_jN_j\to\infty$, with all derivatives on compact sets and with an error $O(e^{-c\min N_j})$, to the function
\begin{equation}\label{eq:hb}
h_b=\sum_{k=1}^rX_k+2\sum_{k=1}^r\log\cosh\frac{\rho_k}2 .
\end{equation}

\begin{lemma}\label{lem:bracket}
If $b$ and $b'$ are disjoint and not among the $a_j$, then $\omega(X_{h_b},X_{h_{b'}})=0$. Moreover, $\omega(X_{h_b},e_{a_j})=i(b,a_j)$.
\end{lemma}
\begin{proof}
The second statement is $dh_b(\partial/\partial\tau_j)=i(b,a_j)$. For the first one put $n_j=i(b,a_j)$ and $n_j'=i(b',a_j)$, and take $N_1=\dots=N_m=N$. The curves $b^N$ and $b'^N$ are disjoint, and $dL_{b^N}(e_{a_j})=n_j+O(e^{-cN})$. Hence
\begin{align*}
&\omega\Bigl(e_{b^N}-N\sum_jn_je_{a_j},\ e_{b'^N}-N\sum_jn'_je_{a_j}\Bigr)\\
&\qquad=-N\sum_jn_j'\,dL_{b^N}(e_{a_j})+N\sum_jn_j\,dL_{b'^N}(e_{a_j})=O(Ne^{-cN}).
\end{align*}
The two arguments of $\omega$ converge to $X_{h_b}$ and $X_{h_{b'}}$.
\end{proof}

We call a pair $(b,c)$ of pants decompositions \emph{regular} if the matrix with the entries $i(c_i,b_j)$ is invertible.

\begin{lemma}\label{lem:regularexists}
For every pants decomposition $c$ there is a pants decomposition $b$ such that $(b,c)$ is regular.
\end{lemma}
\begin{proof}
Let $q_1,\dots,q_m$ be the curves of Lemma~\ref{lem:dual} for $c$, and let $b$ be the image of $c$ under $T_{q_m}\cdots T_{q_1}$, where $T_{q_i}$ is a Dehn twist along $q_i$. Since $T_{q_i}$ fixes $c_j$ for $j\ne i$, we have $i(T_{q_i}(\beta),c_j)=i(\beta,c_j)$ for all $\beta$ and $j\neq i$. Hence $i(b_k,c_j)=i(T_{q_j}\cdots T_{q_1}(c_k),c_j)$. For $j<k$ this is $i(c_k,c_j)=0$, because $T_{q_1},\dots,T_{q_j}$ fix $c_k$. For $j=k$ it is $i(T_{q_k}(c_k),c_k)=i(q_k,c_k)^2>0$. The matrix is triangular with non-zero diagonal.
\end{proof}

\subsection{The lamination \texorpdfstring{$\lambda_c$}{lambda c} and its plaques}\label{sec:lambdac}
Let $c$ be a pants decomposition. We choose $b$ as in Lemma~\ref{lem:regularexists} and, in every pair of pants of $c$, a maximal system of disjoint arcs as in Section~\ref{sec:pants} that contains the classes of all arcs of $b_1,\dots,b_m$. This is possible, since the $b_j$ are disjoint. We let all arcs spiral to the left at both ends, that is, an arc that arrives at a curve $c_i$ from either side turns to the left. The result is a lamination $\lambda_c$ with the closed leaves $c_1,\dots,c_m$ and finitely many other leaves, one for each arc. For $x\in\Teich$ we realize it by geodesics. The spiralling leaves are asymptotic to closed leaves at both ends. By the table in Section~\ref{sec:pants} each component of the complement is an ideal triangle or a disc with one ideal vertex and one cone point, which we call an \emph{ideal monogon}. The closures of the lifts of these components to $\uS_x$ are called \emph{plaques}.

An ideal monogon with a cone point of angle $\theta$ is unique up to isometry. If it is cut along the ray from the cone point to the ideal vertex, we obtain a triangle with the angles $\theta,0,0$. The foot of the perpendicular from the cone point to the boundary leaf is a distinguished point of this leaf, at distance $v_i$ from the cone point $p_i$, by the formula for the angle of parallelism $\theta_i/2$. All other leaves of $\lambda_c$ lie outside the monogon, and hence all leaves of $\lambda_c$ have distance at least $v_i$ from $p_i$. For an ideal triangle we take on each side the foot of the altitude. In this way every plaque has a \emph{foot} on each of its boundary leaves. The plaque over an ideal monogon has infinitely many boundary leaves $g_k$, $k\in\Z$, where $g_k$ and $g_{k+1}$ are asymptotic, and a geodesic that crosses this plaque and projects to a simple arc enters and leaves it through two consecutive ones. By reflection symmetry the following holds in all cases: \emph{for two asymptotic boundary leaves of a plaque, the horocycle centred at the common ideal vertex that passes through the foot on one of them passes through the foot on the other one.}

\subsection{Shear coordinates}\label{sec:shears}
Let $f$ be a spiralling leaf of $\lambda_c$. The number $s_f$ is the signed distance on a lift of $f$ from the foot of the plaque on one side to the foot of the plaque on the other side, positive to the left as seen from the first plaque. It does not change if the two sides are exchanged. Let $\tilde c_i$ be a lift of $c_i$, and let $R$, $Q$ be plaques on different sides of $\tilde c_i$ that have an ideal vertex at an endpoint of $\tilde c_i$. Since the leaves spiral to the left on both sides, the vertex of $R$ is the endpoint that lies to the left as seen from $R$, and the vertex of $Q$ is the other one. The horocycles centred at these endpoints that pass through the feet of $R$ and of $Q$ meet $\tilde c_i$ at points $z_R$ and $z_Q$, and we let $\sigma(R,Q)$ be the signed distance from $z_R$ to $z_Q$, positive to the left as seen from $R$. If $R'$ is the next plaque on the side of $R$, with the leaf $f$ between $R$ and $R'$, then $\sigma(R,Q)=s_f+\sigma(R',Q)$, because the distance between two horocycles with the same centre is the same along all geodesics that end there. The numbers $\sigma(R,Q)$ for all $R$ and $Q$ at $\tilde c_i$ are thus determined by the $s_f$ and by one of them, for a pair $(R_i,Q_i)$ that we fix. We put $t_i^\circ=\sigma(R_i,Q_i)$.

\begin{lemma}\label{lem:chart}
The functions $s_f$ are linear functions of $\ell=(\ell_1,\dots,\ell_m)$, the function $t_i^\circ-\tau_i$ depends only on $\ell$, and $(\ell,t^\circ)\colon\Teich\to\R_{>0}^m\times\R^m$ is an analytic diffeomorphism. All functions $\sigma(R,Q)$ are linear in $(\ell,t^\circ)$.
\end{lemma}
\begin{proof}
Consider the plaques at $\tilde c_i$ on one side. The stabilizer of $\tilde c_i$ acts on them as a translation of the corresponding points $z_R$ by $\ell_i$. Hence $\ell_i=\pm\sum s_f$, where the sum is over the ends of leaves that spiral to $c_i$ from this side. The sign is determined by the direction of the spiralling and is the same for all $i$, both sides, and all $x$. For the systems of arcs in Section~\ref{sec:pants} this gives $\pm(\ell_1,\ell_2,\ell_3)=(s_{12}+s_{13},s_{12}+s_{23},s_{13}+s_{23})$ or $(2s_{11}+s_{12}+s_{13},s_{12},s_{13})$ for three boundary curves, $\pm(\ell_1,\ell_2)=(2s_{11}+s_{12},s_{12})$ and its analogue for one cone point, and $\pm\ell_1=2s_{11}$ for two cone points. In each case the $s_f$ are linear functions of the lengths. A twist along $c_i$ to the left by $u$ adds $u$ to $t_i^\circ$ and does not change $\ell$ and the other $t_j^\circ$. Therefore $t_i^\circ-\tau_i$ is a function of $\ell$, which is analytic. The last two statements follow.
\end{proof}

\begin{lemma}\label{lem:constant}
In the coordinates $(\ell,t^\circ)$ the form $\omega$ has constant coefficients. There are constants $\beta_{ij}$ such that for $t_i=t_i^\circ+\sum_j\beta_{ij}\ell_j$
\[
\omega=\sum_{i=1}^mdt_i\wedge d\ell_i=\sum_{i=1}^md\tau_i\wedge d\ell_i .
\]
In particular, $\omega$ is closed, and the maps $E_L^l$ and $E_R^l$ preserve $\omega$.
\end{lemma}
\begin{proof}
Let $b$ be the pants decomposition chosen in Section~\ref{sec:lambdac}, and let $h_{b_j}$ be the asymptotic length functions with respect to $c$. We show first that $h_{b_j}$ is linear in $(\ell,t^\circ)$. Let $\tilde c^1,\tilde c^2,\dots$ be the lifts of the curves of $c$ that a lift of $b_j$ crosses, in this order. The arc of $b_j$ between $\tilde c^k$ and $\tilde c^{k+1}$ corresponds to a spiralling leaf $f_k$ from an endpoint of $\tilde c^k$ to an endpoint of $\tilde c^{k+1}$. For every $k$ we choose one of the two plaques adjacent to $f_k$, and we call it $R_k$, equivariantly with respect to the stabilizer of the lift of $b_j$. Let $q_k$ be its foot on $f_k$. Then $R_{k-1}$ and $R_k$ lie on different sides of $\tilde c^k$ and have a vertex at its endpoints. Let $\sigma_k=\sigma(R_{k-1},R_k)$. Suppose that all $\sigma_k$ are large. If we start at $q_{k-1}$ and follow $f_{k-1}$ towards $\tilde c^k$ for the time $\sigma_k/2$, we come within distance $O(e^{-\sigma_k/2})$ of the point of $\tilde c^k$ at distance $\sigma_k/2$ from $z_{R_{k-1}}$ to the left. If we start at $q_k$ and follow $f_k$ backwards for the time $\sigma_k/2$, we come equally close to the same point. The two directions agree there up to an error of the same order. Hence $b_j$ is homotopic to a closed curve that consists of geodesic segments of total length $\sum_k\sigma_k$, with gaps and exterior angles of size $O(e^{-\min\sigma_k/2})$. The holonomy of $b_j$ is conjugate to a product of diagonal matrices with the entries $e^{\pm\sigma_k/2}$, each multiplied by a matrix $1+O(e^{-\min\sigma_k/2})$. These factors map a set $\{|w|\le\eta\}$ as in the proof of Lemma~\ref{lem:analytic} into itself, and as there it follows that $L_{b_j}=\sum_k\sigma_k+O(e^{-\min\sigma_k/2})$. We apply this to the metrics with the coordinates $(\ell,\tau+N\ell)$, that is, $(\ell,t^\circ+N\ell)$. The function $\sigma_k$ is the sum of the coordinate $t^\circ_{i(k)}$ of the curve crossed and of a linear function of the $s_f$. In the limit $N\to\infty$ we obtain
\begin{equation}\label{eq:hlinear}
h_{b_j}=\sum_k\sigma(R_{k-1},R_k)=\sum_ii(c_i,b_j)\,t_i^\circ+\text{a linear function of }\ell .
\end{equation}

Since $(b,c)$ is regular, $(h_{b_1},\dots,h_{b_m},\ell_1,\dots,\ell_m)$ are linear coordinates in $(\ell,t^\circ)$. By Lemma~\ref{lem:bracket} the numbers $\omega(X_f,X_h)$ are constant for any two of these functions $f$, $h$. The matrix of these numbers is, up to sign and transposition, the inverse of the matrix of $\omega$ in these coordinates. Hence $\omega$ has constant coefficients and is closed. Since $\omega(\partial/\partial t_i^\circ,\cdot)=\omega(e_{c_i},\cdot)=d\ell_i$, the form is $\sum dt_i^\circ\wedge d\ell_i$ plus a constant $2$-form in the $d\ell_i$, which is absorbed by a suitable choice of the $\beta_{ij}$.

By Lemma~\ref{lem:chart} also $\omega=\sum d\tau_i\wedge d\ell_i+\sum_{i<j}\zeta_{ij}(\ell)d\ell_i\wedge d\ell_j$ with functions $\zeta_{ij}$ of $\ell$. By the normalization of $\tau$ there is an orientation reversing homeomorphism of $(S,P)$ that acts on $\Teich$ by $(\ell,\tau)\mapsto(\ell,-\tau)$. It changes the sign of $\omega$ by Lemma~\ref{lem:omega}(c), and the sign of the first sum. Hence $\zeta_{ij}=0$. Finally, the flow of a Hamiltonian field preserves the closed form $\omega$.
\end{proof}

From now on we fix for every pants decomposition $c$ the lamination $\lambda_c$ and the coordinates $(\ell,t)$ of Lemma~\ref{lem:constant}. Let $\nabla^c$ be the flat torsion-free connection on $\Teich$ for which these coordinates are affine, and let $\Hess^cf$ be the Hessian of a function with respect to $\nabla^c$. Then
\begin{equation}\label{eq:affine}
\nabla^c\omega=0,\qquad \Hess^cL_{c_i}=0,\qquad\nabla^ce_{c_i}=0,
\end{equation}
and the earthquakes along $\sum_iS_ic_i$ are translations in the coordinates $(\ell,t)$.

\subsection{Straight lines and products of translations}\label{sec:product}
Let $x\in\Teich$ and let $w$ be a tangent vector at $x$, which we also regard as a constant vector in the coordinates $(\ell,t)$. For small $|s|$ let $x_s$ be the point with the coordinates of $x$ plus $sw$. The variation of the shears defines an additive function $k=k_w$ on pairs of plaques, as follows. If $R$ and $R'$ are separated by one lift of a spiralling leaf $f$, then $k(R,R')=w(s_f)$. If $R$ and $Q$ are as in the definition of $\sigma(R,Q)$, then $k(R,Q)=w(\sigma(R,Q))$. In general $k(R,Q)$ is the sum of the values for the successive pairs in a finite chain of plaques that separate $R$ from $Q$ and that are adjacent in one of these two ways. By the additivity of $\sigma$ this does not depend on the chain. The function $k$ is symmetric and $\Gamma$-invariant, and it depends linearly on $w$.

Let $b$ be a simple closed curve that is not one of the $c_i$. Let $A$ be a lift of the $x$-geodesic $b$, let $\gamma\in\Gamma$ generate its stabilizer, and let $R_0$ be a plaque whose interior is crossed by $A$. For a plaque $R$ that is crossed by $A$ after $R_0$, let $g_R^-$ and $g_R^+$ be the boundary leaves through which $A$ enters and leaves $R$, and let $p_R^\pm=A\cap g_R^\pm$. We orient the leaves to the left as seen from $R_0$ and write $T_g^u$ for the translation by $u$ along $D_x(g)$. The plaques that $A$ crosses between $R_0$ and $\gamma R_0$ accumulate only at the finitely many lifts of curves $c_i$ that $A$ crosses there. Near such a lift $\tilde c$ they form two sequences $R^1,R^2,\dots$ and $Q^1,Q^2,\dots$, one on each side, which converge to $\tilde c$. After omitting finitely many elements we may assume that all these sequences are disjoint and that their plaques have an ideal vertex at an endpoint of the lift to which they converge. For $N\ge1$ let $\mathcal P_N$ be the finite set of plaques between $R_0$ and $\gamma R_0$ that remains if we omit the elements with index greater than $N$ of all these sequences.

\begin{lemma}\label{lem:product}
There is $s_0>0$ such that, uniformly for complex $s$ with $|s|\le s_0$, the products
\begin{equation}\label{eq:product}
\Bigl(\prod_{R\in\mathcal P_N}T_{g_R^-}^{\,sk(R_0,R)}\,T_{g_R^+}^{\,-sk(R_0,R)}\Bigr)\,T_{g_{\gamma R_0}^-}^{\,sk(R_0,\gamma R_0)}\,\rho_x(\gamma),
\end{equation}
in the order along $A$, converge for $N\to\infty$ in $\PSL_2(\C)$. For real $s$ the limit is conjugate to $\rho_{x_s}(\gamma)$.
\end{lemma}
\begin{proof}
Plaques are rigid. If the developing map of $x_s$ is normalized such that it agrees with $D_x$ on $R_0$, it is therefore equal to $\psi_R\circ D_x$ on a plaque $R$, with $\psi_R\in\PSL_2(\R)$, and the holonomy of $\gamma$ is $\psi_{\gamma R_0}\rho_x(\gamma)$. If $R$ and $R'$ are separated by one spiralling leaf $g$, then $\psi_R^{-1}\psi_{R'}=T_g^{sk(R,R')}$, by the definition of the shear.

Now let $R=R^N$ and $Q=Q^N$ be on different sides of a lift $\tilde c$ as above. Use the upper half-plane such that the vertex of the plaques $R^j$ is $\infty$. The images of $g^+_{R^j}$ are vertical lines at $\zeta_j\in\R$, which converge monotonically to the vertical line $D_x(\tilde c)$ at $\zeta_\infty$. The plaque $R^j$ lies between the lines at $\zeta_{j-1}$ and $\zeta_j$, and its feet on both lines have the same height $\eta_j$. Therefore $|\zeta_{j-1}-\zeta_j|=\kappa_j\eta_j$, where $\kappa_j>0$ depends only on the type of the plaque. We have $\eta_j\leq C\eta_ie^{-\delta(j-i)}$ for $j\ge i$ and $\eta_j\le Ce^{-\delta j}$, because one turn around $c_i$ multiplies the heights by $e^{-\ell_i}$. If we pass from $x$ to $x_s$ and keep $R=R^N$ fixed, the height $\eta_j$, $j>N$, is multiplied by $e^{sk(R,R^j)}$, and $|k(R,R^j)|\le C(j-N)$. Hence the line of $\tilde c$ is moved from $\zeta_\infty$ to $\zeta_\infty+\zeta$ with
\[
\zeta=\pm\sum_{j>N}\kappa_j\eta_j\bigl(e^{sk(R,R^j)}-1\bigr),\qquad|\zeta|\le C|s|e^{-\delta N},
\]
if $|s|\le s_0$ and $s_0$ is small. In other words, $\psi_R^{-1}$ maps the developed image of $\tilde c$ in $x_s$ to $n_R(D_x(\tilde c))$, where $n_R$ is the parabolic isometry $z\mapsto z+\zeta$ that fixes the vertex of $R$. In the same way we obtain a parabolic isometry $n_Q$ that fixes the vertex of $Q$. The isometry $n_R^{-1}\psi_R^{-1}\psi_Qn_Q$ maps $D_x(\tilde c)$ to itself and preserves the endpoints. Since $n_R$ and $n_Q$ preserve the horocycles centred at their fixed points, the definition of $\sigma(R,Q)$ shows that it is the translation $T_{\tilde c}^{\,sk(R,Q)}$. Thus
\begin{equation}\label{eq:cross}
\psi_R^{-1}\psi_Q=n_R\,T_{\tilde c}^{\,sk(R,Q)}\,n_Q^{-1},\qquad n_R,n_Q=\id+O(|s|e^{-\delta N}).
\end{equation}
These formulas define $\psi_{\gamma R_0}$ also for complex $s$, $|s|\le s_0$.

For plaques $R_0,R_1,\dots,R_q$ such that $R_{i-1}$ and $R_i$ are separated by one spiralling leaf, additivity gives
\[
\psi_{R_q}=\prod_{i=1}^qT_{g_{R_i}^-}^{\,sk(R_{i-1},R_i)}=\Bigl(\prod_{i=1}^{q-1}T_{g_{R_i}^-}^{\,sk(R_0,R_i)}T_{g_{R_i}^+}^{\,-sk(R_0,R_i)}\Bigr)T_{g_{R_q}^-}^{\,sk(R_0,R_q)} .
\]
Consequently~\eqref{eq:product} differs from $\psi_{\gamma R_0}\rho_x(\gamma)$ only in that at every lift $\tilde c$ the factor~\eqref{eq:cross} is replaced by
\[
T_{g_R^+}^{\,-sk(R_0,R)}\,T_{g_Q^-}^{\,sk(R_0,Q)},\qquad k(R_0,Q)=k(R_0,R)+k(R,Q).
\]
Near $A$ the geodesics $g_R^+$, $\tilde c$ and $g_Q^-$ have distance $O(e^{-\delta N})$, and the exponents are bounded by $C|s|N$. Hence the difference of the two factors is $O(e^{C|s|N-\delta N})$. The products before and after them are $O(e^{C|s|N})$, and the number of lifts $\tilde c$ is fixed. The difference tends to zero uniformly if $s_0$ is small.
\end{proof}

\subsection{Convexity}\label{sec:convexity}
We keep the notation of Section~\ref{sec:product}. For a Lipschitz function $\varphi$ on the closed geodesic $b$, lifted to $A$, we put
\begin{equation}\label{eq:pairing}
\ang w\varphi_b=\sum_Rk(R_0,R)\bigl(\varphi(p_R^-)-\varphi(p_R^+)\bigr)+k(R_0,\gamma R_0)\,\varphi(p^-_{\gamma R_0}),
\end{equation}
where the sum is over all plaques that $A$ crosses between $R_0$ and $\gamma R_0$. It converges absolutely, because for $R=R^j$ or $Q^j$ the coefficient is $O(j)$ and the distance of $p_R^-$ and $p_R^+$ is $O(e^{-\delta j})$. Only the values of $\varphi$ at the points of $A$ on lifts of $\lambda_c$ enter. The pairing is linear in $w$ and $\varphi$. The set $A\cap\lambda_c$ has measure zero, and hence $\varphi(p_{R'}^-)-\varphi(p_R^+)$ is the sum of the numbers $\varphi(p_{R''}^+)-\varphi(p_{R''}^-)$ over the plaques $R''$ between $R$ and $R'$. Together with the additivity, the symmetry and the $\Gamma$-invariance of $k$ this shows that the pairing depends neither on the choice of $R_0$ nor on the direction of $b$. If $\varphi$ is supported in a segment of $A$ between two plaques $R$ and $R'$, then summation by parts shows that
\begin{equation}\label{eq:localpairing}
\ang w\varphi_b=\sum_{R''}k(R,R'')\bigl(\varphi(p_{R''}^-)-\varphi(p_{R''}^+)\bigr)+k(R,R')\,\varphi(p_{R'}^-),
\end{equation}
where the sum is over the plaques between $R$ and $R'$. The pairing then depends only on these plaques, on $k$, and on the values of $\varphi$ on the leaves between $R$ and $R'$. Let $\vartheta(p)\in(0,\pi)$ be the angle at $p\in b\cap\lambda_c$ from the direction of $b$ to the leaf, oriented to the left. The function $\vartheta$ is Lipschitz on $b\cap\lambda_c$, since the directions of the leaves of a geodesic lamination are Lipschitz functions on compact sets.

\begin{proposition}\label{prop:convex}
Let $b$ be a simple closed curve that is not one of the $c_i$, let $x\in\Teich$ and $w\in T_x\Teich$. Then $dL_b(w)=\ang w{\cos\vartheta}_b$, and for every Lipschitz function $\Phi$ on $b$
\begin{equation}\label{eq:hessbound}
\Hess^cL_b(w,w)\ge2\,\ang w{\sin(\vartheta)\,\Phi}_b-\int_b(\Phi^2+\Phi'^2)\,dt .
\end{equation}
In particular, $\Hess^cL_\nu\geq0$ on $\Teich$ for all $\nu\in\ML$.
\end{proposition}
\begin{proof}
We apply Lemma~\ref{lem:finite} to the products~\eqref{eq:product}. The geodesics that occur cross $D_x(A)$ at different points. If the leaves are listed once, with the sums of their exponents, the sums in Lemma~\ref{lem:finite} are finite partial sums of~\eqref{eq:pairing} with $\varphi=\cos\vartheta$ and $\varphi=\sin(\vartheta)\Phi$. The products converge uniformly for complex $s$ by Lemma~\ref{lem:product}, and the translation length is a holomorphic function of the trace. Hence the first two derivatives at $s=0$ converge to those of $s\mapsto L_b(x_s)$, which are $dL_b(w)$ and $\Hess^cL_b(w,w)$. With $\Phi=0$ we see that $\Hess^cL_b\ge0$, and for $b=c_i$ the Hessian vanishes. By Lemma~\ref{lem:analytic} the last statement follows by approximation.
\end{proof}
\section{Uniform estimates}\label{sec:uniform}

We need the convexity of Proposition~\ref{prop:convex} for sequences of pants decompositions whose curves become longer and longer. In this section we compare the connections $\nabla^c$ with a fixed one and show that the Hessians are bounded from below, uniformly in $c$. Fix a global chart of $\Teich$ and norms in this chart. We write $D^2f$ for the Hessian of $f$ in the chart and $\Gamma^c$ for the Christoffel symbols of $\nabla^c$, such that
\[
\Hess^cf(w,w)=D^2f(w,w)-df(\Gamma^c(w,w)).
\]

\begin{lemma}\label{lem:christoffel}
For every compact set $K\subset\Teich$ there is a constant $C$ with $|\Gamma^c|\le C$ on $K$ for all pants decompositions $c$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:flow}(d) every covector $\beta$ of norm $1$ at $x\in K$ is of the form $dL_\nu(x)$. Since $\nu\mapsto dL_\nu(x)$ is homogeneous, continuous in $(\nu,x)$ and does not vanish for $\nu\ne0$, the lamination $\nu$ belongs to a compact subset of $\ML$ that depends only on $K$. By Proposition~\ref{prop:convex} and Lemma~\ref{lem:analytic}
\[
\beta(\Gamma^c(w,w))\le D^2L_\nu(w,w)\le C|w|^2 .
\]
The same holds for $-\beta$, and hence $|\Gamma^c(w,w)|\le C|w|^2$. The bound for $\Gamma^c(w,w')$ follows by polarization, because $\nabla^c$ is torsion-free.
\end{proof}

\begin{proposition}\label{prop:uniform}
Let $x_k\to x$ in $\Teich$, let $l_k\to l$ and $\mu_k\to\mu$ in $\ML$, where $l_k$ is a weighted multicurve and $\mu_k=\sum_iS_i^kc_i^k$ with a pants decomposition $c^k$ and $S_i^k>0$. If $l$ and $\mu$ fill $S$, then there is $\kappa>0$ such that at the point $x_k$
\[
\Hess^{c^k}L_{l_k}(w,w)\ge\kappa|w|^2\qquad\text{for all }w\text{ and all large }k .
\]
\end{proposition}

The idea is the following. If the Hessian almost vanishes on $w$, then~\eqref{eq:hessbound} with small functions $\Phi$ shows that all pairings of $w$ with Lipschitz functions near the crossings of $l_k$ and $\lambda_{c^k}$ are small. Every leaf of $\lambda_{c^k}$ comes to such a crossing within a bounded time. The pairings that express $dL_b(w)$ can therefore be transported there, and $dL_b(w)$ is small for all $b$.

\begin{proof}
Suppose that the statement is false. After passing to a subsequence there are unit vectors $w_k$ at $x_k$ with $\eta_k=\Hess^{c^k}L_{l_k}(w_k,w_k)\to0$ and $w_k\to w$. We represent $x_k$ and $x$ by metrics on $S$ that converge smoothly on compact subsets of $S\setminus P$. Let $\lambda_k$ be the $x_k$-realization of $\lambda_{c^k}$. After passing to a subsequence $\lambda_k$ converges in the Hausdorff topology to an $x$-geodesic lamination $\lambda_\infty$. By Lemma~\ref{lem:distance} and Section~\ref{sec:lambdac} all leaves stay at distance at least $v_0$ from $P$. In what follows $C$ denotes constants that do not depend on $k$, and laminations are realized in $x_k$ or in $x$. Since $\mu_k\to\mu$, the support of $\mu$ is contained in $\lambda_\infty$, and every point of the support of $l$ is a limit of points of the support of $l_k$.

Every leaf $f$ of $\lambda_\infty$ crosses the support of $l$. Otherwise the closure of $f$ contains the support of some $\nu\in\ML\setminus\{0\}$. This support does not cross $\lambda_\infty$, which contains the support of $\mu$, and it does not cross the support of $l$, because crossing is an open condition and $f$ accumulates at every leaf of $\nu$. Hence $i(\nu,l)=i(\nu,\mu)=0$, a contradiction to~\eqref{eq:fill}. By compactness there is $D>0$ such that from every point of $\lambda_\infty$ one reaches, along the leaf and within distance $D$, a crossing with a leaf of $l$. Around such a crossing we choose a short open segment $\sigma$ of the leaf of $l$ whose endpoints are not on $\lambda_\infty$; this is possible, since the intersection of $\lambda_\infty$ with a transverse segment has measure zero. By compactness, finitely many such segments $\sigma_1,\dots,\sigma_q$ suffice: every point of $\lambda_\infty$ has a neighbourhood from which the leaves lead to one of the $\sigma_a$ within distance $D+1$, at angles that are bounded from below. For large $k$ the same holds for $\lambda_k$, and the endpoints of the $\sigma_a$ have a distance from $\lambda_k$ that is bounded from below. We call a segment of a component of $l_k$ \emph{close to} $\sigma_a$ if it is $C^1$-close to $\sigma_a$, with a fixed small error, so that it crosses the same leaves of $\lambda_k$ near $\sigma_a$ as $\sigma_a$. Since $\sigma_a$ is contained in the support of $l$, the $l_k$-mass of the segments that are close to $\sigma_a$ is at least some $m_0>0$ for large $k$.

The pairings of $w_k$ along the $\sigma_a$ turn out to be small. Let $\psi$ be a function on the set of leaves of $\lambda_k$ that cross $\sigma_a$. We regard it as a function on $\sigma_a\cap\lambda_k$ and assume that $|\psi|\le1$ and that its Lipschitz constant is at most $1$. By~\eqref{eq:localpairing} the function $\psi$ has a pairing $\ang{w_k}\psi_a$ along $\sigma_a$, which is the same for every segment close to $\sigma_a$. Let $d$ be a component of $l_k$ with weight $W_d$, and let $n_d$ be the number of its segments that are close to $\sigma_a$. If $n_d>0$, then $d$ crosses $\lambda_k$ and is not a leaf of $\lambda_k$. For $s\in\R$ let $\Phi$ be the function on $d$ that is equal to $s\psi/\sin\vartheta$ at the crossings of these segments with $\lambda_k$, affine between them, and that decreases to zero outside the outermost crossings before the end of the segment; by the choice of $\sigma_a$ this is possible within a distance that is bounded from below. The angle $\vartheta$ is a Lipschitz function with a constant $C$ and $\sin\vartheta$ is bounded from below. Hence $\int_d(\Phi^2+\Phi'^2)\le Cs^2n_d$, and by~\eqref{eq:hessbound} $\Hess^{c^k}L_d(w_k,w_k)\ge n_d(2s\ang{w_k}\psi_a-Cs^2)$. For the other components the Hessian is non-negative. With $M_k=\sum_dW_dn_d\ge m_0$ we obtain
\[
\eta_k\ge M_k\bigl(2s\ang{w_k}\psi_a-Cs^2\bigr)\qquad(s\in\R),\qquad\text{and hence}\qquad\ang{w_k}\psi_a^2\le C\eta_k/m_0 .
\]

We transport these pairings to closed curves. Let $b$ be a simple closed curve that is not a leaf of $\lambda_\infty$. For large $k$ it is not a leaf of $\lambda_k$, since a curve that is a component of $c^k$ for infinitely many $k$ is a leaf of $\lambda_\infty$. The $x_k$-geodesic $b$ crosses $\lambda_k$ at angles that are bounded from below. We cover $b\cap\lambda_\infty$ by finitely many short open segments $I_1,\dots,I_z$ of $b$ with endpoints outside $\lambda_\infty$, such that the leaves that cross $I_j$ lead to one segment $\sigma_{a(j)}$ within distance $D+1$, and we choose Lipschitz functions $\chi_j$ with support in $I_j$ and with $\sum_j\chi_j=1$ near $b\cap\lambda_\infty$. By Proposition~\ref{prop:convex}, $dL_b(w_k)=\sum_j\ang{w_k}{\chi_j\cos\vartheta}_b$ for large $k$. Lift $I_j$ and the strip formed by the leaf segments between $I_j$ and $\sigma_{a(j)}$ to the universal cover. The strip contains no cone point, and a leaf of $\lambda_k$ that enters it through the lift of $I_j$ between two of these segments leaves it through the lift of $\sigma_{a(j)}$. Hence the plaques between two such leaves are the same along $I_j$ and along $\sigma_{a(j)}$. Let $\psi_j$ be the function on the leaves crossing $\sigma_{a(j)}$ that has the value of $\chi_j\cos\vartheta$ at the corresponding point of $I_j$, and is zero on the leaves that do not come from the support of $\chi_j$. The map along the leaves is bi-Lipschitz with a constant $C$. A leaf that is close on $\sigma_{a(j)}$ to one that comes from the support of $\chi_j$ also crosses $I_j$, so that $\psi_j$ is Lipschitz with a constant $C$. By~\eqref{eq:localpairing} the pairings of $\chi_j\cos\vartheta$ along $b$ and of $\psi_j$ along $\sigma_{a(j)}$ are equal. Hence $|dL_b(w_k)|\le C\sqrt{\eta_k}\to0$, and $dL_b(w)=0$ at $x$.

Finally, the lamination $\lambda_\infty$ has only finitely many closed leaves. The multiples of all other simple closed curves are dense in $\ML$, because a ray $\{tb:t\geq0\}$ has empty interior. It follows that $dL_\nu(w)=0$ for all $\nu\in\ML$, and $w=0$ by Lemma~\ref{lem:flow}(d). This is a contradiction, since $|w|=1$.
\end{proof}

\begin{corollary}\label{cor:convex}
Let $l,\mu\in\ML$ fill $S$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $l$ is a weighted multicurve and $\mu=\sum_iS_ic_i$ with a pants decomposition $c$ and $S_i>0$, then $\Hess^cL_l$ is positive definite at every point of $\Teich$.
\item If $e_l(z)+e_\mu(z)=0$, then $z$ is a non-degenerate critical point of $L_l+L_\mu$, with positive definite Hessian.
\item For every $z\in\Teich$ the function $t\mapsto L_\mu(E_L^{tl}(z))$ is strictly convex on $\R$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Apply Proposition~\ref{prop:uniform} to constant sequences.

(b) Choose weighted multicurves $l_k\to l$ and $\mu_k\to\mu$ such that $\mu_k=\sum S_i^kc_i^k$ is as in Proposition~\ref{prop:uniform}, and put $f_k=L_{l_k}+L_{\mu_k}$. By~\eqref{eq:affine} the function $L_{\mu_k}$ has Hessian zero for $\nabla^{c^k}$. At the point $z$ we have $\Hess^{c^k}f_k\ge\kappa$ and, by Lemma~\ref{lem:christoffel}, $|D^2f_k-\Hess^{c^k}f_k|\le C|df_k|\to0$. Hence $D^2(L_l+L_\mu)\geq\kappa$ at $z$.

(c) We exchange the roles of $l$ and $\mu$ and choose weighted multicurves $\mu_k\to\mu$ and $l_k=\sum W_i^kc_i^k\to l$, where the $c^k$ are pants decompositions and $W_i^k>0$. The curve $t\mapsto E_L^{tl_k}(z)$ is a straight line for $\nabla^{c^k}$ with the tangent vector $e_{l_k}$. The second derivative of $L_{\mu_k}$ along it is $\Hess^{c^k}L_{\mu_k}(e_{l_k},e_{l_k})$. By Proposition~\ref{prop:uniform}, applied to sequences of points $E_L^{t_kl_k}(z)$ with $t_k$ in a compact interval, it is bounded from below by a positive constant on compact intervals, uniformly in $k$. The functions converge in $C^2$ for $k\to\infty$.
\end{proof}

Statement~(b) was proved by Kerckhoff~\cite{Ker92} when there are no cone points; see~\cite[Prop.~3.2 and Remark~3.3]{BS12}.
\section{Spaces of twist vectors along an earthquake}\label{sec:twists}

Let $(a,c)$ be a regular pair of pants decompositions, that is, let the matrix $\mathsf M=(n_{ij})$, $n_{ij}=i(c_i,a_j)$, be invertible. Let $l=\sum_jW_ja_j$ with $W_j>0$. In this section we use the coordinates $(\ell,\tau)$ of $a$. By Lemma~\ref{lem:constant} we have $\omega=\sum d\tau_j\wedge d\ell_j$, and $e_l=\sum W_j\partial/\partial\tau_j$ is a constant vector field. For $x\in\Teich$ let $x_s=E_L^{sl}(x)$, with the coordinates $(\ell,\tau+sW)$. The differentials of the earthquakes $E_L^{sl}$ are the identity in these coordinates, and we identify all tangent spaces with $\R^{2m}$. Let
\[
V_s=\spn\{e_{c_1}(x_s),\dots,e_{c_m}(x_s)\}=\bigcap_{i=1}^m\ker dL_{c_i}(x_s),\qquad s\in\R .
\]
Since the $c_i$ are disjoint and the $dL_{c_i}$ are linearly independent, $V_s$ is a Lagrangian subspace.

\begin{theorem}\label{thm:conjugate}
We have $V_s\cap V_{s'}=\{0\}$ for all $s\neq s'$.
\end{theorem}

In other words, if a non-zero combination of infinitesimal twists along the curves $c_i$ is transported by the earthquake along $l$, it is never again such a combination. The proof compares the path $V_s$ with a fixed Lagrangian subspace.

A weighted sum $\mu=\sum S_ic_i$ with $S_i>0$ and $l$ fill $S$: if $i(\nu,\mu)=0$, then $\nu=\sum\nu_ic_i$ with $\nu_i\ge0$, and if also $i(\nu,l)=0$, then $\sum_i\nu_in_{ij}=0$ for all $j$ and $\nu=0$. In particular, no $c_i$ is one of the $a_j$, since the corresponding row of $\mathsf M$ would vanish.

\subsection{Direction of the path}\label{sec:direction}
Let $v\in V_{s_0}$ and let $v_s\in V_s$ be a smooth path with $v_{s_0}=v$. The number $\omega(v_{s_0},\dot v_{s_0})$ does not depend on the choice of the path. It defines a quadratic form on $V_{s_0}$, the \emph{crossing form}~\cite{RS93}.

\begin{lemma}\label{lem:direction}
The crossing form of $V_s$ is $v\mapsto\Hess^cL_l(v,v)$ at $x_s$. It is positive definite. If $V_s$ is the graph $\{d\tau=K_s\,d\ell\}$ of a symmetric matrix $K_s$ for $s$ in an interval, then $K_s$ is strictly decreasing there.
\end{lemma}
\begin{proof}
Let $v_s=\sum_ir_ie_{c_i}(x_s)$ with constants $r_i$. Since $e_l$ is constant, $\dot v_s=\sum r_i[e_l,e_{c_i}]$. For every $k$
\[
\omega(e_{c_k},[e_l,e_{c_i}])=dL_{c_k}([e_l,e_{c_i}])=e_l(e_{c_i}L_{c_k})-e_{c_i}(e_lL_{c_k})=e_{c_i}(e_{c_k}L_l),
\]
because $e_{c_i}L_{c_k}=0$ and $e_lL_{c_k}=-e_{c_k}L_l$. The fields $e_{c_i}$ are parallel for $\nabla^c$, and the crossing form is $\sum r_ir_ke_{c_i}e_{c_k}L_l=\Hess^cL_l(v,v)$. It is positive definite by Corollary~\ref{cor:convex}(a). For a graph and the path $v_s=(\xi,K_s\xi)$ in the coordinates $(d\ell,d\tau)$ the crossing form is $-\xi\cdot\dot K_s\xi$.
\end{proof}

\subsection{The limits}\label{sec:limits}
Let $o_i(\ell)$ be the sum of the functions $o_k(\ell)$ in~\eqref{eq:Xk} over the crossings of $c_i$, and let $G_i(\ell)=2\sum\log\cosh(\rho_k/2)$ be the sum over the arcs of $c_i$ in the pairs of pants of $a$. By Lemma~\ref{lem:trace}
\begin{equation}\label{eq:Lci}
L_{c_i}=\pm\Bigl(\sum_jn_{ij}\tau_j+o_i(\ell)\Bigr)+G_i(\ell)+O(e^{-\min_j|\tau_j|})
\end{equation}
with all derivatives, if all $\tau_j$ tend to $+\infty$, or all to $-\infty$. For $|s|$ large $V_s$ is therefore the graph of a matrix $K_s$, and the limits $K_\pm=\lim_{s\to\pm\infty}K_s$ exist and satisfy
\begin{equation}\label{eq:Kdifference}
\mathsf MK_\pm=-\frac{\partial o}{\partial\ell}\mp\frac{\partial G}{\partial\ell},\qquad K_+-K_-=-2\mathsf M^{-1}\frac{\partial G}{\partial\ell}.
\end{equation}
The matrices $K_\pm$ are symmetric, since $V_s$ is Lagrangian.

The curves $c_i$ are disjoint, and in each pair of pants $Y$ of $a$ all their arcs belong to one of the maximal systems of Section~\ref{sec:pants}. The numbers of arcs in the classes of the system are linear functions of the numbers of endpoints on the boundary curves. If $c_i$ has $n_1,n_2,n_3$ endpoints on the boundary curves of $Y$, then the number $x_{jk}$ of arcs in the class $\langle jk\rangle$ is
\begin{align*}
&x_{12}=\tfrac12(n_1+n_2-n_3),\ x_{13}=\tfrac12(n_1+n_3-n_2),\ x_{23}=\tfrac12(n_2+n_3-n_1),&&\text{system }\{12,13,23\},\\
&x_{12}=n_2,\ x_{13}=n_3,\ x_{11}=\tfrac12(n_1-n_2-n_3),&&\text{system }\{11,12,13\},\\
&x_{12}=n_2,\ x_{11}=\tfrac12(n_1-n_2),&&\text{system }\{12,11\},\\
&x_{11}=\tfrac12n_1,&&\text{system }\{11\}.
\end{align*}
Therefore there are functions $u_j^Y$ of the boundary lengths of $Y$, which do not depend on $i$, such that the contribution of $Y$ to $G_i$ is $\sum_jn_ju_j^Y$. Summing over all pairs of pants we obtain $G=\mathsf Mu$ with $u=(u_1,\dots,u_m)$, where $u_j$ is the sum of the two functions for the two sides of $a_j$. Thus $K_+-K_-=-2\,\partial u/\partial\ell$.

\begin{lemma}\label{lem:concave}
Let $Y$ be a pair of pants of $a$ with the half-lengths $\alpha_j=\ell_j/2$. The quadratic form $Q_Y(\xi)=\sum_{j,k}(\partial u_j^Y/\partial\alpha_k)\xi_j\xi_k$ is negative definite. Consequently $K_+-K_-$ is positive definite.
\end{lemma}

For three boundary curves and the system $\{12,13,23\}$ this is the concavity statement~\cite[Cor.~2.2]{Luo07} of Luo. Indeed, $x_{12}$, $x_{13}$, $x_{23}$ are the same linear functions of $n_1,n_2,n_3$ as his parameters are of the sides $\alpha_1,\alpha_2,\alpha_3$ of the hexagon, and $\sum_ju_j^Yd\alpha_j$ is twice his closed $1$-form. The following proof covers all cases.

\begin{proof}
Consider first three boundary curves. Let $\sigma=\frac12\sum\alpha_j$ and $\Sigma=\xi_1+\xi_2+\xi_3$. By Lemma~\ref{lem:arcs}(a) and the formulas for $x_{jk}$
\begin{align*}
\sum_jn_ju_j^Y={}&\tfrac12(n_1+n_2+n_3)\log\cosh\sigma+\tfrac12\sum_k\epsilon_k(n_1+n_2+n_3-2n_k)\log\cosh(\sigma-\alpha_k)\\
&-\sum_jn_j\log\sinh\alpha_j+\text{const},
\end{align*}
where $\epsilon_1=\epsilon_2=\epsilon_3=1$ for the system $\{12,13,23\}$, and $\epsilon_1=-1$, $\epsilon_2=\epsilon_3=1$ for $\{11,12,13\}$. The constant is a linear function of the $n_j$. It follows that
\[
Q_Y(\xi)=\tfrac14\tanh(\sigma)\,\Sigma^2+\tfrac14\sum_k\epsilon_k\tanh(\sigma-\alpha_k)(\Sigma-2\xi_k)^2-\sum_j\coth(\alpha_j)\,\xi_j^2 .
\]
Since $|\tanh|<1$ and $\Sigma^2+\sum_k(\Sigma-2\xi_k)^2=4\sum\xi_j^2$, we have $Q_Y(\xi)\le\sum_j(1-\coth\alpha_j)\xi_j^2$, which is negative for $\xi\ne0$.

If $Y$ has one cone point, let $\varkappa=\cos(\theta/2)>0$ and $C_\pm=\cosh(\alpha_1\pm\alpha_2)$. For the system $\{12,11\}$ Lemma~\ref{lem:arcs}(b) gives
\[
\sum_jn_ju_j^Y=\tfrac12(n_1+n_2)\log(\varkappa+C_+)+\tfrac12(n_1-n_2)\log(\varkappa+C_-)-\sum_jn_j\log\sinh\alpha_j+\text{const},
\]
and for $\{12,22\}$ the second term has the opposite sign. With $\mathsf T_\pm=\sinh(\alpha_1\pm\alpha_2)/(\varkappa+C_\pm)$
\[
Q_Y(\xi)=\tfrac12\mathsf T_+(\xi_1+\xi_2)^2\pm\tfrac12\mathsf T_-(\xi_1-\xi_2)^2-\sum_j\coth(\alpha_j)\,\xi_j^2 .
\]
Since $|\mathsf T_\pm|<1$, we obtain the same bound as before.

There remains the case of two cone points. Let $\varkappa,\varkappa'>0$ be as in Lemma~\ref{lem:arcs}(c), and put $\mathsf c=\cosh\alpha_1$, $\mathsf s=\sinh\alpha_1$ and $\mathsf N=\mathsf s^2+\varkappa^2+\varkappa'^2+2\mathsf c\varkappa\varkappa'$. Then $u_1^Y=\frac12\log\mathsf N-\log\mathsf s$ and
\[
\frac{du_1^Y}{d\alpha_1}=-\frac{\mathsf c(\varkappa^2+\varkappa'^2)+\varkappa\varkappa'(\mathsf c^2+1)}{\mathsf s\,\mathsf N}<0 .
\]

Every $a_j$ is a boundary curve of some $Y$. If both sides of $a_j$ belong to the same $Y$, the two corresponding variables $\xi$ are equal, and $Q_Y$ is still negative for $\xi\ne0$. Hence $\partial u/\partial\ell$ is negative definite.
\end{proof}

If both angles tend to $\pi$, then $\varkappa,\varkappa'\to0$ and the last derivative tends to zero.

\subsection{Intersections with the twist directions of \texorpdfstring{$a$}{a}}\label{sec:count}
Let $Z=\spn\{\partial/\partial\tau_1,\dots,\partial/\partial\tau_m\}=\{d\ell=0\}$.

\begin{lemma}\label{lem:count}
For every $x\in\Teich$ we have $\sum_{s\in\R}\dim(V_s\cap Z)=m$.
\end{lemma}
\begin{proof}
The space $V_s\cap Z$ is the kernel of the matrix $\mathsf P_s=(\partial L_{c_i}/\partial\tau_j)(x_s)$. By~\eqref{eq:Lci} we have $\mathsf P_s\to\pm\mathsf M$ for $s\to\pm\infty$, uniformly for $x$ in compact sets. Hence all intersections occur in a bounded interval. By Lemma~\ref{lem:direction} their crossing forms are positive definite. The sum is therefore finite and equal to the intersection number of the path with the Lagrangian subspaces that are not transverse to $Z$~\cite{RS93}. It is invariant under homotopies for which the ends stay transverse to $Z$, and thus it does not depend on $x\in\Teich$. We compute it for a point $x$ with small $\ell$.

Fix $\tau\in\R^m$ such that the numbers $-\tau_j/W_j$ are different, and let $\ell\to0$. By Lemma~\ref{lem:arcs} all lengths $\rho_k$ tend to infinity; for $\rho_{11}$ in case~(c) this uses $\varkappa,\varkappa'>0$. The functions $o_k(\ell)$ tend to zero, because the feet of the perpendiculars on $a_j$ and their translates that enter into $X_k$ differ by bounded multiples of $\ell_j$. In~\eqref{eq:trace} we have $\cosh(\rho_k/2)=\frac12e^{\rho_k/2}(1+o(1))$ and $\sinh(\rho_k/2)=\frac12e^{\rho_k/2}(1+o(1))$. All summands are positive, and hence
\[
2\cosh\frac{L_{c_i}}2=(1+o(1))\prod_ke^{\rho_k/2}\cosh\frac{X_k}2,
\]
where the error is uniform in $\tau\in\R^m$. The same holds for the derivatives with respect to $\tau$ of the logarithms, since the $\tau$-derivatives of the quotients of the summands of~\eqref{eq:trace} by their sum are bounded. The right side tends to infinity uniformly, and
\[
\frac{\partial L_{c_i}}{\partial\tau_j}=n_{ij}\tanh\frac{\tau_j}2+o(1)
\]
in $C^1$ with respect to $\tau$, uniformly on $\R^m$. Therefore $\mathsf M^{-1}\mathsf P_s$ is the sum of the diagonal matrix with entries $\tanh((\tau_j+sW_j)/2)$ and of a matrix that is small in $C^1$, uniformly in $s\in\R$. For small $\ell$ it is singular exactly once near each of the $m$ numbers $-\tau_j/W_j$, with a one-dimensional kernel, and nowhere else.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:conjugate}}\label{sec:proofconjugate}
Suppose that $V_{s_0}\cap V_{s_1}\ne\{0\}$ with $s_0\neq s_1$. The crossing form of the path $V_s$ at $s_1$ is positive definite. Hence $s_1$ is an isolated time of intersection with $V_{s_0}$, and it contributes $\dim(V_{s_0}\cap V_{s_1})>0$ to the Maslov index. This contribution does not change under small changes of $V_{s_0}$, and therefore the path has an intersection with $V_{s_0'}$ close to $s_1$ for all $s_0'$ close to $s_0$. The set of $s$ with $V_s\cap Z\neq\{0\}$ is finite, and after a small change of $s_0$ we may assume that $V_{s_0}$ is the graph of a symmetric matrix $K_0$. Choose $T>|s_0|,|s_1|$ so large that $V_s$ is a graph for $|s|\ge T$, that all intersections with $Z$ occur for $|s|<T$, and that $K_T>K_{-T}$, which is possible by Lemma~\ref{lem:concave}. We may also assume that $K_{\pm T}-K_0$ are invertible.

We extend the path $V_s$, $|s|\le T$, to a loop by the graphs of $(1-r)K_T+rK_{-T}$, $0\le r\le1$. These matrices are decreasing in $r$, so that the crossing forms on this part are also positive definite. The Maslov index of a loop of Lagrangian subspaces does not depend on the subspace with which one intersects it~\cite{RS93}. With $Z$ we obtain $m$ by Lemma~\ref{lem:count}, since graphs are transverse to $Z$. With $V_{s_0}$ we obtain
\[
m=\sum_{|s|\le T}\dim(V_s\cap V_{s_0})+\bigl(p(K_T-K_0)-p(K_{-T}-K_0)\bigr),
\]
where $p$ is the number of positive eigenvalues. The last bracket is not negative, because $K_T>K_{-T}$. Hence $\sum_{|s|\le T}\dim(V_s\cap V_{s_0})\le m$. The term with $s=s_0$ is equal to $m$. Hence there is no other intersection, in contradiction to the intersection near $s_1$.\qed
\section{Infinitesimal rigidity}\label{sec:rigidity}

Let $M=(x,y)$ be a non-Fuchsian spacetime with the bending laminations $l$ and $\mu$. By~\eqref{eq:system}, $x$ is a fixed point of $E_L^{2l}\circ E_L^{2\mu}$. We consider the differential
\begin{equation}\label{eq:Psi}
\Psi_M=d_yE_L^{2l}\circ d_xE_L^{2\mu}\colon T_x\Teich\to T_x\Teich ,
\end{equation}
where $l$ and $\mu$ are kept fixed.

\begin{theorem}\label{thm:rigidity}
If $M$ is not Fuchsian, then $1$ is not an eigenvalue of $\Psi_M$.
\end{theorem}

We first treat the case in which $l$ and $\mu$ are supported on a regular pair of pants decompositions, by means of Theorem~\ref{thm:conjugate}. Then we show that such pairs are dense, and we use the uniform estimates of Section~\ref{sec:uniform} for the passage to the limit. We call $(l,\mu)$ \emph{regular} if $l=\sum_jW_ja_j$ and $\mu=\sum_iS_ic_i$ with a regular pair $(a,c)$ and $W_j,S_i>0$.

\subsection{Regular pairs}\label{sec:regular}

\begin{proposition}\label{prop:regular}
Let $\Bend(M)=(l,\mu)$ be regular, and let $\phi_s$ be the differential of $E_L^{sl}$ at $y$, written in the coordinates $(\ell,t)$ of $\lambda_c$. Then $1$ is not an eigenvalue of $\phi_s$ for any $s>0$. In particular, $1$ is not an eigenvalue of $\Psi_M$.
\end{proposition}
\begin{proof}
We use the coordinates $(\ell,t)$ of $\lambda_c$, in which $\omega=\sum dt_i\wedge d\ell_i$. Put $y_\sigma=E_L^{\sigma l}(y)$ and $H=L_l$. The Hessian of $H$ in these coordinates is positive definite at all points by Corollary~\ref{cor:convex}(a), since $l$ and $\mu$ fill $S$. We denote its blocks at $y_\sigma$ by $H_{\ell\ell}$, $H_{\ell t}=H_{t\ell}^T$ and $H_{tt}$. The Hamiltonian system for $H$ is $\ell'=-H_t$, $t'=H_\ell$. Hence $(q(\sigma),r(\sigma))=\phi_\sigma(q(0),r(0))$, with $q=d\ell$ and $r=dt$, satisfies
\[
q'=-H_{t\ell}q-H_{tt}r,\qquad r'=H_{\ell\ell}q+H_{\ell t}r .
\]
These are the Euler--Lagrange equations, with the momentum $-r=H_{tt}^{-1}(q'+H_{t\ell}q)$, of the functional
\[
\mathcal I(q)=\int_0^s\Bigl(\tfrac12(q'+H_{t\ell}q)\cdot H_{tt}^{-1}(q'+H_{t\ell}q)-\tfrac12q\cdot H_{\ell\ell}q\Bigr)d\sigma .
\]

We first consider paths with fixed ends. Suppose that $q(0)=0$ and $r(0)\neq0$. Then the initial vector belongs to the span of the $\partial/\partial t_i=e_{c_i}$ at $y$. If $q(\sigma)=0$ for some $\sigma>0$, then its image under $d_yE_L^{\sigma l}$ belongs to the span of the $e_{c_i}$ at $y_\sigma$. This contradicts Theorem~\ref{thm:conjugate}. There are therefore no conjugate points in $(0,s]$, and by the classical theorem of Jacobi $\mathcal I$ is positive definite on the paths in $H^1([0,s])$ that vanish at $0$ and $s$.

Suppose now that $\phi_s$ has a non-zero fixed vector. The corresponding solution satisfies $q(0)=q(s)=:z$ and $r(0)=r(s)$. If $z=0$, then $q(s)=0$ and $r(0)\ne0$, which has been excluded. Let $z\neq0$. The solution $q$ is the minimum of $\mathcal I$ among all paths with the ends $z$, by the positivity for fixed ends. Comparison with the constant path $z$ gives
\[
\mathcal I(q)\le\mathcal I(z)=-\frac12\int_0^sz\cdot\bigl(H_{\ell\ell}-H_{\ell t}H_{tt}^{-1}H_{t\ell}\bigr)z\,d\sigma<0,
\]
because the Schur complement of a positive definite matrix is positive definite. On the other hand, the integrand is homogeneous of degree two, and integration by parts for the solution $q$ gives $2\mathcal I(q)=[-r\cdot q]_0^s$. Thus every solution with $q(0)=q(s)=z\ne0$ satisfies
\begin{equation}\label{eq:increase}
z\cdot(r(s)-r(0))=-2\,\mathcal I(q)>0 .
\end{equation}
This contradicts $r(0)=r(s)$.

Finally, $E_L^{2\mu}$ is a translation in the coordinates $(\ell,t)$, and its differential is the identity. Hence the matrix of $\Psi_M$ is $\phi_2$.
\end{proof}

The inequality~\eqref{eq:increase} has a geometric meaning.

\begin{corollary}\label{cor:monotone}
Let $\Bend(M)=(l,\mu)$ be regular, with $\mu=\sum_iS_ic_i$. The solutions $M'=(x',y')$ of $y'=E_R^{2l}(x')=E_L^{2\mu'}(x')$ near $M$, where $l$ is fixed and $\mu'=\sum_iS_i'c_i$, form a smooth submanifold with the coordinates $S'=(S_1',\dots,S_m')$. Let $L_i=L_{c_i}(x')=L_{c_i}(y')=L_{c_i}(m'_-)$. The matrix $(\partial L_i/\partial S_j')$ is symmetric and negative definite. In particular,
\[
\sum_{i=1}^mdL_i\,dS_i'<0
\]
on every non-zero tangent vector.
\end{corollary}
\begin{proof}
The point $x'$ is a fixed point of $E_L^{2l}\circ E_L^{2\mu'}$, which depends smoothly on $S'$. By Proposition~\ref{prop:regular} and the implicit function theorem it is a smooth function of $S'$ near $M$. The three lengths are equal, because twists along the $c_i$ preserve $L_{c_i}$. Consider a tangent vector with the components $\dot S$, and let $(z,r(0))$ and $(z,r(2))$ be the variations of $y'$ and of $x'=E_L^{2l}(y')$ in the coordinates $(\ell,t)$. Since $y'=E_L^{2\mu'}(x')$, we have $r(0)-r(2)=2\dot S$. If $z=0$, the variation vanishes by the argument for fixed ends, and $\dot S=0$. Otherwise~\eqref{eq:increase} gives $z\cdot\dot S<0$. Let $z_1,z_2$ and $\dot S_1,\dot S_2$ belong to two tangent vectors. Since $E_L^{2l}$ preserves $\omega=\sum dt_i\wedge d\ell_i$, the values of $\omega$ on the variations of $x'$ and of $y'$ coincide, and the difference is $-2(\dot S_1\cdot z_2-\dot S_2\cdot z_1)=0$. This is the symmetry.
\end{proof}

For the bending angles and the lengths of the pleating curves of hyperbolic $3$-manifolds, Choi and Series proved the corresponding statement~\cite[Prop.~6.6 and Cor.~6.7]{ChS06}. In the corollary only the past lamination varies.

\subsection{Density of regular pairs}\label{sec:density}
Let $a$ and $c$ be pants decompositions. We describe the curves $c_i$ relative to $a$ by integers, as in the classification of multicurves by Dehn and Thurston; see~\cite[Exp.~4, Thm.~7]{FLP}. Fix $x\in\Teich$. In every pair of pants of $a$ we choose a maximal system of arcs that contains the classes of all arcs of $c_1,\dots,c_m$. For every $a_j$ we fix one side as the \emph{near side}. On a lift $\tilde a_j$ we use the length divided by $\ell_j$ as a coordinate, increasing to the left as seen from the near side. The perpendiculars in the chosen classes have finitely many ends on each side of $a_j$. The feet that belong to an end $e$ have the coordinates $\varphi_e+p$, $p\in\Z$, for a number $\varphi_e$ that we fix. When $c_i$ crosses $a_j$, a perpendicular on the near side with the foot $\varphi_e+p$ is followed or preceded by a perpendicular on the far side with the foot $\varphi_{e'}+p'$. The integer $p'-p$ does not depend on the direction of $c_i$ and on the lift. Let $n_j(c_i)=i(c_i,a_j)$, and let $t_j(c_i)$ be the sum of the numbers $p'-p$ over all crossings of $c_i$ with $a_j$. If $c_i=a_j$, we put $t_j(c_i)=-1$ and $t_k(c_i)=0$ for $k\ne j$. This gives vectors $n(c_i),t(c_i)\in\Z^m$. For $z\in\R^m$ let
\[
n(z)=\sum_iz_in(c_i),\qquad t(z)=\sum_iz_it(c_i).
\]

\begin{lemma}\label{lem:DT}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $n(z)=0$ and $t(z)=0$, then $z=0$.
\item If $n(z)=0$, then $t(z)\cdot n(c_k)=0$ for all $k$.
\item Let $b$ be a simple closed curve that is not one of the $a_j$, and let $b^N$ be as in Section~\ref{sec:asymptotic}. There are $N_0$ and a linear function $\Lambda_b$ on $\R^m$ such that, if $N_j\ge N_0$ for all $j$, then for all $i$
\[
i(b^N,c_i)=\sum_ji(b,a_j)\bigl(N_jn_j(c_i)-t_j(c_i)\bigr)+\Lambda_b(n(c_i)).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
We use repeatedly that the number of arcs of $c_i$ in each class, and hence the number of ends of each type at $a_j$, is a linear function of $n(c_i)$; see Section~\ref{sec:limits}.

(a) The solutions form a rational subspace, and we may assume that $z\in\Z^m$. If $c_i=a_j$, then $n_j(c_k)=t_j(c_k)=0$ for $k\ne i$, and $t_j(z)=-z_i$. Hence $z_i=0$. We may thus assume that $c_i$ is not one of the $a_j$ if $z_i\neq0$. The multicurves $c^+=\sum_{z_i>0}z_ic_i$ and $c^-=\sum_{z_i<0}|z_i|c_i$ have the same number of crossings with every $a_j$. They have therefore the same number of arcs in every class, and they are isotopic in every pair of pants. At $a_j$ the disjoint strands define a bijection from the ends on the near side to those on the far side, whose lift to $\tilde a_j$ preserves the order. Such bijections differ by shifts, and a shift by one position changes the sum of the numbers $p'-p$ by one. Since $c^+$ and $c^-$ have the same sum $t_j$, they are isotopic. Their components are different, and hence $z=0$.

(b) Let $h_{c_i}$ be the asymptotic length function with respect to $a$, and put $h_{c_i}=-\ell_j$ if $c_i=a_j$. When $x$ varies in $\Teich$, the difference of the coordinates of two feet on the same side of $a_j$ is a function of $\ell$, and the positions of the far side relative to the near side are shifted by $\tau_j/\ell_j$. The numbers $X_k$ that belong to the crossings with $a_j$ are the differences of the feet, multiplied by $\ell_j$. By~\eqref{eq:hb} there are functions $w_j$ of $\ell$, which do not depend on $i$, such that
\[
h_{c_i}=\sum_j\bigl(n_j(c_i)(\tau_j+w_j(\ell))+t_j(c_i)\ell_j\bigr).
\]
If $n(z)=0$, then $\sum_iz_ih_{c_i}=\sum_jt_j(z)\ell_j$. By Lemma~\ref{lem:bracket}, $\omega(X_{h_{c_k}},X_{h_{c_i}})=0$ for all $i$ and $k$, and $\omega(X_{h_{c_k}},e_{a_j})=n_j(c_k)$. Hence $0=\sum_jt_j(z)n_j(c_k)$. If $c_k$ is one of the $a_j$, then $n(c_k)=0$.

(c) If $c_i=a_j$, then both sides are equal to $i(b,a_j)$. Otherwise let $A$ be a lift of the geodesic $b^N$, and let $\tilde a^k$, $k\in\Z$, be the lifts of curves of $a$ that it crosses, in this order. Let $r$ be the number of crossings in one period. The number $i(b^N,c_i)$ is the number of lifts $B$ of $c_i$ that cross $A$, up to the stabilizer of $A$. Let $\tilde a^k$ be a lift of $a_j$, with the coordinate that increases to the left as seen from the side on which $A$ arrives; if this is the far side, we reverse the sign of the coordinate, and the numbers $p'-p$ remain the same if the roles of the two sides are exchanged. Let $u_k$ and $u_k'$ be the coordinates of the feet at which the perpendiculars of $A$ arrive at $\tilde a^k$ and leave it. For a lift $B$ of $c_i$ that crosses $\tilde a^k$, let $v$ and $v'$ be the coordinates of its feet on the same two sides. The number $u_k'-u_k$ is $N_j$ plus a constant, and $v'-v$ is bounded.

Two perpendiculars that start on the same side of $\tilde a^k$ with different feet are disjoint, also if their classes do not belong to a common maximal system, because both are orthogonal to $\tilde a^k$. They end at different lifts of curves of $a$, which are disjoint and are ordered in the same way as the feet. If $v'>u_k'$, then $B$ leaves $\tilde a^k$ to the left of $A$, and similarly for the other side. Suppose that $B$ crosses $A$. The lifts $\tilde a^k$ that both of them cross are consecutive. There are at most two for large $N$, because for a middle one we would have $v=u_k$ and $v'=u_k'$. If there is exactly one, then $A$ and $B$ cross if and only if $v>u_k$ and $v'<u_k'$; the opposite inequalities are impossible for large $N$. If $\tilde a^k$ and $\tilde a^{k+1}$ are the common ones, then $v'=u'_k$ at $\tilde a^k$ and $v=u_{k+1}$ at $\tilde a^{k+1}$, and $A$ and $B$ always cross. Finally, there are lifts $B$ that cross $A$ but none of the $\tilde a^k$. They contain a lift of an arc of $c_i$ that separates $\tilde a^k$ from $\tilde a^{k+1}$ in a component of the preimage of a pair of pants, and their number is a linear function of the numbers of arcs in the different classes, with coefficients that do not depend on $N$.

It remains to count, for $k=1,\dots,r$, the lifts $B$ with $v\ge u_k$ and $v'\le u_k'$, where $B$ is counted with the weight $\frac12$ in the case of one equality. A crossing of $c_i$ with $a_j$ determines a family of lifts with $(v,v')=(\varphi_e+p+q,\varphi_{e'}+p'+q)$, $q\in\Z$, in the notation for the case that $A$ arrives on the near side. With $\langle\!\langle u\rangle\!\rangle=\frac12(\lfloor u\rfloor+\lceil u\rceil)$ their number is
\[
\langle\!\langle u_k'-\varphi_{e'}\rangle\!\rangle-\langle\!\langle u_k-\varphi_e\rangle\!\rangle-(p'-p)
=N_j-(p'-p)+\text{a constant that depends only on }k,e,e',
\]
where the constant is the sum of a function of $(k,e)$ and of a function of $(k,e')$. The sum over all crossings of $c_i$ with $a_j$ is $N_jn_j(c_i)-t_j(c_i)$ plus a linear function of the numbers of ends of each type. The number of $k\in\{1,\dots,r\}$ for which $\tilde a^k$ is a lift of $a_j$ is $i(b,a_j)$. Summation over $k$ proves~(c).
\end{proof}

\begin{proposition}\label{prop:dense}
Regular pairs $(l,\mu)$ are dense in $\ML\times\ML$.
\end{proposition}
\begin{proof}
It is enough to approximate $(l,\mu)$ with $l=\sum W_ja_j$ and $\mu=\sum S_ic_i$, where $a$ and $c$ are pants decompositions and all weights are positive. Choose a pants decomposition $b$ such that the matrix $\mathsf B$ with the entries $\mathsf B_{kj}=i(b_k,a_j)$ is invertible, by Lemma~\ref{lem:regularexists}. No $b_k$ is one of the $a_j$. For $R>0$ let $N_j$ be the integer part of $RW_j/\sum_k\mathsf B_{kj}$, and let $b^N=(b_1^N,\dots,b_m^N)$, a pants decomposition. For every simple closed curve $\beta$ we have $i(b_k^N,\beta)=\sum_jN_j\mathsf B_{kj}i(a_j,\beta)+O(1)$ for $R\to\infty$ by~\cite[Prop.~3.4]{FM12}, and therefore $\frac1R\sum_kb_k^N\to\sum_jW_ja_j$. We show that the pair $(b^N,c)$ is regular for large $R$. Suppose that $z\in\R^m$ satisfies $\sum_iz_ii(b_k^N,c_i)=0$ for all $k$. By Lemma~\ref{lem:DT}(c) there is a matrix $\Lambda$, which does not depend on $N$, with
\[
\mathsf B\,(\mathsf N\,n(z)-t(z))+\Lambda\,n(z)=0,\qquad\text{that is,}\qquad(\mathsf N+\mathsf B^{-1}\Lambda)\,n(z)=t(z),
\]
where $\mathsf N$ is the diagonal matrix with the entries $N_j$. Let $\mathcal K$ be the kernel of $z\mapsto n(z)$ and $\mathcal W$ a complement of $\mathcal K$ in $\R^m$. Write $z=z'+z''$ with $z'\in\mathcal K$, $z''\in\mathcal W$, and put $u=n(z)=n(z'')$. By Lemma~\ref{lem:DT}(b), $u\cdot t(z')=0$. Hence
\[
u\cdot(\mathsf N+\mathsf B^{-1}\Lambda)u=u\cdot t(z'')\le C|u||z''|\le C'|u|^2,
\]
since $n$ is injective on $\mathcal W$. For large $R$ this implies $u=0$. Then $z\in\mathcal K$ and $t(z)=0$, and $z=0$ by Lemma~\ref{lem:DT}(a).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:rigidity}}\label{sec:proofrigidity}
Let $\mathcal D\subset X$ be the set of all $M$ for which $1$ is an eigenvalue of $\Psi_M$. By Lemma~\ref{lem:flow}(a) and the continuity of $\Bend$ it is closed in $X$. By Proposition~\ref{prop:regular} it contains no $M$ for which $\Bend(M)$ is regular.

\emph{Step 1. No point of $\mathcal D$ is a limit of points $M_k$ for which $\Bend(M_k)$ is regular.} Suppose that $M_k=(x_k,y_k)\to M=(x,y)\in\mathcal D$, where $\Bend(M_k)=(l_k,\mu_k)$ is regular and $\mu_k$ is supported on the pants decomposition $c^k$. Then $(l_k,\mu_k)\to(l,\mu)=\Bend(M)$, and $l$ and $\mu$ fill $S$ by Proposition~\ref{prop:fill}. For $|\sigma|\le1$ let $x^k_\sigma=E_L^{\sigma l_k}(x_k)$, let $\mathsf Q^k_\sigma\colon T_{x^k_\sigma}\Teich\to T_{x_k}\Teich$ be the parallel transport with respect to the flat connection $\nabla^{c^k}$, and
\[
\Psi^k_\sigma=\mathsf Q^k_\sigma\circ d_{x_k}E_L^{\sigma l_k}\circ d_{y_k}E_L^{2l_k}\circ d_{x_k}E_L^{2\mu_k}.
\]
In the coordinates of $\lambda_{c^k}$ the parallel transport is the identity, and so is the last factor. The matrix of $\Psi^k_\sigma$ in these coordinates is $\phi_{2+\sigma}$ in the notation of Proposition~\ref{prop:regular}, and therefore $1$ is not an eigenvalue of $\Psi_\sigma^k$ for $|\sigma|\le1$. Moreover, since $\nabla^{c^k}\omega=0$,
\[
\frac d{d\sigma}\Psi^k_\sigma=\mathsf J\mathsf H^k_\sigma\Psi^k_\sigma,\qquad\omega(\mathsf J\mathsf H^k_\sigma v,\cdot)=\mathsf H^k_\sigma(v,\cdot),
\]
where $\mathsf H^k_\sigma$ is the form $\Hess^{c^k}L_{l_k}$ at $x_\sigma^k$, transported to $T_{x_k}\Teich$ by $\mathsf Q_\sigma^k$. By Lemma~\ref{lem:christoffel} the maps $\mathsf Q^k_\sigma$ and their inverses are uniformly bounded. By Lemmas~\ref{lem:analytic} and~\ref{lem:christoffel} and by Proposition~\ref{prop:uniform}, applied to sequences of points $x^k_{\sigma_k}$, there is $\kappa>0$ with
\begin{equation}\label{eq:Hbounds}
\kappa|v|^2\le\mathsf H^k_\sigma(v,v)\le\kappa^{-1}|v|^2\qquad(|\sigma|\le1)
\end{equation}
for all large $k$. In the fixed global chart of $\Teich$ we regard $\Psi_\sigma^k$ as matrices. They are uniformly Lipschitz in $\sigma$, and $\Psi_0^k\to\Psi_M$.

Consider $T_{x_k}\Teich\oplus T_{x_k}\Teich$ with the symplectic form $\Omega=(-\omega)\oplus\omega$. The diagonal and the graph $\mathcal G^k_\sigma$ of $\Psi^k_\sigma$ are Lagrangian. Choose a Lagrangian subspace that is transverse to the diagonal and to the graph of $\Psi_M$ at $x$, and nearby ones at $x_k$ that converge to it. There is $\sigma_0>0$ such that for large $k$ and $|\sigma|\le\sigma_0$ it remains uniformly transverse to $\mathcal G_\sigma^k$. Lagrangian subspaces that are transverse to it are graphs over the diagonal, and they correspond to symmetric bilinear forms on the diagonal, with the diagonal itself as the zero form. Let $\mathsf Z_\sigma^k$ be the form that corresponds to $\mathcal G_\sigma^k$. Its kernel is the intersection of $\mathcal G^k_\sigma$ with the diagonal, that is, the space of fixed vectors of $\Psi_\sigma^k$. The derivative of $\mathsf Z^k_\sigma$ is, up to a sign that depends only on the conventions, the crossing form of the path $\mathcal G^k_\sigma$. On $(v,\Psi_\sigma^kv)$ this form has the value
\[
\Omega\bigl((v,\Psi^k_\sigma v),(0,\mathsf J\mathsf H^k_\sigma\Psi^k_\sigma v)\bigr)=-\mathsf H^k_\sigma(\Psi^k_\sigma v,\Psi^k_\sigma v).
\]
By~\eqref{eq:Hbounds} we may assume, after a change of sign, that $\mathsf Z^k_\sigma-\mathsf Z^k_{\sigma'}\ge\kappa'(\sigma-\sigma')$ for $-\sigma_0\le\sigma'\le\sigma\le\sigma_0$, with $\kappa'>0$ independent of $k$.

Since $M\in\mathcal D$, the limit of $\mathsf Z^k_0$ has a kernel. For some $j$ the $j$-th eigenvalue $\zeta_j$, in increasing order, satisfies $\zeta_j(\mathsf Z_0^k)\to0$ along a subsequence. By monotonicity $\zeta_j(\mathsf Z^k_{\sigma_0})\ge\zeta_j(\mathsf Z^k_0)+\kappa'\sigma_0>0$ and $\zeta_j(\mathsf Z^k_{-\sigma_0})<0$ for large $k$. By continuity $\mathsf Z^k_\sigma$ has a kernel for some $|\sigma|<\sigma_0$, and $1$ is an eigenvalue of $\Psi^k_\sigma$. This is a contradiction.

\emph{Step 2. $\mathcal D$ is open and closed in $X$.} Let $M=(x,y)\in X\setminus\mathcal D$. The map $\Bend$ is injective near $M$. Otherwise there are $M_k\neq M_k'$ that converge to $M$ with $\Bend(M_k)=\Bend(M'_k)=(l_k,\mu_k)$. Their first components $x_k\ne x_k'$ are fixed points of $E_L^{2l_k}\circ E_L^{2\mu_k}$. These maps converge in $C^1$ near $x$ to $E_L^{2l}\circ E_L^{2\mu}$, for which $1$ is not an eigenvalue of the differential at $x$. This is impossible. Since $X$ and $\ML\times\ML$ are manifolds of dimension $4m$, $\Bend$ is open near $M$ by invariance of domain. By Proposition~\ref{prop:dense} every neighbourhood of $M$ contains points $M'$ for which $\Bend(M')$ is regular. If $\mathcal D$ contained a limit of points of $X\setminus\mathcal D$, it would also contain a limit of points $M'$ of this kind, in contradiction to Step~1. Hence $X\setminus\mathcal D$ is closed in $X$.

\emph{Step 3. $\mathcal D\ne X$.} The set $X$ is connected, because the diagonal has codimension $2m\ge2$. By Proposition~\ref{prop:regular} it is enough to find a point $M\in X$ for which $\Bend(M)$ is regular. Let $(l,\mu)$ be a regular pair. By Lemma~\ref{lem:properlength}, $L_l+L_\mu$ has a minimum $m_0$. There $e_l+e_\mu=0$, and the Hessian is positive definite by Corollary~\ref{cor:convex}(b). In a chart the maps
\begin{equation}\label{eq:Gt}
\mathcal G_t=\frac1t\bigl(E_L^{2tl}\circ E_L^{2t\mu}-\id\bigr),\qquad\mathcal G_0=2(e_l+e_\mu),
\end{equation}
depend smoothly on $(t,x)$. The differential of $\mathcal G_0$ at $m_0$ is invertible, because $\omega(D(e_l+e_\mu)v,\cdot)=D^2(L_l+L_\mu)(v,\cdot)$ at the critical point $m_0$. By the implicit function theorem $E_L^{2tl}\circ E_L^{2t\mu}$ has a fixed point $x$ near $m_0$ for small $t>0$. With $y=E_L^{2t\mu}(x)\neq x$ we obtain $M=(x,y)\in X$ with $\Bend(M)=(tl,t\mu)$, which is regular. Hence $\mathcal D$ is empty.\qed

\subsection{Consequences}\label{sec:consequences}
A tangent vector $(x',y')$ of $\Teich\times\Teich$ at $M$ preserves the bending laminations to first order if it satisfies the linearization $y'=d_xE_R^{2l}(x')=d_xE_L^{2\mu}(x')$ of~\eqref{eq:system} with fixed $l$ and $\mu$. That this has the expected meaning in terms of length functions is shown in~\cite[Lemma~3.5]{TomK}, where $P$ is empty.

\begin{corollary}\label{cor:local}
Let $M$ be a non-Fuchsian spacetime. No non-zero tangent vector at $M$ preserves both bending laminations to first order, and $\Bend$ is a homeomorphism from a neighbourhood of $M$ onto a neighbourhood of $\Bend(M)$ in $\ML\times\ML$.
\end{corollary}
\begin{proof}
For such a vector $x'=d_yE_L^{2l}(y')=\Psi_M(x')$, and $x'=0$ by Theorem~\ref{thm:rigidity}. The second statement was shown in Step~2 above.
\end{proof}

\begin{corollary}\label{cor:fixed}
Let $l,\mu\in\ML$ with $(l,\mu)\ne(0,0)$, and let $x\in\Teich$ be a fixed point of $E_L^l\circ E_L^\mu$. Then $l$ and $\mu$ fill $S$, and $1$ is not an eigenvalue of the differential of $E_L^l\circ E_L^\mu$ at $x$. In particular, the fixed points are isolated.
\end{corollary}
\begin{proof}
Let $y=E_L^\mu(x)$. Then $x=E_L^l(y)$, and $y\neq x$ since one of the two earthquakes is non-trivial. Hence $(x,y)\in X$ has the bending laminations $l/2$ and $\mu/2$. The statement follows from Proposition~\ref{prop:fill} and Theorem~\ref{thm:rigidity}.
\end{proof}

By Theorem~\ref{thm:laminations} below there is exactly one fixed point if $l$ and $\mu$ fill $S$.
\section{The metrics on the boundary of the convex core}\label{sec:metrics}

\subsection{Differentiability}\label{sec:differentiability}
To differentiate the map $I$ we have to know how earthquakes change to first order when the lamination varies. If $P=\emptyset$, the shear coordinates of maximal laminations describe this; see~\cite[Sec.~3]{TomK}. Here we obtain a weaker expansion, which is sufficient, from Lemma~\ref{lem:christoffel}.

Let $\Conn$ be the set of all limits of sequences of connections $\nabla^c$ in the weak-$*$ topology of $L^\infty_{\mathrm{loc}}$, where a connection is represented by its Christoffel symbols in the fixed global chart of $\Teich$. By Lemma~\ref{lem:christoffel} the elements of $\Conn$ are uniformly bounded on compact sets, and every sequence in $\Conn$ has a subsequence that converges in $\Conn$. For $\nabla\in\Conn$ the equation $\nabla\omega=0$ and the inequalities $\Hess^\nabla L_\nu\ge0$, $\nu\in\ML$, hold almost everywhere, because they are linear in the Christoffel symbols. For every $l\in\ML$ there is $\nabla\in\Conn$ with $\Hess^\nabla L_l=0$. To see this, approximate $l$ by weighted multicurves $l_k$ that are supported on pants decompositions $c^k$. Then $\Hess^{c^k}L_{l_k}=0$, and we take a limit of the $\nabla^{c^k}$.

\begin{lemma}\label{lem:expansion}
Let $l_k\to l$ in $\ML$ with $l_k\ne l$. After passing to a subsequence there are numbers $t_k>0$ with $t_k\to0$ and a function $h\colon\Teich\to\R$ of class $C^{1,1}_{\mathrm{loc}}$ whose differential has no zero, such that for the vector field $e_h$ with $\omega(e_h,\cdot)=dh$ the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $e_{l_k}=e_l+t_k(e_h+o(1))$, uniformly on compact sets, and the flow of $e_l$ preserves $e_h$.
\item $E_L^{l_k}=(\id+t_ke_h+o(t_k))\circ E_L^l$ and $E_R^{l_k}=(\id-t_ke_h+o(t_k))\circ E_R^l$ in charts, uniformly on compact sets.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Put $f_k=L_{l_k}-L_l$. Choose $\nabla^k\in\Conn$ with $\Hess^{\nabla^k}L_{l_k}=0$. After passing to a subsequence $\nabla^k\to\nabla\in\Conn$. Then $\Hess^\nabla L_l=0$, since $L_{l_k}\to L_l$ in $C^\infty$. Let $\Gamma^k$ and $\Gamma$ be the Christoffel symbols. We have $\Hess^\nabla f_k=\Hess^\nabla L_{l_k}\ge0$ and $\Hess^{\nabla^k}f_k=-\Hess^{\nabla^k}L_l\le0$ almost everywhere, and the difference of the two Hessians is $df_k(\Gamma^k-\Gamma)$. Hence
\begin{equation}\label{eq:sandwich}
0\le\Hess^\nabla f_k\le df_k(\Gamma^k-\Gamma)
\end{equation}
almost everywhere. In particular, $|D^2f_k|\le C|df_k|$ on compact sets, with $C$ independent of $k$. By Gronwall's inequality the values of $|df_k|$ at two points of a compact connected set are comparable, with constants that do not depend on $k$. If $df_k$ had a zero, it would vanish identically. Then $e_{l_k}=e_l$, the two earthquake flows would agree, and $l_k=l$. Let $t_k=|df_k(x_0)|>0$ for a base point $x_0$. The functions $(f_k-f_k(x_0))/t_k$ are bounded in $C^{1,1}_{\mathrm{loc}}$. After passing to a subsequence they converge in $C^1$ on compact sets to a function $h$, and $dh$ has no zero. This gives the first part of~(a). We divide~\eqref{eq:sandwich} by $t_k$. Since $\Gamma^k-\Gamma\to0$ in the weak-$*$ sense and $df_k/t_k$ converges uniformly, we obtain $\Hess^\nabla h=0$.

Since $\nabla\omega=0$, also $\nabla e_l=0$ and $\nabla e_h=0$ almost everywhere. The function $dh(e_l)=\omega(e_h,e_l)$ is locally Lipschitz, and its derivative vanishes almost everywhere. Hence it is constant, and $h\circ E_L^{sl}=h+\mathrm{const}\cdot s$. The flow of $e_l$ preserves $\omega$ and $dh$, and therefore $e_h$.

(b) Let $\varphi_s$ and $\psi_s$ be the flows of $e_l$ and $e_{l_k}$, and put $\theta_s=\varphi_{-s}\circ\psi_s$. Then
\[
\tfrac d{ds}\theta_s=\bigl(\varphi_s^*(e_{l_k}-e_l)\bigr)\circ\theta_s=t_k(e_h+o(1))\circ\theta_s,
\]
uniformly on compact sets for $|s|\le1$, by~(a). Hence $\theta_s=\id+st_ke_h+o(t_k)$. Since $\varphi_s$ preserves $e_h$, we have $\psi_s\circ\varphi_{-s}=\varphi_s\circ\theta_s\circ\varphi_{-s}=\id+st_ke_h+o(t_k)$. For $s=\pm1$ this is~(b).
\end{proof}

\begin{proposition}\label{prop:C1}
The map $I$ is of class $C^1$. If $M=(x,y)$ has the metrics $m_\pm$ and the bending laminations $l$ and $\mu$, then for $(x',y')\in T_x\Teich\times T_y\Teich$
\begin{align*}
dm_+(x',y')&=\tfrac12\Bigl(\bigl(d_{m_+}E_L^{l}\bigr)^{-1}x'+\bigl(d_{m_+}E_R^{l}\bigr)^{-1}y'\Bigr),\\
dm_-(x',y')&=\tfrac12\Bigl(\bigl(d_{m_-}E_R^{\mu}\bigr)^{-1}x'+\bigl(d_{m_-}E_L^{\mu}\bigr)^{-1}y'\Bigr).
\end{align*}
With respect to the volume form defined by $\omega\oplus\omega$ we have $\det dI=2^{-4m}\det(\id-\Psi_M)$ if $M$ is not Fuchsian.
\end{proposition}
\begin{proof}
By~\eqref{eq:Einverse} it is enough to consider $m_+$. Let $(x_k,y_k)\to(x,y)$ with $(x_k,y_k)\neq(x,y)$, and let $(m_k,l_k)=E^{-1}(x_k,y_k)$, which converges to $(m_+,l)$. In a chart around $m_+$ put
\[
a_k=(E_L^l)^{-1}(x_k)-m_+,\qquad b_k=(E_R^l)^{-1}(y_k)-m_+ .
\]
We claim that, after passing to a subsequence, $m_k-m_+=\frac12(a_k+b_k)+o(|a_k|+|b_k|)$. Since the sequence is arbitrary, this shows that $m_+$ is differentiable at $M$ with the stated differential, which depends continuously on $M$. If $l_k=l$ for infinitely many $k$, then $a_k=b_k=m_k-m_+$ for these $k$. Otherwise we use Lemma~\ref{lem:expansion}. Since $E_L^l$ and $E_R^l$ preserve $e_h$, part~(b) at points that converge to $m_+$ gives
\[
a_k=(m_k-m_+)+t_ke_h(m_+)+o(t_k),\qquad b_k=(m_k-m_+)-t_ke_h(m_+)+o(t_k).
\]
As $e_h(m_+)\ne0$, the difference of these equations shows that $t_k=O(|a_k|+|b_k|)$, and the claim follows from their sum.

Let $A=d_xE_R^{2l}$ and $B=d_xE_L^{2\mu}$, so that $\Psi_M=A^{-1}B$. We have $d_{m_+}E_R^l=A\,d_{m_+}E_L^l$ and $d_{m_-}E_L^\mu=B\,d_{m_-}E_R^\mu$. With $F=(d_{m_+}E_L^l)^{-1}$ and $G=(d_{m_-}E_R^\mu)^{-1}$ the formulas become $dm_+=\frac12F(x'+A^{-1}y')$ and $dm_-=\frac12G(x'+B^{-1}y')$. All four maps preserve $\omega$, and the determinant of $dI$ is $2^{-4m}\det(B^{-1}-A^{-1})=2^{-4m}\det(\id-A^{-1}B)$.
\end{proof}

At a Fuchsian spacetime $dI(x',y')=\frac12(x'+y',x'+y')$, which has rank $2m$.

\subsection{Properness}\label{sec:proper}
For the global statement we need that a spacetime is bounded in terms of the two metrics. Diallo~\cite{Dia13} proved this in the absence of particles, and~\cite[Sec.~6]{TomK} contains another proof. The case with particles is treated in~\cite{TomP}.

\begin{theorem}[{\cite{Dia13}, \cite[Cor.~6.2]{TomK} for $n=0$, \cite[Thm.~6.2]{TomP} for $n\ge1$}]\label{thm:proper}
Let $K\subset\Teich$ be compact. The set of all spacetimes $M\in\Teich\times\Teich$ with $I(M)\in K\times K$ is contained in a compact subset of $\Teich\times\Teich$. Hence $I$ is proper.
\end{theorem}

The proof in~\cite{TomP} takes place in the spacetime. It shows that for a long bending lamination $l$ the convex core has a timelike width close to $\pi/2$ below most points of $l$, so that $l$ is much shorter in $m_-$ than in $m_+$.

\begin{remark}[on the proof of {\cite[Thm.~6.2]{TomP}}]\label{rem:proper}
We use the notation of~\cite{TomP} and add some details. The weighted curves $w_kc_k$ that approximate $\lambda_p$ are rescaled to the length of $\lambda_p$, so that they satisfy the same lower bound for the length. In Step~1, to see that the balls around points of $c$ are embedded, one considers a shortest non-trivial loop at $x$; it is simple, and its length is bounded from below by that of a simple closed geodesic or by the bound given for loops around a cone point. The count that leads to the measure estimate in Step~1 can be carried out as in Lemma~\ref{lem:counting} below. The case $t_y=0$ does not occur, by Lemma~\ref{lem:depth} and Proposition~\ref{prop:fill}. At the end of Step~3 one takes the connected component of the future of the lower boundary in the convex region $\Omega_2(s_2)$ that contains $\tau_x$ and the upper curve; a closed, connected and locally convex set is convex. In Step~4, the annulus below $c$ meets the lower boundary in a graph over all of $c$, by Lemma~\ref{lem:depth} below.
\end{remark}

\subsection{The homeomorphism}\label{sec:metricsproof}

\begin{lemma}\label{lem:diagonal}
If $M$ is not Fuchsian, then $m_+\neq m_-$. Hence $I^{-1}(\Delta)=\Delta$ and $I(X)\subset X$.
\end{lemma}
\begin{proof}
Suppose that $m_+=m_-=m_0$. By~\eqref{eq:mess} and since earthquakes along $\mu$ preserve $L_\mu$, we have $L_\mu(x)=L_\mu(m_0)=L_\mu(y)$. On the other hand, $x=E_L^l(m_0)$ and $y=E_L^{-l}(m_0)$. The function $t\mapsto L_\mu(E_L^{tl}(m_0))$ takes the same value at $t=-1,0,1$. By Corollary~\ref{cor:convex}(c) and Proposition~\ref{prop:fill} it is strictly convex, a contradiction.
\end{proof}

\begin{theorem}\label{thm:metrics}
The map $I\colon\Teich\times\Teich\to\Teich\times\Teich$ is a homeomorphism. It is of class $C^1$, and it restricts to a $C^1$ diffeomorphism of $X$ onto $X$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:diagonal}, Theorem~\ref{thm:proper}, Proposition~\ref{prop:C1} and Theorem~\ref{thm:rigidity} the restriction $I|_X\colon X\to X$ is a proper local diffeomorphism of class $C^1$. Since $X$ is connected, it is a covering map with a finite number $\mathsf n\ge1$ of sheets. We show that $\mathsf n=1$. Then $I|_X$ is a diffeomorphism. Since $I$ is the identity on $\Delta$, it is a continuous proper bijection of $\Teich\times\Teich$, and hence a homeomorphism.

If $m\ge2$, the codimension of $\Delta$ is $2m\ge4$, and $X$ is simply connected. Hence $\mathsf n=1$.

Let $m=1$. We identify $\Teich$ with $\R^2$ by a global chart. Then $\pi_1(X)\cong\Z$, where the class of a loop $(p,q)$ is the winding number of $q-p$ around $0$. The covering map $I|_X$ multiplies $\pi_1(X)$ by $\mathsf n$ or $-\mathsf n$. It is therefore enough to find a loop that generates $\pi_1(X)$ and whose image under $I$ is a generator as well. Fix $m_0\in\Teich$, let $\mathcal S=\{l\in\ML:L_l(m_0)=1\}$, a circle around $0$ in $\ML\cong\R^2$, and for small $t>0$ consider the loop
\[
l\mapsto(x,y)=(E_L^{tl}(m_0),E_R^{tl}(m_0)),\qquad l\in\mathcal S .
\]
In the chart $y-x=-2te_l(m_0)+O(t^2)$, uniformly in $l$. Since $l\mapsto E_L^l(m_0)$ is a homeomorphism from $\ML$ onto $\Teich$ that maps $0$ to $m_0$, the winding number of $E_L^{tl}(m_0)-m_0=te_l(m_0)+O(t^2)$ is $\pm1$, and so are those of $e_l(m_0)$ and of $y-x$. The loop generates $\pi_1(X)$.

Its image under $I$ is $l\mapsto(m_0,m_-)$. Let $t\mu$ be the past bending lamination of $(x,y)$, where $\mu=\mu(l,t)$. We claim that there are $c,t_0>0$ such that for all $l\in\mathcal S$ and $0<t\le t_0$
\begin{equation}\label{eq:halfplane}
\omega_{m_0}(m_--m_0,e_l(m_0))\ge ct^2 .
\end{equation}
If this holds, then $m_--m_0$ is never a multiple of $e_l(m_0)$, and the two vectors have the same winding number $\pm1$. This proves $\mathsf n=1$.

Suppose that~\eqref{eq:halfplane} is false. Then there are $t_k\to0$ and $l_k\to l$ in $\mathcal S$ for which the left side is less than $t_k^2/k$. Let $x_k,y_k,\mu_k$ and $m_-^k$ be the corresponding data. Since $y_k=E_L^{2t_k\mu_k}(x_k)$ and $y_k-x_k=O(t_k)$, we have $t_k\mu_k\to0$ by Lemma~\ref{lem:flow}(c). As $|e_\nu(x_k)|\ge c'$ for $\nu\in\mathcal S$, the $\mu_k$ are bounded, and we may assume that $\mu_k\to\mu$. Division by $2t_k$ gives $e_\mu(m_0)=-e_l(m_0)\neq0$. We expand $x_k$ and $y_k$ to second order, on the one hand at $m_0$ along the earthquakes $E_L^{\pm t_kl_k}$, and on the other hand at $m_-^k$ along $E_L^{\mp t_k\mu_k}$. The terms of first order cancel in the sum:
\begin{align*}
x_k+y_k&=2m_0+t_k^2\,De_{l_k}(e_{l_k})(m_0)+O(t_k^3)\\
&=2m_-^k+t_k^2\,De_{\mu_k}(e_{\mu_k})(m_-^k)+O(t_k^3).
\end{align*}
With $w=e_l(m_0)=-e_\mu(m_0)$ we obtain
\[
m_-^k-m_0=\frac{t_k^2}2\bigl(De_l(w)+De_\mu(w)\bigr)(m_0)+o(t_k^2).
\]
The field $e_l+e_\mu$ vanishes at $m_0$, and therefore $\omega(D(e_l+e_\mu)(w),w)=D^2(L_l+L_\mu)(w,w)$ at $m_0$. It remains to show that $l$ and $\mu$ fill $S$. Then this number is positive by Corollary~\ref{cor:convex}(b), a contradiction to the choice of the sequence. For $m=1$ the surface is a torus with one cone point or a sphere with four cone points. There $\ML$ is the quotient of $\R^2$ by $\pm1$, and the intersection number is a multiple of the absolute value of the determinant; see~\cite[Sec.~2.2]{FM12}. If $i(\nu,l)=i(\nu,\mu)=0$ for some $\nu\ne0$, then $l$ and $\mu$ are multiples of $\nu$, and $\mu=rl$ with $r>0$. This contradicts $e_\mu(m_0)=-e_l(m_0)\neq0$.
\end{proof}

\begin{corollary}\label{cor:midpoints}
By the earthquake theorem any two points $x,y\in\Teich$ are joined by a unique left and by a unique right earthquake path. The map that sends $(x,y)$ to the midpoints of the left and of the right earthquake path from $y$ to $x$ is a homeomorphism of $\Teich\times\Teich$.
\end{corollary}
\begin{proof}
By~\eqref{eq:mess} the midpoints are $m_+$ and $m_-$.
\end{proof}
\section{A lower bound for the intersection number}\label{sec:estimate}

\subsection{Statement}\label{sec:statement}
Let $v_0$ be as in Section~\ref{sec:setting}, and let $\mathsf A=-2\pi\chi(S,\theta)$ be the area of the metrics in $\Teich$. We put
\begin{equation}\label{eq:constants}
r=\min\Bigl(\frac{v_0}4,\frac14\Bigr),\qquad s_1=\frac r4,\qquad\beta=\frac{s_1}{8\mathsf A}.
\end{equation}

\begin{theorem}\label{thm:estimate}
Let $(x,y)\in X$ and $\Bend(x,y)=(l,\mu)$. For $L=L_l(x)$ and for $L=L_\mu(x)$
\[
i(l,\mu)\ge\frac{s_1}8\,L\,\min(1,\beta L).
\]
\end{theorem}

An estimate of this form, with constants that depend on the genus, appears in~\cite[Prop.~4.1]{BS12} for closed surfaces. The proof there bounds the timelike width of the convex core along $l$ from below and compares it with $i(l,\mu)$ by means of the area of a timelike annulus. Our proof follows the same plan. It takes place in the universal cover of the regular part of the spacetime, near a point of the bending locus.

By~\eqref{eq:system} we have $\Bend(y,x)=(\mu,l)$, and by Lemma~\ref{lem:flow}(b) the lengths of $l$ and $\mu$ are the same in $x$ and $y$. It is therefore enough to treat $l$. Fix $x$. By Lemma~\ref{lem:flow}, $\mu$ is a continuous function of $l$. Since weighted simple closed curves are dense and both sides are continuous, we may assume that $l=wc$, where $c$ is a simple closed curve and $w>0$. The lamination $\mu$ is arbitrary. We have $L_l(x)=L_l(m_+)$. Let $L_c$ be the length of $c$ in $m_+$, so that $L=wL_c$.

\subsection{The past of the upper boundary}\label{sec:collar}
Let $M$ be the spacetime of $(x,y)$, with the convex core $C(M)$ and its boundary components $S_+$ and $S_-$. We write $P$ also for the set of the singular points of $S_+$. The surfaces $S_\pm$ are Cauchy surfaces, all their support planes are spacelike, $S_-$ lies in the past of $S_+$, and $C(M)$ is the region between them. Let $\mathsf N$ be the space of pairs $(z,\nu)$ of a point $z\in S_+$ and the past unit normal $\nu$ of a support plane at $z$. At the singular points the only support plane is the plane orthogonal to the singular line. Let
\[
\Coll\colon\mathsf N\times(0,\tfrac\pi2)\to I^-(S_+),\qquad\Coll(z,\nu,\varrho)=\exp_z(\varrho\nu).
\]

\begin{lemma}\label{lem:collar}
The map $\Coll$ is a homeomorphism. It maps the pairs over $P$ onto the intersection of the singular lines with $I^-(S_+)$.
\end{lemma}
\begin{proof}
This is contained in~\cite[Lemmas~4.3 and~9.1]{BS09}. For the convenience of the reader we give the argument. Since $S_+$ is locally the boundary of a convex set in its past, the past normals diverge. The Jacobi fields along the normal geodesics have the form $\cos(\varrho)v_0+\sin(\varrho)v_1$ with $\ang{v_0}{v_1}\ge0$, and they have no zero for $0<\varrho<\pi/2$. Hence $\Coll$ is a local homeomorphism, whose image is contained in $M$ because $M$ is maximal~\cite[proof of Lemma~9.1]{BS09}. Near a singular line the metric is rotationally symmetric, and a point close to this line is on it if and only if it comes from a singular point of $S_+$. Thus the points over $P$ are mapped to the singular lines, and points over $S_+\setminus P$ are mapped to regular points if $\Coll$ is injective.

$\Coll$ is surjective. Every point $z'\in I^-(S_+)$ is joined to $S_+$ by a timelike geodesic of maximal length, which is orthogonal to a support plane~\cite[Lemma~4.3(2)]{BS09}, and the length is less than $\pi/2$ because the length is a continuous function of $z'$ and there is no point at distance $\pi/2$~\cite[Lemma~5.7]{BS09}.

$\Coll$ is injective. Let $z'$ have two preimages. Choose a future directed timelike curve from $z'$ to $S_+$. It can be lifted by the local homeomorphism $\Coll$, starting from each of the two preimages. Along a lift the coordinate $\varrho$ decreases strictly, so that the lift stays in a compact set and can be continued until $\varrho$ tends to $0$, which happens when the curve reaches $S_+$. There is $\varrho_0>0$ such that $\Coll$ is injective for $\varrho<\varrho_0$, because $S_+$ is compact and locally the boundary of a convex set. Near the end of the curve the two lifts agree. By the uniqueness of lifts they agree everywhere, and the two preimages are equal.
\end{proof}

\subsection{Notation in anti-de Sitter space}\label{sec:adsnotation}
Let $\AdS^3=\{X\in\R^{2,2}:\ang XX=-1\}$, let $\widetilde M$ be the universal cover of the regular part of $M$ and $D\colon\widetilde M\to\AdS^3$ its developing map. The inclusion of $S_+\setminus P$ is a homotopy equivalence, and the preimages $\widetilde S_+$ and $\widetilde S_-$ of the regular parts of $S_+$ and $S_-$ are their universal covers. We denote the preimage of $C(M)$ by $\widetilde C$. If it causes no confusion, we do not distinguish between points of $\widetilde M$ and their images under $D$. Lemma~\ref{lem:collar} lifts to a homeomorphism from the pairs over $\widetilde S_+$, times $(0,\pi/2)$, onto the past of $\widetilde S_+$ in $\widetilde M$.

We fix a point $p$ on a lift $\tilde c\subset\widetilde S_+$ of $c$. Let $\Pi$ be the support plane at $p$ that bisects the bending angle $w$ along $\tilde c$, and let $N$ be its future unit normal. The vector $N\in\R^{2,2}$ is constant along $\tilde c$. For $z\in\Pi$ and $0\le t<\pi/2$ let
\[
V(z,t)=\cos t\,z-\sin t\,N .
\]
We call $t\mapsto V(z,t)$ the vertical line of $z$. We have $\ang{V(z,t)}N=\sin t$, and
\begin{equation}\label{eq:vertical}
-\ang{V(z,t)}{V(z,t')}=\cos(t-t')<1\qquad\text{for }t\neq t'.
\end{equation}
Let $Q=\{X:\ang X{N_Q}=0\}$ be a spacelike plane with the future unit normal $N_Q$ and $\ang N{N_Q}<0$. The point $V(z,t)$ lies on $Q$ if and only if
\begin{equation}\label{eq:planes}
\tan t=\mathsf a_Q(z)\qquad\text{with }\mathsf a_Q(z)=\frac{\ang z{N_Q}}{\ang N{N_Q}},
\end{equation}
and it lies in the future of $Q$ if and only if $\tan t\le\mathsf a_Q(z)$. If $Q$ passes through $V(z,t)$, then the condition $\ang N{N_Q}<0$ is satisfied. Indeed, $T=\sin t\,z+\cos t\,N$ is the future unit tangent vector of the vertical line, $N=\cos t\,T-\sin t\,V(z,t)$, and $\ang N{N_Q}=\cos t\,\ang T{N_Q}<0$, because $T$ and $N_Q$ are future timelike vectors at the same point.

Along a geodesic $z(u)$ of $\Pi$ with unit speed we have $z''=z$ and hence $\mathsf a_Q''=\mathsf a_Q$. The surface $\widetilde S_-$ is locally in the future of its support planes. If it is locally given by $\tan t=f$ over a geodesic of $\Pi$, then $f\le\mathsf a_Q$ near every point, with equality at the point, for some plane $Q$. Thus
\begin{equation}\label{eq:concave}
f''\le f
\end{equation}
in the sense of distributions. We use the following comparison.
\begin{equation}\label{eq:sturm}
\text{If }h''\le h\text{ on }[0,u_1),\ h(0)=0\text{ and }h\le0\text{ near }0,\text{ then }h\le0\text{ on }[0,u_1).
\end{equation}
In fact $(\sinh^2(h/\sinh)')'=\sinh\cdot(h''-h)\le0$, and $\sinh^2(h/\sinh)'=h'\sinh-h\cosh$ tends to $0$ at $0$. Hence $h/\sinh$ is non-increasing.

\subsection{The upper boundary near a point of the bending locus}\label{sec:upper}
Let $B(\varrho)\subset\widetilde S_+$ be the open ball of radius $\varrho$ around $p$. Since $2r\leq v_0/2$ and $p$ has distance at least $v_0$ from the cone points, $B(2r)$ is isometric to a disc in $\Hy^2$ by Lemma~\ref{lem:distance}. Let $D_0=\tilde c,D_1,\dots,D_\kappa$ be the lifts of $c$ that meet $B(2r)$. Each of them meets the ball in one chord, because geodesics are unique in the completion of $\widetilde S_+$.

\begin{lemma}\label{lem:lines}
The complete geodesics of $\Hy^2$ that contain these chords are disjoint.
\end{lemma}
\begin{proof}
Let $D_i\neq D_j$. There are points $q_i\in D_i$ and $q_j\in D_j$ in the ball with distance less than $4r\le v_0$. Suppose that the extensions of the two chords meet at $q'$. The distance to $D_i$ is a convex function which vanishes at $q'$ and is less than $v_0$ at $q_j$. Hence the segment from $q_j$ to $q'$ lies in the $v_0$-neighbourhood of the line of $D_i$. Since $D_i$ has distance at least $v_0$ from the cone points, this neighbourhood develops isometrically from the $v_0$-neighbourhood of $D_i$ in $\widetilde S_+$. Therefore $D_i$ and $D_j$ meet in $\widetilde S_+$. This is impossible for two different lifts of a simple geodesic.
\end{proof}

By the lemma, the restriction of $D$ to $B(2r)$ extends to the map $\mathsf b\colon\Hy^2\to\AdS^3$ that bends $\Hy^2$ along the lines $D_0,\dots,D_\kappa$ by the angle $w$. We identify $B(2r)$ with a disc in $\Hy^2$. Let $\Sigma=\mathsf b(\Hy^2)$.

\begin{lemma}\label{lem:bent}
Let $N_1$ and $N_2$ be future unit normals of support planes of $\Sigma$ and $X\in\Sigma$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $\ang{N_1}{N_2}\le-1$ and $\ang X{N_1}\ge0$.
\item For all $q,q'\in\Hy^2$ we have $-\ang{\mathsf b(q)}{\mathsf b(q')}\ge\cosh d(q,q')$. In particular, $\mathsf b$ is injective, and a vertical line meets $\Sigma$ in at most one point.
\item Let $\varsigma$ be a geodesic of $\Hy^2$ with unit speed that crosses the lines $D_i$ at the times $s_i$ under the angles $\vartheta_i$, and let $N_1$ be the normal of a support plane at $\mathsf b(\varsigma(0))$. The function $h(s)=\ang{\mathsf b(\varsigma(s))}{N_1}$ satisfies, for $s>0$,
\[
h''-h\ge\sum_iw\sin(\vartheta_i)\,\delta_{s_i}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
When $\varsigma$ crosses $D_i$, the future normal and the forward unit normal of $D_i$ in the surface change from $N^-,w^-$ to
\[
N^+=\cosh w\,N^--\sinh w\,w^-,\qquad w^+=\cosh w\,w^--\sinh w\,N^-,
\]
since $\Sigma$ is bent towards the past. We have $w^+-w^-=-2\sinh(w/2)N_{\mathrm{mid},i}$, where $N_{\mathrm{mid},i}=\cosh(w/2)N^--\sinh(w/2)w^-$ is the normal of the bisecting support plane. On the plaques $\mathsf b\circ\varsigma$ is a geodesic of $\AdS^3$, and for every $Y\in\R^{2,2}$ the function $\mathsf g(s)=\ang{\mathsf b(\varsigma(s))}Y$ satisfies
\begin{equation}\label{eq:jump}
\mathsf g''-\mathsf g=-\sum_i2\sinh\frac w2\,\sin(\vartheta_i)\,\ang{N_{\mathrm{mid},i}}Y\,\delta_{s_i}.
\end{equation}

(a) We identify $\AdS^3$ with $\SL_2(\R)$, where $-\ang{Z}{Z'}=\frac12\tr(Z^{-1}Z')$, such that $N_1$, as a point of $\AdS^3$, is the identity matrix. Then the bending by the angle $w'$ along a line of the support plane is given by $Z\mapsto T^{w'}ZT^{w'}$, where $T^{w'}\in\SL_2(\R)$ is the translation by $w'$ along the corresponding line of $\Hy^2$. Hence $N_2=T_1T_2\cdots T_{q-1}T_q^2T_{q-1}\cdots T_1$, where the $T_i$ are translations along the lines $D_i$ between the two points, by amounts in $[0,w]$, all to the left as seen from the first point. Since the lines are disjoint, there is a coordinate on the boundary of the upper half-plane in which the attracting fixed points of all $T_i$ are positive and the repelling ones are negative. Then every $T_i$ is represented by a matrix with non-negative entries: for a translation by $u$ with the fixed points $e^+>0>e^-$ it is
\[
\cosh\frac u2\begin{pmatrix}1&0\\0&1\end{pmatrix}+\frac{\sinh(u/2)}{e^+-e^-}\begin{pmatrix}e^++e^-&-2e^+e^-\\2&-e^+-e^-\end{pmatrix}.
\]
A matrix in $\SL_2(\R)$ with non-negative entries $\mathsf p,\mathsf q,\mathsf r,\mathsf s$ has the trace $\mathsf p+\mathsf s\ge2\sqrt{\mathsf p\mathsf s}=2\sqrt{1+\mathsf q\mathsf r}\ge2$. Hence $-\ang{N_1}{N_2}\ge1$. For the second statement let $N_1$ be a normal at $\mathsf b(\varsigma(0))$ and $h$ as in~(c). We have $h(0)=0$ and $h'(0^+)\geq0$. By~\eqref{eq:jump} with $Y=N_1$ and the first statement, $h''-h\ge\sum2\sinh(w/2)\sin(\vartheta_i)\delta_{s_i}\ge0$, and hence $h\ge0$. This also proves~(c), because $2\sinh(w/2)\ge w$.

(b) Take $Y=-\mathsf b(q)$ with $q=\varsigma(0)$, $q'=\varsigma(s)$. By~(a) the right side of~\eqref{eq:jump} is non-negative. Since $\mathsf g(0)=1$ and $\mathsf g'(0^+)=0$, we obtain $\mathsf g(s)\ge\cosh s$. If $q$ lies on one of the lines $D_i$, the statement follows by continuity. The statement on vertical lines follows from~\eqref{eq:vertical}.
\end{proof}

\subsection{The strip below the geodesic}\label{sec:strip}

\begin{lemma}\label{lem:depth}
For every $p'\in\tilde c$ the vertical line of $p'$ meets $\widetilde S_-$ in exactly one point $V(p',t(p'))$, where $0\le t(p')<\pi/2$, and its points with $0<t<t(p')$ belong to $\widetilde C$. The function $f=\tan t(\cdot)$ on $\tilde c$ is continuous, invariant under the stabilizer of $\tilde c$, and satisfies $f''\le f$. If $Q$ is a support plane of $\widetilde S_-$ at $V(p',t(p'))$, then $0\le f\le\mathsf a_Q$ on all of $\tilde c$. Either $f$ is positive, or it is identically zero.
\end{lemma}
\begin{proof}
The vector $-N$ is a past normal of a support plane at every point of $\tilde c$. By Lemma~\ref{lem:collar} the vertical line $t\mapsto V(p',t)$, $0<t<\pi/2$, is defined in $\widetilde M$ and leaves every compact subset of the past of $\widetilde S_+$ when $t$ tends to $\pi/2$. Its projection to $M$ is therefore the past part of an inextendible timelike curve. It meets the Cauchy surface $S_-$, which lies in the past of $S_+$, exactly once. By transversality $t(\cdot)$ is continuous. The inequality $f''\le f$ is~\eqref{eq:concave}. The function $f-\mathsf a_Q$ vanishes at $p'$ and is non-positive near $p'$, and~\eqref{eq:sturm} in both directions along $\tilde c$ gives $f\le\mathsf a_Q$. If $f(p')=0$, then $\mathsf a_Q\ge f\geq0$ vanishes at $p'$ and is a combination of $\cosh$ and $\sinh$ along $\tilde c$. Hence $\mathsf a_Q=0$ and $f=0$ on $\tilde c$.
\end{proof}

We regard $t$ also as a function on $c$.

\begin{lemma}\label{lem:area}
$\displaystyle\int_c\sin t(p')\,dp'\le i(c,\mu)$.
\end{lemma}
\begin{proof}
We may assume that $f>0$. Parametrize $\tilde c$ by arc length as $z(u)$, and let $G(u)=V(z(u),t(u))$. This curve lies in the timelike plane $\mathsf W=\spn(z,z',N)\cap\AdS^3$, and it is a lift of a simple closed curve on $S_-$ that is isotopic to $c$.

We begin with the leaves that cross $G$. Let $\tilde\mu$ be the lift of $\mu$ to $\widetilde S_-$. A leaf of $\tilde\mu$ is mapped to a complete spacelike geodesic of $\AdS^3$. It meets the linear hyperplane that contains $\mathsf W$ at most once and transversely, or it is contained in it. In the second case, if it meets $G$, it is equal to $G$, and $f''=f$ on $\tilde c$. This is impossible for a positive periodic function. Let $\tilde c_-$ be the $m_-$-geodesic with the same stabilizer as $\tilde c$. A leaf $g$ of $\tilde\mu$ that crosses $G$ also crosses $\tilde c_-$. Otherwise, since the ends of $g$ lie on different sides of $G$, one half-leaf of $g$ stays between $G$ and $\tilde c_-$ and hence at bounded distance from $\tilde c_-$. It is asymptotic to $\tilde c_-$, and its projection spirals to the closed geodesic $c$. A leaf in the support of a measured lamination does not do this. Therefore the $\mu$-mass of the leaves that cross a period of $G$ is at most $i(c,\mu)$.

The angle between $G$ and the support planes is measured as follows. Let $T=\sin t\,z+\cos t\,N$ and $U=z'$ be the unit vectors tangent to $\mathsf W$ at $G(u)$, and let $\mathsf X$ be a unit normal of $\mathsf W$. If $N_Q=n_TT+n_UU+n_X\mathsf X$ is the future normal of a support plane $Q$ of $\widetilde S_-$ at $G(u)$, we define the number $\chi$ by $\tanh\chi=n_U/n_T$. Since $G'=\cos t\,U-t'T$ is orthogonal to $N_Q$ if $G$ is contained in $Q$ near $u$, we have $t'=-\cos t\tanh\chi$ on plaques. With $f=\tan t$ and $f''=f$ this gives
\begin{equation}\label{eq:chi}
\tanh\chi=-\frac{f'}{\sqrt{1+f^2}},\qquad\chi'=-\frac f{\sqrt{1+f^2}}=-\sin t .
\end{equation}
At a crossing with a leaf of $\tilde\mu$ of weight $\phi$ the normal moves by the distance $\phi$ in the hyperbolic plane of future unit vectors at $G(u)$. The number $\chi$ is the coordinate of the orthogonal projection to the geodesic $\{n_X=0\}$, as one sees in the projective model. This projection does not increase distances, and $\chi$ increases by at most $\phi$.

If the leaves of $\tilde\mu$ that cross $G$ are locally finite, we integrate over a period of $G$. The function $\chi$ is periodic, and we obtain
\begin{equation}\label{eq:gaussbonnet}
0\le-\int_c\sin t\,dp'+i(c,\mu).
\end{equation}
In general we choose a period $[u_0,u_1]$ of $G$ such that $f$ is differentiable at the endpoints and no leaf of $\tilde\mu$ passes through $G(u_0)$ and $G(u_1)$. In a neighbourhood of the arc $G([u_0,u_1])$ the surface $\widetilde S_-$ is obtained by bending the hyperbolic plane along $\tilde\mu$. We approximate the transverse measure of $\tilde\mu$ near this arc by measures $\mu_k$ that are supported on finitely many leaves and converge weakly to it. By the continuity of the bending cocycles~\cite[Prop.~3.1 and proof of Prop.~5.9]{BS09} the corresponding surfaces, normalized near $G(u_0)$, converge uniformly near the arc, and so do the functions $f_k$ that describe their intersections with $\mathsf W$. As $f_k''\le f_k$, the derivatives $f_k'$ converge to $f'$ at the endpoints. Let $\chi_k$ be the corresponding angles. On the interior of the finitely many plaques~\eqref{eq:chi} holds for $f_k$, and
\[
\chi_k(u_1)-\chi_k(u_0)\le-\int_{u_0}^{u_1}\frac{f_k}{\sqrt{1+f_k^2}}\,du+\mu_k(\text{leaves crossing the arc}).
\]
The leaves of $\tilde\mu$ cross the arc transversely, and none passes through its endpoints. The last term has therefore the $\mu$-mass of the leaves crossing the arc as its limit, which is at most $i(c,\mu)$. For $k\to\infty$ we obtain~\eqref{eq:gaussbonnet}, because $\chi(u_1)=\chi(u_0)$.
\end{proof}

\subsection{Bending forces depth}\label{sec:bendingdepth}
For $p'\in c$ let $\mathsf n_r(p')$ and $\mathsf n_l(p')$ be the numbers of points of $c$ on the $m_+$-geodesic segments of length $s_1$ that start at $p'$ orthogonally to $c$, to the right and to the left, where $p'$ is included and the points are counted with multiplicity, that is, as parameters of the segment.

\begin{proposition}\label{prop:depth}
For every $p\in c$
\[
\tan t(p)\ge\frac{s_1}3\min\bigl(1,\,w\min(\mathsf n_r(p),\mathsf n_l(p))\bigr).
\]
\end{proposition}
\begin{proof}
We use the notation of the previous sections for a lift of $p$. Put $\mathsf t=\tan t(p)$ and $\eps=e^r\mathsf t$. If $\eps>r/4$, then $\mathsf t>e^{-r}s_1>s_1/3$, and nothing is to be proved. Let $\eps\le r/4\le\frac1{16}$. Let $Q$ be a support plane of $\widetilde S_-$ at $V(p,t(p))$, so that $\mathsf a_Q(p)=\mathsf t$, let $\mathsf m$ be the gradient of $\mathsf a_Q$ at $p$, and let $\mathsf e_2$ be the unit tangent vector of $\tilde c$ at $p$.

By Lemma~\ref{lem:depth}, $0\le\mathsf a_Q=\mathsf t\cosh u+\ang{\mathsf m}{\mathsf e_2}\sinh u$ along the whole geodesic $\tilde c$. Hence $|\ang{\mathsf m}{\mathsf e_2}|\le\mathsf t$. We choose the side of $\tilde c$ in $\Pi$ into which the unit normal $\mathsf e_1$ of $\tilde c$ with $\ang{\mathsf m}{\mathsf e_1}\le0$ points. Let $\mathsf D$ be the closed half-disc of radius $r$ around $p$ in $\Pi$ on this side. For every unit vector $\mathsf e$ at $p$ that points into $\mathsf D$ we have $\ang{\mathsf m}{\mathsf e}\le\mathsf t$, and therefore
\begin{equation}\label{eq:halfdisc}
\mathsf a_Q\le\mathsf t(\cosh u+\sinh u)\le e^r\mathsf t=\eps\qquad\text{on }\mathsf D.
\end{equation}

\emph{Step A. The convex core over $\mathsf D$.} Let $z(u)$, $0\le u\le r$, be a geodesic ray in $\mathsf D$ that starts at $p$. We claim that there are vertical segments $\varsigma_u\subset\widetilde C$ over $z(u)$, which depend continuously on $u$, with an upper endpoint $\mathsf u_u\in B(2r)$ at distance at most $u$ from $p$ and a lower endpoint $\mathsf l_u\in\widetilde S_-$, such that $\varsigma_0$ is the segment below $p$, and $0\le\tan t\le\eps$ on $\varsigma_u$.

Let $[0,u_*)$ be a maximal interval on which such segments exist. For $u<u_*$ we have the following estimates.
\begin{enumerate}[label=(\roman*)]
\item Since $\mathsf u_u\in\Sigma$, Lemma~\ref{lem:bent}(a) gives $\ang{\mathsf u_u}N\ge0$, and hence $t\ge0$ on $\varsigma_u$. By~\eqref{eq:concave} and~\eqref{eq:sturm} we have $\tan t(\mathsf l_u)\le\mathsf a_Q(z(u))\le\eps$. The curve $u\mapsto\mathsf u_u$ has the speed $\sqrt{\cos^2t-t'^2}\le1$, and therefore $\mathsf u_u\in B(\varrho)$ for $\varrho>u$.
\item Let $z'$ be a point of $\varsigma_u$. By Lemma~\ref{lem:collar} we can write $z'=\cos\varrho\,X'-\sin\varrho\,N'$, where $X'\in\widetilde S_+$ depends continuously on $z'$ and $-N'$ is a past normal at $X'$. For $z'\to\mathsf u_u$ the point $X'$ tends to $\mathsf u_u$ and $\varrho$ tends to $0$. We follow $\varsigma_u$ from $\mathsf u_u$ downwards. As long as $X'\in B(2r)$, we have $X'\in\Sigma$, and $N'$ is a normal of a support plane of $\Sigma$. By Lemma~\ref{lem:bent}(a)
\[
\sin t(z')=\ang{z'}N=\cos\varrho\,\ang{X'}N-\sin\varrho\,\ang{N'}N\ge\sin\varrho ,
\]
and $\varrho\le t(z')\le\arctan\eps$. Since $\ang{\mathsf u_u}{N'}\ge0$, Lemma~\ref{lem:bent}(b) gives
\[
1\ge-\ang{z'}{\mathsf u_u}=-\cos\varrho\,\ang{X'}{\mathsf u_u}+\sin\varrho\,\ang{N'}{\mathsf u_u}\ge\cos\varrho\,\cosh d(X',\mathsf u_u).
\]
Hence $\cosh d(X',\mathsf u_u)\le\sqrt{1+\eps^2}$ and $d(X',\mathsf u_u)\le\eps$. Since $r+\eps\leq\frac54r<2r$, the point $X'$ does not leave $B(2r)$, and these estimates hold on all of $\varsigma_u$.
\end{enumerate}
By~(ii) all segments $\varsigma_u$, $u<u_*$, are contained in the compact subset of $\widetilde M$ that consists of the closed ball of radius $r+\eps$ around $p$ in $\widetilde S_+$ and of the points $\Coll(X',-N',\varrho)$ with $X'$ in this ball and $0<\varrho\le\arctan\eps$. For $u\to u_*$ they converge to a vertical segment in $\widetilde C$ over $z(u_*)$ with the same properties. The vertical direction is transverse to $\widetilde S_+$ and to $\widetilde S_-$, and $\widetilde S_-$ lies nowhere in the future of $\widetilde S_+$. Hence the family extends to $u_*$ and, if $u_*<r$, beyond $u_*$. This proves the claim.

\emph{Step B. The orthogonal geodesic.} Let $\varsigma(s)$, $0\le s\le2s_1$, be the $m_+$-geodesic that starts at $p$ orthogonally to $\tilde c$ to the chosen side, and let $h(s)=\ang{\mathsf b(\varsigma(s))}N$. Then $h(0)=0$, and $h'(0^+)=\sinh(w/2)\geq w/2$, because the surface is bent by $w/2$ from $\Pi$ to the plaque on this side. By Lemma~\ref{lem:bent}, $h''\ge h\geq0$, and $h$ is convex and non-decreasing. As long as $h(s)<1$, we write $h(s)=\sin\alpha(s)$, and $\mathsf b(\varsigma(s))$ lies on the vertical line of a point $z(s)\in\Pi$, with $t=\alpha(s)$.

The points $z(s)$ with $s>0$ do not lie on $\tilde c$. Otherwise $z(s)\in\tilde c\subset\Sigma$ and $\mathsf b(\varsigma(s))$ would be points of $\Sigma$ on the same vertical line, and $\varsigma(s)\in\tilde c$ by Lemma~\ref{lem:bent}(b), which is impossible for a geodesic orthogonal to $\tilde c$. Hence $z(s)$ stays on the chosen side. As long as $z(s)\in\mathsf D$, we apply Step~A to the ray from $p$ to $z(s)$. The upper endpoint over $z(s)$ and $\mathsf b(\varsigma(s))$ lie on the same vertical line and on $\Sigma$. They are equal by Lemma~\ref{lem:bent}(b), and $\tan\alpha(s)\le\eps$, $h(s)\le\eps$. From $1=\cos^2\alpha\,|z'|^2-\alpha'^2$ we obtain $|z'|\le(1+\alpha')/\cos\alpha$, and the length of the path $z$ up to the time $s$ is at most
\[
\frac{s+\alpha(s)}{\cos\alpha(s)}\le(2s_1+\eps)\sqrt{1+\eps^2}\le\tfrac34r\cdot1.002<r .
\]
Therefore $z(s)$ does not leave $\mathsf D$ for $s\le2s_1$, and $h(2s_1)\le\eps$. By convexity
\[
h'(s_1^+)\le\frac{h(2s_1)-h(s_1)}{s_1}\le\frac\eps{s_1}.
\]

\emph{Step C. Counting.} Let $\mathsf n\in\{\mathsf n_r(p),\mathsf n_l(p)\}$ be the number for the chosen side. The other $\mathsf n-1$ points of $c$ on the segment lie on lines $D_i$ that are disjoint from $D_0$ by Lemma~\ref{lem:lines}. A line that is disjoint from $D_0$ and crosses the perpendicular $\varsigma$ at distance $s$ from $p$ has an angle $\vartheta$ with $\sin\vartheta\ge1/\cosh s$, by the formula for the angle of parallelism. By Lemma~\ref{lem:bent}(c) and since $h\ge0$,
\[
\frac\eps{s_1}\ge h'(s_1^+)\ge\frac w2+(\mathsf n-1)\frac w{\cosh s_1}\ge\frac{\mathsf nw}2 .
\]
Hence $\mathsf t=e^{-r}\eps\ge\frac12e^{-1/4}s_1\mathsf nw\ge\frac13s_1\mathsf nw$.
\end{proof}

\subsection{Counting}\label{sec:counting}

\begin{lemma}\label{lem:counting}
The set of all $p'\in c$ with $\min(\mathsf n_r(p'),\mathsf n_l(p'))>\beta L_c$ has length at least $L_c/2$.
\end{lemma}
\begin{proof}
Let $\mathsf K=\beta L_c$ and let $c'$ be the set of all $p'\in c$ with $\mathsf n_r(p')\le\mathsf K$. Let $F\colon c'\times[0,s_1]\to S$ map $(p',t)$ to the point at distance $t$ from $p'$ on the perpendicular to the right. It is a local isometry for the metric $dt^2+\cosh^2(t)\,dp'^2$. We show that almost every point $q\in S$ has at most $2\mathsf K$ preimages.

Let $q$ have $k$ preimages $(p_i,t_i)$ with $t_i>0$, and let $\tilde q$ be a lift of $q$. The preimages correspond to $k$ different lifts $D_i$ of $c$, with the foot of the perpendicular from $\tilde q$ at distance $t_i\le s_1\leq\frac1{16}$. Since $16s_1\le v_0$, the point $\tilde q$ has distance at least $v_0-s_1>2s_1$ from the added points. As in Lemma~\ref{lem:distance}, the ball of radius $2s_1$ around $\tilde q$ is isometric to a disc in $\Hy^2$, and as in Lemma~\ref{lem:lines} the lines $D_i$ extend to disjoint geodesics of $\Hy^2$. Let $H_i$ be the open half-plane bounded by $D_i$ that does not contain $\tilde q$. Any two of these half-planes are nested or disjoint. Seen from $\tilde q$, the half-plane $H_i$ has the angle $2\arccos(\tanh t_i)>2.9>2\pi/3$. Hence no three of them are pairwise disjoint. By Dilworth's theorem there is a chain $H_1\supset H_2\supset\dots\supset H_j$ with $j\ge k/2$. The perpendicular from the foot on $D_j$ to $\tilde q$ has length at most $s_1$, goes to the right of $D_j$ and crosses $D_1,\dots,D_{j-1}$. Therefore $j\le\mathsf n_r(p_j)\le\mathsf K$ and $k\le2\mathsf K$.

It follows that $s_1|c'|\le\int_{c'\times[0,s_1]}\cosh t\,dt\,dp'\le2\mathsf K\mathsf A$, that is, $|c'|\le2\beta L_c\mathsf A/s_1=L_c/4$. The same holds on the left.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:estimate}]
We have reduced the statement to the case $l=wc$, $L=wL_c$. For the points $p'$ in Lemma~\ref{lem:counting} Proposition~\ref{prop:depth} gives $\tan t(p')\ge\frac{s_1}3\min(1,\beta L)$. The right side is at most $\frac1{48}$, and hence $\sin t(p')\ge\frac{s_1}4\min(1,\beta L)$. By Lemma~\ref{lem:area}
\[
i(l,\mu)=w\,i(c,\mu)\ge w\int_c\sin t\,dp'\ge w\cdot\frac{L_c}2\cdot\frac{s_1}4\min(1,\beta L)=\frac{s_1}8L\min(1,\beta L).\qedhere
\]
\end{proof}

\subsection{Long laminations on closed surfaces}\label{sec:closedcollar}
For long laminations the convex core is almost as wide as possible below most points of $l$. The proof of~\cite[Thm.~6.2]{TomP} contains this for $n\ge1$, and Diallo~\cite[Prop.~5]{Dia13} proved it for $n=0$. We give a short proof in the second case, since the statement is used in Section~\ref{sec:mixedproper}.

\begin{lemma}\label{lem:closedcollar}
Let $n=0$. For every $\eps\in(0,1)$ there is $L_*>0$, depending only on $\eps$ and on
the genus, such that $L_l(m_-)\le\eps L_l(m_+)$ for every spacetime with $L_l(m_+)\ge L_*$.
\end{lemma}
\begin{proof}
By~\eqref{eq:Einverse}, $m_-$ is a continuous function of $(m_+,l)$, and we may assume
that $l=wc$ with a simple closed curve $c$. For general $l$ we approximate by weighted curves $w_kc_k$ that are rescaled such that $L_{w_kc_k}(m_+)=L_l(m_+)$. We use the notation of this section. Choose $\eps'$ with $\sin\eps'=\eps/2$ and $a_0>0$ with
$\arctan(\sinh a_0)>\pi/2-\eps'$. For $s\in(0,\frac1{16}]$ let $\mathsf n_r^s(p)$ and
$\mathsf n_l^s(p)$ be defined as in Section~\ref{sec:bendingdepth}, with segments of
length $s$. We claim that for small $s=s(\eps)$
\begin{equation}\label{eq:deep}
w\min(\mathsf n_r^s(p),\mathsf n_l^s(p))\ge2a_0\quad\Longrightarrow\quad
t(p)\ge\tfrac\pi2-\eps' .
\end{equation}

Since $n=0$, the surface $\widetilde S_+$ is the image of an isometric map
$\mathsf b\colon\Hy^2\to\AdS^3$ that is bent along all lifts of $c$, and
Lemma~\ref{lem:bent} holds for it, because a geodesic segment crosses finitely many
lifts. Moreover, $\widetilde C$ is the convex hull of a curve in the boundary of
$\AdS^3$~\cite{Mes07}. Hence $\ang X{N_Q}\le0$ for all $X\in\widetilde S_+$, if $Q$ is a
support plane of $\widetilde S_-$ at $V(p,t)$, $t=t(p)$. Let $\mathsf e_2$ be the unit
tangent vector of $\tilde c$ at $p$. A positive multiple of $N_Q$ has the form
$\sin t\,p+\cos t\,N+v_1\mathsf e_1+v_2\mathsf e_2$, where $\mathsf e_1$ is the unit normal of
$\tilde c$ in $\Pi$ for which $v_1\ge0$. Write
$X=X_0p+X_1\mathsf e_1+X_2\mathsf e_2-X_3N$, so that $X_0^2+X_3^2=1+X_1^2+X_2^2$. Then
\begin{equation}\label{eq:belowQ}
X_0\sin t\ge X_3\cos t+v_1X_1+v_2X_2\qquad(X\in\widetilde S_+).
\end{equation}

We need points of $\widetilde S_+$ with $X_2=0$ and large $X_1$. By Lemma~\ref{lem:bent}(b),
$X_0(\mathsf b(q))\ge\cosh d(p,q)$. Hence $(X_1,X_2)\circ\mathsf b$ has no zero on
$\Hy^2\setminus\{p\}$. On $\tilde c$ we have $X_1=0$, and $X_2$ is negative on one side of
$p$ and positive on the other one. For small $\varrho$ the half-circle of radius $\varrho$
around $p$ on the side of $\mathsf e_1$ is mapped to a path in $\R^2\setminus\{0\}$ that is
homotopic to a half-circle through the positive $X_1$-axis, where the ends stay on the two
halves of the $X_2$-axis. By continuity in $\varrho$ this holds for all $\varrho>0$. Thus
for every $\varrho$ there is a point $X\in\widetilde S_+$ with $X_2=0$, $X_1>0$ and
$X_0\ge\cosh\varrho$, and $X_1^2\ge X_0^2-1$ tends to infinity.

The surface has a steep support plane close to $p$: the bending on the perpendicular of length $s$ to the side of
$\mathsf e_1$ is at least $\frac w2+(\mathsf n-1)w\ge\frac{\mathsf nw}2\ge a_0$. Hence
$\widetilde S_+$ has a support plane at a point of this segment whose normal $N_*$ is the
image of $N$ under a product of rotations about lines of $\Pi$ by angles with the sum $a_0$.
These lines are disjoint from $\tilde c$ or equal to it, and they cross the perpendicular at
distance at most $s$ from $p$. For $s\to0$ they converge to $\tilde c$, and $N_*$ converges to
$\cosh a_0\,N-\sinh a_0\,\mathsf e_1$, uniformly for fixed $a_0$. By Lemma~\ref{lem:bent}(a),
$\ang X{N_*}\ge0$. For the points above, $|X_0|,|X_3|\le(1+X_1^2)^{1/2}$, and therefore
\[
X_3\cosh a_0\ge X_1\sinh a_0-\eta(1+X_1^2)^{1/2},\qquad\eta=\eta(s,a_0)\to0\quad(s\to0).
\]
Let $X_1\to\infty$ along a sequence for which $X_3/X_1$ converges to a number $\kappa$. Then
$\tanh a_0-\eta/\cosh a_0\le\kappa\le1$ and $X_0/X_1\to(1-\kappa^2)^{1/2}$. By~\eqref{eq:belowQ},
$(1-\kappa^2)^{1/2}\sin t\ge\kappa\cos t$, that is,
$\kappa<1$ and $\tan t\ge\kappa(1-\kappa^2)^{-1/2}$. For $s\to0$ the lower bound for the right side tends to
$\sinh a_0$. This proves~\eqref{eq:deep}.

Now fix $s$ as in~\eqref{eq:deep}, and put $\beta'=\eps s/(8\mathsf A)$ and
$L_*=2a_0/\beta'$. Let $L_c$ be the length of $c$ in $m_+$ and $wL_c\ge L_*$. The proof of
Lemma~\ref{lem:counting} with $s$ and $\beta'$ in place of $s_1$ and $\beta$ shows that
$\min(\mathsf n^s_r,\mathsf n^s_l)\le\beta'L_c$ only on a set of length at most
$4\beta'\mathsf AL_c/s=\frac\eps2L_c$. At all other points
$w\min(\mathsf n^s_r,\mathsf n^s_l)>\beta'wL_c\ge2a_0$, and $\cos t\le\sin\eps'=\frac\eps2$
by~\eqref{eq:deep}. By Lemma~\ref{lem:depth} the points $V(p',t(p'))$ form a closed curve on
$S_-$ that is isotopic to $c$ and has length at most $\int_c\cos t\,dp'$. Hence
$L_c(m_-)\le\frac\eps2L_c+\frac\eps2L_c=\eps L_c$.
\end{proof}
\section{The bending laminations}\label{sec:laminations}

\begin{theorem}\label{thm:laminations}
The map $\Bend\colon X\to\Fill$ is a homeomorphism. Thus every pair of laminations that fill $S$ is the pair of bending laminations of exactly one spacetime with particles of the given angles, and this spacetime is not Fuchsian.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:fill} and Corollary~\ref{cor:local}, $\Bend$ is a local homeomorphism from $X$ to the open set $\Fill$.

It is also proper. To see this, let $\Bend(x_k,y_k)=(l_k,\mu_k)\to(l,\mu)\in\Fill$. The numbers $i(l_k,\mu_k)$ are bounded. By Theorem~\ref{thm:estimate} the lengths $L_{l_k}(x_k)$ and $L_{\mu_k}(x_k)$ are bounded, and by Lemma~\ref{lem:properlength} the points $x_k$ stay in a compact set. So do the points $y_k=E_L^{2\mu_k}(x_k)$. A limit $(x,y)$ of a subsequence satisfies~\eqref{eq:system} with $l$ and $\mu$, and $x\ne y$ because $l\neq0$. Hence $(x,y)\in X$.

A proper local homeomorphism is a covering map with finitely many sheets over every component of $\Fill$ that it meets.

The number of sheets can be read off from small laminations. Let $(l,\mu)\in\Fill$. We show that $(tl,t\mu)$ has exactly one preimage for all small $t>0$. A preimage is given by a fixed point $x_t$ of $E_L^{2tl}\circ E_L^{2t\mu}$, or by a zero of the map $\mathcal G_t$ in~\eqref{eq:Gt}. Theorem~\ref{thm:estimate} for $(tl,t\mu)$ gives
\[
t^2i(l,\mu)\ge c_0\,t\,L_l(x_t)\min(1,\beta tL_l(x_t))
\]
with constants $c_0,\beta>0$. Hence $L_l(x_t)$ is bounded for $0<t\le1$, and so is $L_\mu(x_t)$. By Lemma~\ref{lem:properlength} all points $x_t$ belong to a compact set, and their limits for $t\to0$ are zeros of $\mathcal G_0=2(e_l+e_\mu)$, that is, critical points of $L_l+L_\mu$. This function is proper and bounded from below, and by Corollary~\ref{cor:convex}(b) all its critical points are non-degenerate minima. By Morse theory it has exactly one critical point, because $\Teich$ is connected. The maps $\mathcal G_t$ are smooth in $(t,x)$ up to $t=0$, and the differential of $\mathcal G_0$ at this point is invertible. By the implicit function theorem $\mathcal G_t$ has exactly one zero near it for small $t>0$.

For $(l,\mu)\in\Fill$ the segment from $(l,\mu)$ to $(tl,t\mu)$ is contained in $\Fill$. Therefore every component of $\Fill$ contains points with exactly one preimage, and $\Bend$ is a covering with one sheet over every component. It is a bijective local homeomorphism, and hence a homeomorphism.
\end{proof}

Since $X$ is connected, $\Fill$ is connected as well. The existence of the spacetimes in Theorem~\ref{thm:laminations} is due to Bonsante and Schlenker~\cite[Thms.~1.4 and~1.11]{BS12}. In the proof above it follows from the covering property and from the solutions for small $t$.

\begin{corollary}\label{cor:onefixed}
Let $(l,\mu)\neq(0,0)$. The map $E_L^l\circ E_L^\mu\colon\Teich\to\Teich$ has exactly one fixed point if $l$ and $\mu$ fill $S$, and no fixed point otherwise. The fixed point depends continuously on $(l,\mu)$.
\end{corollary}
\begin{proof}
If $l$ and $\mu$ fill $S$, the fixed points are the first components of the points of $\Bend^{-1}(l/2,\mu/2)$. The remaining statement is part of Corollary~\ref{cor:fixed}.
\end{proof}
\section{A metric and a lamination on different sides}\label{sec:mixed}

\subsection{Statement}\label{sec:mixedstatement}
We now prescribe the metric $m_-$ of the past boundary component of the convex core and the bending lamination $l$ of the future one. Let
\begin{equation}\label{eq:K}
\mathcal K=\{(z,l)\in\Teich\times\ML:\ i(l,\nu)<L_\nu(z)\ \text{for all }\nu\in\ML\setminus\{0\}\}.
\end{equation}
The condition can be tested on the compact set of all $\nu$ with $L_\nu(z)=1$. Hence $\mathcal K$ is open. If $(z,l)\in\mathcal K$, then $(z,tl)\in\mathcal K$ for $0\le t\le1$. Thus $\mathcal K$ can be contracted to $\Teich\times\{0\}$, and it is contractible. For $l\neq0$ the set of all $z$ with $(z,l)\in\mathcal K$ is an open horoball of Thurston's asymmetric metric, by the description of the horofunctions by Walsh~\cite[Thm.~3.6]{Wal14}, if $n=0$.

\begin{theorem}\label{thm:mixed}
The map $\Phi$ that sends a spacetime $M=(x,y)$ to the pair $(m_-,l)$ is a homeomorphism from $\Teich\times\Teich$ onto $\mathcal K$. The same holds for the pair $(m_+,\mu)$.
\end{theorem}

The second statement follows from the first one, since $(y,x)$ has the metrics $m_-,m_+$ and the laminations $\mu,l$ in place of $m_+,m_-$ and $l,\mu$ by~\eqref{eq:mess}. The main step is infinitesimal and complements Theorem~\ref{thm:rigidity}.

\begin{theorem}\label{thm:mixeduniqueness}
For every spacetime $M$ the number $-1$ is not an eigenvalue of $\Psi_M$. If $M$ is not Fuchsian, then $\omega(v,\Psi_Mv)<0$ for all $v\ne0$, and all eigenvalues of $\Psi_M$ lie on the unit circle.
\end{theorem}

For a Fuchsian spacetime we put $\Psi_M=\id$. The weak inequality $i(l,\nu)\le L_\nu(m_-)$ is a consequence of known results if there are no particles. The lengths of closed curves on the surfaces of constant curvature $\kappa$ in the past of the convex core decrease as $\kappa$ decreases~\cite[Lemma~9.6]{BMS15}, and by a theorem of Belraouti on $C^2$ quasi-concave time functions~\cite[Thm.~2.10]{Bel15} they converge to the intersection numbers with $l$. We show that the inequality is strict, also in the presence of particles, that it is sufficient, and that the spacetime is unique.

Sections~\ref{sec:changecoordinates}--\ref{sec:proofminusone} contain the proof of Theorem~\ref{thm:mixeduniqueness}. As in Section~\ref{sec:rigidity} we begin with regular pairs. The method of that section does not apply directly, because a solution with $q(s)=-q(0)$ cannot be compared with a constant path. Instead we use that for regular pairs the statement holds for all starting points on an earthquake path, and we move the starting point to infinity.

\subsection{The change of coordinates along an earthquake}\label{sec:changecoordinates}
Let $(a,c)$ be a regular pair and let $l$, $x_s$, $\mathsf M$, $V_s$, $K_\pm$ and $Z$ be as in Section~\ref{sec:twists}. We use the coordinates $(\ell,\tau)$ of $a$ and the coordinates of $\lambda_c$, which we denote here by $(L,t)$ with $L_i=L_{c_i}$. Let $D(s)$ be the differential at $x_s$ of the change of coordinates from $(\ell,\tau)$ to $(L,t)$. By Lemma~\ref{lem:constant} it is a symplectic matrix, that is, it preserves the form
\[
\omega\bigl((\xi,\eta),(\xi',\eta')\bigr)=\eta\cdot\xi'-\xi\cdot\eta'
\]
on $\R^{2m}$, where $\xi$ stands for the lengths and $\eta$ for the twists. Since $E_L^{sl}$ is a translation in the coordinates $(\ell,\tau)$, the matrix of the differential of $E_L^{(s'-s)l}$ at $x_s$ in the coordinates $(L,t)$ is $D(s')D(s)^{-1}$.

Let $\mathsf J_h$ be defined by $\omega(\mathsf J_hv,\cdot)=h(v,\cdot)$ for a symmetric bilinear form $h$. We call a $C^1$ path $C(s)$ of symplectic matrices \emph{positive} if $C'=\mathsf J_hC$ with positive definite forms $h=h(s)$. If $C$ is positive and $C_0$ is symplectic, then $C_0C$ and $CC_0$ are positive as well. The vector field $e_l$ satisfies $\omega(\nabla^c_ve_l,\cdot)=\Hess^cL_l(v,\cdot)$, and the Hessian is positive definite by Corollary~\ref{cor:convex}(a). Therefore $D$ is a positive path.

\begin{lemma}\label{lem:Dlimits}
The limits $N_\pm=\lim_{s\to\pm\infty}D(s)$ exist and are symplectic, and
\[
N_-^{-1}N_+=-U,\qquad U(\xi,\eta)=(\xi,\eta-\mathsf X\xi),\qquad\mathsf X=K_+-K_- .
\]
The matrix $\mathsf X$ is positive definite.
\end{lemma}
\begin{proof}
By~\eqref{eq:Lci} the differentials $dL_i$ converge, and $\partial L/\partial\tau\to\pm\mathsf M$. Moreover, $L_i(x_s)=|s|(\mathsf MW)_i+O(1)$. The numbers $(\mathsf MW)_i$ are positive, since $\mathsf M$ has no zero row.

The twists grow at most linearly, which is seen as follows. Let $T_i$ be the twist parameters of $c$ in the sense of Section~\ref{sec:pants}. The functions $o_k$ in~\eqref{eq:Xk} for the pants decomposition $c$ satisfy $|o_k|\le C(1+|L|)$, because the feet of the perpendiculars and their translates that enter into $X_k$ differ by bounded multiples of the $L_i$. Let $q_i$ be a curve as in Lemma~\ref{lem:dual} for $c$. By~\eqref{eq:trace} we have $L_{q_i}\ge|i(q_i,c_i)T_i|-C(1+|L|)$. On the other hand, $L_{q_i}(x_s)\le L_{q_i}(x)+|s|\,i(q_i,l)$. Hence $|T(x_s)|=O(1+|s|)$.

Let $b=(b_1,\dots,b_m)$ be the pants decomposition used in Section~\ref{sec:lambdac} for $c$, such that $\mathsf B=(i(c_i,b_j))$ is invertible, and let $h_{b_j}$ be the asymptotic length functions with respect to $c$. By~\eqref{eq:hlinear} there is a linear map $\Lambda$ with
\begin{equation}\label{eq:hbtwo}
h_{b_j}=\sum_i\mathsf B_{ij}t_i+\Lambda_j(L).
\end{equation}
If all $L_i\geq1$, then the lengths $\rho_k$ of the perpendiculars in the pairs of pants of $c$ are at most $C(1+|L|)$ by Lemma~\ref{lem:arcs}, and~\eqref{eq:hb} shows that $h_{b_j}=\sum_i\mathsf B_{ij}T_i+O(1+|L|)$. It follows that $|t-T|\le C(1+|L|)$.

We now prove that $dt$ converges. For $r\in\mathbb N$ let $b_j^r$ be the image of $b_j$ under the $r$-th powers of the Dehn twists along all $c_i$, so that $L_{b_j^r}(L,t)=L_{b_j}(L,t+rL)$. The numbers $X_k$ in~\eqref{eq:trace} for $b_j^r$ and $c$ are $X_k^r=T_{i(k)}+rL_{i(k)}+o_k(L)$. If they are positive, then the summand of~\eqref{eq:trace} with $\epsilon=(1,\dots,1)$ is at least $e^{\min X_k^r}$ times any other summand, because $\sinh\le\cosh$. Taking logarithms we obtain
\begin{equation}\label{eq:uniformtrace}
|L_{b^r_j}-h_j^r|\le C\exp\bigl(-\min_kX_k^r\bigr),\qquad h_j^r=\sum_i\mathsf B_{ij}(t_i+rL_i)+\Lambda_j(L),
\end{equation}
where $C$ depends only on the number of crossings, and not on $L$. By the estimates for $L$, $T$ and $t-T$ there are a number $r$ and $s_0>0$ such that $X_k^r\ge|s|$ on the ball of radius $1$ around the point $x_s$ in the coordinates $(L,t)$ for all $|s|\ge s_0$ and all $k$. For these $s$ the ball lies in the chart and $L_i\ge1$ on it, because $L_i(x_s)$ grows linearly. We fix such an $r$. As the curves $b_j^r$, $r\in\mathbb N$, are different for fixed $j$, we may also assume that no $b_j^r$ is one of the $a_k$. On this ball $|L_{b_j^r}-h_j^r|\le Ce^{-|s|}$. The function $L_{b_j^r}$ is convex in $(L,t)$ by Proposition~\ref{prop:convex}, and $h_j^r$ is linear. A convex function $f$ with $|f|\le\eps$ on a ball of radius $1$ satisfies $|df|\le2\eps$ at the centre. Hence $dL_{b_j^r}-dh_j^r=O(e^{-|s|})$ at $x_s$ in the coordinates $(L,t)$.

On the other hand, Lemma~\ref{lem:trace} for the pants decomposition $a$ shows that the differentials $dL_{b_j^r}(x_s)$ converge in the coordinates $(\ell,\tau)$ for $s\to\pm\infty$, and that the derivatives with respect to $\tau_k$ converge to $\pm i(b_j^r,a_k)$. In these coordinates the error above is $O(e^{-|s|}(1+|dt|))$, since $dL$ is bounded. As $\mathsf B$ is invertible, the equation $\sum_i\mathsf B_{ij}dt_i=dh_j^r-r\sum_i\mathsf B_{ij}dL_i-\Lambda_j(dL)$ shows first that $dt$ is bounded, and then that it converges, and that $\partial t/\partial\tau\to\pm\mathsf R_0$ with the same matrix $\mathsf R_0$ for both signs. The limits $N_\pm$ of $D$ are symplectic, because this is a closed condition for matrices.

It remains to compute the product. We have shown that $N_\pm(0,\eta)=\pm(\mathsf M\eta,\mathsf R_0\eta)$. Hence $-N_-^{-1}N_+$ is a symplectic matrix that is the identity on $Z=\{\xi=0\}$, and it has the form $U(\xi,\eta)=(\xi,\eta-\mathsf X\xi)$ with a symmetric matrix $\mathsf X$. Let $V_*=\{dL=0\}$. Then $V_s=D(s)^{-1}V_*$, and in the limit the graph of $K_\pm$ is $N_\pm^{-1}V_*$. Thus $N_-^{-1}N_+=-U$ maps the graph of $K_+$ onto that of $K_-$, and this means $K_-=K_+-\mathsf X$. By Lemma~\ref{lem:concave}, $\mathsf X$ is positive definite.
\end{proof}

\subsection{The eigenvalue \texorpdfstring{$-1$}{-1} for regular pairs}\label{sec:minusone}
Let $C$ be a symplectic matrix without the eigenvalue $1$, and put $\mathsf Y=(\id+C)(\id-C)^{-1}$. Then
\begin{equation}\label{eq:SC}
\mathsf S_C(u,u')=\omega(u,\mathsf Yu')
\end{equation}
is a symmetric bilinear form, the Cayley transform of $C$. If $2u=v-Cv$, then $2\mathsf Yu=v+Cv$, and $\mathsf S_C(u,u)=\frac12\omega(v,Cv)$. The kernel of $\mathsf S_C$ consists of the vectors $u$ for which $v$ is an eigenvector of $C$ with the eigenvalue $-1$. Along a positive path with $C'=\mathsf J_hC$ we have $\mathsf Y'=2(\id-C)^{-1}C'(\id-C)^{-1}$, and for fixed $u$
\begin{equation}\label{eq:Smonotone}
\frac d{ds}\mathsf S_C(u,u)=\frac12\,\omega\bigl((\id-C)v,(\id-C)^{-1}C'v\bigr)=-\frac12\,\omega(Cv,C'v)=\frac12\,h(Cv,Cv).
\end{equation}
Here we used that $C^{-1}$ is adjoint to $C$ with respect to $\omega$ and that $(\id-C^{-1})Cv=-(\id-C)v$. Thus $\mathsf S_C$ is strictly increasing along positive paths.

Let $\mathcal N$ be the set of all symplectic matrices $C$ with $\omega(v,Cv)<0$ for all $v\ne0$. They do not have the eigenvalues $1$ and $-1$. The map $C\mapsto\mathsf S_C$ is a homeomorphism from $\mathcal N$ onto the convex cone of negative definite forms, since $\id+\mathsf Y$ is invertible if $\mathsf S_C$ is definite, and $C=(\mathsf Y-\id)(\mathsf Y+\id)^{-1}$.

We use the Maslov index for paths of Lagrangian subspaces and count the intersections with a fixed Lagrangian subspace, as in Section~\ref{sec:twists}. For a path $C(s)$ of symplectic matrices the \emph{index with respect to $-1$} is that of the path of the graphs of $C(s)$ with respect to the graph of $-\id$ in $(\R^{2m}\oplus\R^{2m},(-\omega)\oplus\omega)$. For a positive path all its crossing forms have the same sign, and we choose the sign such that the index is $\sum\dim\ker(C(s)+\id)$.

\begin{proposition}\label{prop:fromminusinfinity}
The matrix $N_-+D(s)$ is invertible for all $s\in\R$.
\end{proposition}
\begin{proof}
Let $C(s)=N_-^{-1}D(s)$, a positive path with $C(-\infty)=\id$ and $C(+\infty)=-U$. We show that $-1$ is not an eigenvalue of $C(s)$.

At the end of the path we can use $\mathsf S_C$. The number $1$ is not an eigenvalue of $-U$, and $\omega(v,-Uv)=-\xi\cdot\mathsf X\xi\le0$ for $v=(\xi,\eta)$. Hence $\mathsf S_{-U}$ is negative semidefinite. For large $s$ the form $\mathsf S_{C(s)}$ is defined and strictly increasing in $s$, and it converges to $\mathsf S_{-U}$. Therefore $\mathsf S_{C(s)}<\mathsf S_{-U}\le0$, and $C(s)\in\mathcal N$ for all $s\ge s_*$.

We compare $C(s)$ with a second path. Let $\mathsf J_0(\xi,\eta)=(-\eta,\xi)$ and $R_\varphi=\exp(\varphi\mathsf J_0)$. This is a positive path in $\varphi$, and $\omega(v,R_\varphi v)=-\sin(\varphi)|v|^2$. For $0\le r\le1$ let $U_r(\xi,\eta)=(\xi,\eta-r\mathsf X\xi)$. We have $\mathsf S_{-U_r}\le0$ as before, and $\varphi\mapsto-U_rR_\varphi$ is a positive path. Hence $-U_rR_{-\eps}\in\mathcal N$ for small $\eps>0$ and all $r$. Let $s_1\geq s_*$ be large and $\eps>0$ small. The second path consists of the three pieces
\[
R_\varphi\ (0\le\varphi\le\pi-\eps),\qquad-U_rR_{-\eps}\ (0\le r\le1),
\]
and the segment from $\mathsf S_{-UR_{-\eps}}$ to $\mathsf S_{C(s_1)}$ in the cone of negative definite forms. It joins $\id$ to $C(s_1)$. For $\varphi>0$ it lies in $\mathcal N$, and $-1$ is not an eigenvalue anywhere on it. The matrices on the last piece are close to $-U$, because the inverse Cayley transform is continuous at $\mathsf S_{-U}$.

To see that the two paths are homotopic, we use that two paths of symplectic matrices with the same ends differ up to homotopy by an element of $\pi_1(\mathrm{Sp}(2m))\cong\Z$. If they are applied to a Lagrangian subspace, then the generator changes the Maslov index by $\pm2$. It is therefore enough to compare the indices of the paths $C^{-1}\mathcal G$ with respect to $Z$, where $\mathcal G$ is the graph of $K_-$. For a positive path $C$ and $v\in\mathcal G$ we have $\omega(C^{-1}v,(C^{-1})'v)=h(v,v)$, so that all crossing forms are positive definite. For the path $C(s)$, $-\infty\le s\le s_1$, we have $C(s)^{-1}\mathcal G=D(s)^{-1}V_*=V_s$. The ends are transverse to $Z$, and the index is $m$ by Lemma~\ref{lem:count} if $s_1$ is large. For the second path, $R_{-\varphi}\mathcal G$ meets $Z$ for $0\le\varphi<\pi$ with the total dimension $m$, not for $\varphi=0$ and, if $\eps$ is small, not for $\pi-\eps\le\varphi<\pi$. The spaces $(-U_rR_{-\eps})^{-1}\mathcal G$ are close to the graph of $K_-+r\mathsf X$, and on the last piece the spaces are close to the graph of $K_-+\mathsf X=K_+$. All of them are transverse to $Z$. The index is again $m$.

The index with respect to $-1$ is therefore the same for both, since it does not change for homotopic paths with ends that do not have the eigenvalue $-1$. For the second path it is zero. For the positive path $C(s)$, $-\infty\le s\le s_1$, it is $\sum\dim\ker(C(s)+\id)$; no intersection occurs near $s=-\infty$, where $C$ is close to $\id$. Hence $-1$ is not an eigenvalue of $C(s)$ for $s\le s_1$, and $s_1$ can be chosen arbitrarily large.
\end{proof}

\begin{proposition}\label{prop:minusone}
Let $(a,c)$ be a regular pair, let $l=\sum_jW_ja_j$ with $W_j>0$, and let $\phi$ be the matrix of the differential of $E_L^{sl}$ at a point of $\Teich$, for some $s>0$, in the coordinates of $\lambda_c$. Then $-1$ is not an eigenvalue of $\phi$, and $\omega(v,\phi v)<0$ for all $v\ne0$.
\end{proposition}
\begin{proof}
For the first statement we have to show that $D(s_0)+D(s_1)$ is invertible for $s_0<s_1$. For $p,q\in\R$ let $C(p,q)=D(p)^{-1}D(q)$. It is a positive path in $q$ and, for the reversed orientation, in $p$. Suppose that $-1$ is an eigenvalue of $C(s_0,s_1)$. Intersections are isolated in $q$, and there is $s_1'>s_1$ such that $-1$ is not an eigenvalue of $C(s_0,s_1')$. The path $C(s_0,q)$, $s_0\le q\le s_1'$, starts at $\id$, and its index with respect to $-1$ is at least $1$. In the $(p,q)$-plane it is homotopic with fixed ends to the path through the points
\[
(s_0,s_0),\quad(-T,-T),\quad(-T,s_1'),\quad(s_0,s_1').
\]
On the first piece $C=\id$. On the second piece $-1$ is not an eigenvalue if $T$ is large. Otherwise there are $T_k\to\infty$ and $q_k\in[-T_k,s_1']$ for which $D(-T_k)+D(q_k)$ is singular, and we may assume that $q_k\to q\in[-\infty,s_1']$. In the limit $N_-+D(q)$ is singular. This is impossible for $q=-\infty$, where the matrix is $2N_-$, and for finite $q$ by Proposition~\ref{prop:fromminusinfinity}. On the third piece $p$ increases, and the index is not positive. The index of the whole path is therefore at most $0$, a contradiction.

For the second statement let $\phi_s$ be the matrix of the differential of $E_L^{sl}$ at the given point. It is a positive path with $\phi_0=\id$. We have $\omega(v,\phi_sv)=-s\Hess^cL_l(v,v)+O(s^2|v|^2)$, which is negative for small $s>0$ and $v\ne0$. The quadratic form $v\mapsto\omega(v,\phi_sv)$ has the polar form $\frac12\omega(v,(\phi_s-\phi_s^{-1})w)$, and it is degenerate if and only if $1$ or $-1$ is an eigenvalue of $\phi_s$. We have excluded $-1$. The proof of Proposition~\ref{prop:regular} excludes $1$ for all starting points and all $s>0$. Hence the form remains negative definite.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mixeduniqueness}}\label{sec:proofminusone}
Let $M$ be a non-Fuchsian spacetime with $\Bend(M)=(l,\mu)$. By Proposition~\ref{prop:dense} and Corollary~\ref{cor:local} there are points $M_k\to M$ in $X$ for which $\Bend(M_k)=(l_k,\mu_k)$ is regular. We repeat Step~1 of the proof of Theorem~\ref{thm:rigidity} with the graph of $-\id$ in place of the diagonal. Let $\Psi^k_\sigma$, $|\sigma|\le1$, be the matrices defined there. In the coordinates of $\lambda_{c^k}$ the matrix of $\Psi^k_\sigma$ is that of the differential of $E_L^{(2+\sigma)l_k}$ at $y_k$. By Proposition~\ref{prop:minusone}, $-1$ is not an eigenvalue of $\Psi^k_\sigma$. The forms $\mathsf H^k_\sigma$ satisfy~\eqref{eq:Hbounds}. Choose a Lagrangian subspace that is transverse to the graph of $-\id$ and to that of $\Psi_M$, and describe the graphs of $\Psi_\sigma^k$ by symmetric forms $\mathsf Z_\sigma^k$ on the graph of $-\id$. The kernel of $\mathsf Z_\sigma^k$ is the eigenspace of $\Psi^k_\sigma$ for the eigenvalue $-1$, and as in the proof of Theorem~\ref{thm:rigidity} we have, up to a common sign, $\mathsf Z_\sigma^k-\mathsf Z_{\sigma'}^k\ge\kappa'(\sigma-\sigma')$ for $-\sigma_0\le\sigma'\le\sigma\le\sigma_0$ with $\kappa'>0$ independent of $k$. If $-1$ were an eigenvalue of $\Psi_M$, then an eigenvalue of $\mathsf Z^k_\sigma$ would change its sign for some $|\sigma|<\sigma_0$ and large $k$, a contradiction.

By Proposition~\ref{prop:minusone} the form $\omega(v,\Psi_Mv)$ is a limit of negative definite forms, so that it is negative semidefinite. It is non-degenerate, because $1$ and $-1$ are not eigenvalues of $\Psi_M$ by Theorem~\ref{thm:rigidity} and by the first part. Hence it is negative definite. Let $\Psi_Mv=\lambda v$ with $\lambda\in\C$ and a complex vector $v=p+iq\ne0$. We extend $\omega$ to a complex bilinear form. The sum of the values of the quadratic form at $p$ and $q$ is $\frac12\omega(\bar v,(\Psi_M-\Psi_M^{-1})v)=\frac12(\lambda-\lambda^{-1})\omega(\bar v,v)$, and it is negative. Hence $\omega(\bar v,v)\ne0$, and $\omega(\bar v,v)=\omega(\Psi_M\bar v,\Psi_Mv)=|\lambda|^2\omega(\bar v,v)$ implies $|\lambda|=1$.\qed

\begin{corollary}\label{cor:mixedlocal}
The map $\Phi=(m_-,l)\colon\Teich\times\Teich\to\Teich\times\ML$ is a local homeomorphism.
\end{corollary}
\begin{proof}
The map $(x,y)\mapsto(x,l)$ with $y=E_R^{2l}(x)$ is a homeomorphism onto $\Teich\times\ML$ by Lemma~\ref{lem:flow}(c). In these coordinates $\Phi$ is the map $(x,l)\mapsto(g_l(x),l)$, where $g_l(x)$ is the metric $m_-$ of $(x,E_R^{2l}(x))$. By Proposition~\ref{prop:C1} the map $g_l$ is of class $C^1$, and with the notation $A=d_xE_R^{2l}$, $B=d_xE_L^{2\mu}$ and $G$ of its proof
\[
dg_l=\tfrac12G(\id+B^{-1}A)=\tfrac12G(\id+\Psi_M^{-1}).
\]
This holds also for $l=0$, where $dg_0=\id$. The differential is continuous in $(x,l)$, and it is invertible by Theorem~\ref{thm:mixeduniqueness}. By the inverse function theorem with the parameter $l$ the map $\Phi$ is a local homeomorphism.
\end{proof}

\subsection{Properness}\label{sec:mixedproper}
\begin{lemma}\label{lem:mixedproper}
Let $M_k=(x_k,y_k)$ be a sequence of spacetimes that leaves every compact subset of $\Teich\times\Teich$, and suppose that $\Phi(M_k)$ converges to $(z,l)\in\Teich\times\ML$. Then $(z,l)\notin\mathcal K$.
\end{lemma}
\begin{proof}
Let $\Phi(M_k)=(z_k,l_k)$, and let $\mu_k$ and $m_+^k$ be the past bending lamination and the future metric of $M_k$. By~\eqref{eq:mess}, $x_k=E_R^{\mu_k}(z_k)$ and $y_k=E_L^{\mu_k}(z_k)$. Since these points leave every compact set and $z_k\to z$, the laminations $\mu_k$ are unbounded, and we may assume that $L_{\mu_k}(z_k)\to\infty$. By~\cite[Thm.~6.2]{TomP} for $n\ge1$, applied to $M_k$ with the time orientation reversed, for every $\eps>0$ we have
\[
L_{\mu_k}(m_+^k)\le\eps L_{\mu_k}(z_k)
\]
for large $k$. Here only the metrics $z_k$ on the component that is bent along $\mu_k$ have to stay in a compact set, and nothing is assumed on $m_+^k$. If $n=0$, we use Lemma~\ref{lem:closedcollar} instead, again with the time orientation reversed. By~\eqref{eq:mess} the point $x_k$ is the image of $z_k$ under an earthquake along $\mu_k$ and the image of $m_+^k$ under the left earthquake along $l_k$. The first one preserves $L_{\mu_k}$, and the second one changes it by at most $i(l_k,\mu_k)$ by Lemma~\ref{lem:finite} and continuity. Hence
\[
i(l_k,\mu_k)\ge L_{\mu_k}(x_k)-L_{\mu_k}(m_+^k)\ge(1-\eps)L_{\mu_k}(z_k).
\]
Let $\nu_k=\mu_k/L_{\mu_k}(z_k)$. After passing to a subsequence $\nu_k\to\nu$ with $L_\nu(z)=1$, and $i(l,\nu)\ge1-\eps$ for every $\eps>0$. Thus $i(l,\nu)\ge L_\nu(z)$.
\end{proof}

\subsection{The necessary condition}\label{sec:necessary}
\begin{proposition}\label{prop:necessary}
We have $\Phi(M)\in\mathcal K$ for every spacetime $M$.
\end{proposition}
\begin{proof}
Let $\Phi(M)=(m_-,l)$. We may assume that $l\ne0$. The past component of the complement of the convex core is foliated by surfaces $\Sigma_\kappa$ of constant curvature $\kappa\in(-\infty,-1)$, which are locally strictly convex, are orthogonal to the particles and have the convex core on their convex side. This is due to Barbot, B\'eguin and Zeghib~\cite[Thm.~2.1]{BBZ11} for $n=0$ and to Chen and Schlenker~\cite[Thm.~1.1, Prop.~4.5 and~4.6]{CS20} for particles. The surface $\Sigma_{\kappa'}$ lies in the strict past of $\Sigma_\kappa$ if $\kappa'<\kappa$~\cite[Lemma~3.13]{CS20}. For $\nu\in\ML$ let $L_\nu(\kappa)$ be the length of $\nu$ in $\Sigma_\kappa$. It is continuous in $\nu$ and $\kappa$~\cite[Remark~4.8]{CS20}, and for fixed $\kappa$ it is a continuous function of $M$~\cite[Thm.~1.2]{CS20}. On a closed surface the curvature is a continuous time function on the past component by~\cite[Thm.~2.1]{BBZ11}, where the curvature is normalized as $\kappa+1$. This contains the order of the surfaces, the continuity in $\kappa$ and the exhaustion for $\kappa\to-\infty$ that is used in Step~2. The continuity in $M$ is contained in~\cite[Lemma~9.3 and Def.~9.8]{BMS15}, and the proof of~\cite[Lemma~3.23]{CS20} applies without change. We show that
\begin{equation}\label{eq:chain}
i(l,\nu)\le L_\nu(\kappa')\le(1-\eps)L_\nu(\kappa)\le(1-\eps)L_\nu(m_-)
\end{equation}
for suitable $\kappa'<\kappa$ and $\eps>0$ and all $\nu\in\ML$. This proves the proposition. The last inequality is~\cite[Lemma~3.23]{CS20} for closed curves, and it holds for all $\nu$ by continuity.

\emph{Step 1. For every $\kappa$ and all $\kappa'<\kappa$ close to $\kappa$ there is $\eps>0$ with $L_\nu(\kappa')\le(1-\eps)L_\nu(\kappa)$ for all $\nu\in\ML$.} It suffices to consider simple closed curves $\nu$. By Lemma~\ref{lem:distance} their geodesic representatives in $\Sigma_\kappa$ lie in a compact set $\mathsf K\subset\Sigma_\kappa$ without cone points. If $\kappa'$ is close to $\kappa$, then the past unit normals of $\Sigma_\kappa$ over $\mathsf K$ meet $\Sigma_{\kappa'}$ after a small time $\varrho>0$, which depends smoothly on the point. Let $B$ be the shape operator of $\Sigma_\kappa$ with the sign for which it is positive definite. The metric that is induced by the map from $\mathsf K$ to $\Sigma_{\kappa'}$ is
\[
\mathrm I\bigl((\cos\varrho-\sin\varrho\,B)\,\cdot,(\cos\varrho-\sin\varrho\,B)\,\cdot\bigr)-d\varrho^2\le\cos^2(\varrho)\,\mathrm I
\]
for small $\varrho$. Since $\varrho$ is bounded from below on $\mathsf K$, the image of the geodesic $\nu$ is shorter by a factor $1-\eps$ that does not depend on $\nu$. By continuity in $\kappa$ it follows that $L_\nu(\kappa)$ is non-decreasing in $\kappa\in(-\infty,-1)$.

\emph{Step 2. If $l=wc$ with a simple closed curve $c$, then $\liminf_{\kappa\to-\infty}L_\nu(\kappa)\ge i(l,\nu)$ for every simple closed curve $\nu$.} We use Lemma~\ref{lem:collar}. The past unit normals of the support planes of $S_+$ at the points of $c$ form an annulus with the coordinates $\xi\in\R/L_c\Z$, the arc length on $c$, and $u\in[0,w]$, the hyperbolic distance of the normals. The geodesics in these directions fill a subset of the regular part of $M$ that is homeomorphic to the annulus times $(0,\pi/2)$. Let $\tau$ be $\pi/2$ minus the distance to $S_+$. If $z(\xi)$ is a unit speed parametrization of $\tilde c$ and $-N(u)$ are the normals, then the points are $\sin\tau\,z(\xi)-\cos\tau\,N(u)$, and the metric is
\[
-d\tau^2+\cos^2(\tau)\,du^2+\sin^2(\tau)\,d\xi^2 .
\]
For every $\eta>0$ the points with $\tau=\eta$ in the past of $S_+$ form a compact set, which is contained in the future of $\Sigma_\kappa$ if $-\kappa$ is large, by~\cite[Prop.~4.4]{CS20}. A point with $\tau\ge\eta$ has a point with $\tau=\eta$ in its causal past and lies in the future of $\Sigma_\kappa$ as well. Therefore $0<\tau<\eta$ on $\Sigma_\kappa$ for such $\kappa$. Each normal geodesic is the past part of an inextendible timelike curve and meets the Cauchy surface $\Sigma_\kappa$ exactly once. Thus $\Sigma_\kappa$ is given in the strip by a function $\tau=f(u,\xi)$ with $0<f<\eta$.

The surfaces $\xi=\mathrm{const}$ are totally geodesic, and their spacelike geodesics are given by $\tan\tau=\alpha\cosh u+\beta\sinh u$. Since the future of $\Sigma_\kappa$ is locally convex, $F=\tan f$ satisfies $F_{uu}\ge F>0$. A convex function with values in $(0,\tan\eta)$ satisfies $|F_u|\le\tan(\eta)/\delta$ for $\delta\le u\le w-\delta$, and there
\begin{equation}\label{eq:fu}
|f_u|\le\tan(\eta)/\delta .
\end{equation}
The surfaces $u=\mathrm{const}$ are also totally geodesic, and their spacelike geodesics are given by $\cot\tau=\alpha\cosh\xi+\beta\sinh\xi$. Hence $\mathsf g=\cot f$ satisfies $\mathsf g_{\xi\xi}\le\mathsf g$. Therefore, for all $\xi_0$ and $\xi$,
\[
\mathsf g(\xi_0+\xi)\le\mathsf g(\xi_0)\cosh\xi+\mathsf g_\xi(\xi_0)\sinh\xi .
\]
The left side minus the right side, as a function $h$ of $\xi$, satisfies $h''\le h$ and $h(0)=h'(0)=0$, and the argument after~\eqref{eq:sturm} shows $h\le0$ in both directions.
The function $\mathsf g$ is positive and periodic with the period $L_c$, and it has a positive minimum $\mathsf g_0$. Therefore $|\mathsf g_\xi|<\mathsf g$, and the minimum of the right side over $\xi$ gives $\mathsf g^2-\mathsf g_\xi^2\ge\mathsf g_0^2$ at $\xi_0$. The first inequality implies $\mathsf g_0\ge e^{-L_c/2}\max\mathsf g$. It follows that
\begin{equation}\label{eq:fxi}
\frac{f_\xi^2}{\sin^2f}=\cos^2(f)\,\frac{\mathsf g_\xi^2}{\mathsf g^2}\le1-e^{-L_c}.
\end{equation}
The gradient of the function $u$ on $\Sigma_\kappa$ satisfies
\[
|\nabla u|^2=\Bigl(\cos^2f-\frac{f_u^2}{1-f_\xi^2/\sin^2f}\Bigr)^{-1}\le\bigl(\cos^2\eta-e^{L_c}\tan^2(\eta)/\delta^2\bigr)^{-1}
\]
for $\delta\le u\le w-\delta$ by~\eqref{eq:fu} and~\eqref{eq:fxi}, if $\eta$ is small. For fixed $\delta$ and $\eta\to0$ the right side tends to $1$. The part $\delta\le u\le w-\delta$ of $\Sigma_\kappa$ in the strip is an annulus with a core isotopic to $c$. Every curve isotopic to $\nu$ has at least $i(c,\nu)$ arcs that cross this annulus from one boundary curve to the other one. Hence $\liminf L_\nu(\kappa)\ge(w-2\delta)\,i(c,\nu)$ for every $\delta>0$.

\emph{Step 3. We have $i(l,\nu)\le L_\nu(\kappa)$ for all $\nu\in\ML$ and all $\kappa$.} If $l=wc$ and $\nu$ is a simple closed curve, this follows from Steps~1 and~2. For general $l$ choose weighted curves $l_k\to l$ and consider the spacetimes $(x,E_R^{2l_k}(x))$, which converge to $M=(x,y)$. For fixed $\kappa$ the lengths $L_\nu(\kappa)$ in these spacetimes converge to that in $M$. For general $\nu$ we use the density of weighted curves.

Step~3 for $\kappa'$ and Step~1 yield~\eqref{eq:chain}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mixed}}\label{sec:proofmixed}
By Proposition~\ref{prop:necessary}, $\Phi$ maps $\Teich\times\Teich$ to $\mathcal K$. It is a local homeomorphism by Corollary~\ref{cor:mixedlocal}, and it is proper as a map to $\mathcal K$ by Lemma~\ref{lem:mixedproper}. Hence $\Phi$ is a covering of the connected set $\mathcal K$. As $\mathcal K$ is contractible and $\Teich\times\Teich$ is connected, $\Phi$ is a homeomorphism.\qed

\begin{corollary}\label{cor:mixedearthquake}
Let $z\in\Teich$ and $l\in\ML$. There is a lamination $\mu\in\ML$ with $E_L^{2l}(E_L^{\mu}(z))=E_R^{\mu}(z)$ if and only if $i(l,\nu)<L_\nu(z)$ for all $\nu\in\ML\setminus\{0\}$. In this case $\mu$ is unique, and it depends continuously on $(z,l)$.
\end{corollary}
\begin{proof}
By~\eqref{eq:mess} and~\eqref{eq:system} the equation says that the spacetime $(x,y)$ with $x=E_R^\mu(z)$ and $y=E_L^\mu(z)$ has the past metric $z$ and the future bending lamination $l$.
\end{proof}
\section{Quasi-Fuchsian manifolds}\label{sec:hyperbolic}

In this section $S$ is closed of genus $g\ge2$, so that $n=0$ and $\dim\Teich=2m=6g-6$. Let $\mathcal{QF}$ be the space of quasi-Fuchsian hyperbolic structures on $S\times\R$ up to isotopy, and let $\mathcal F\subset\mathcal{QF}$ be the locus of Fuchsian structures. The boundary of the convex core of $\rho\in\mathcal{QF}$ carries hyperbolic metrics $m_\pm\in\Teich$ and bending laminations $b_\pm\in\ML$. If $\rho$ is Fuchsian, then $m_+=m_-$ and $b_\pm=0$. We denote by $c_\pm$ the conformal structures at infinity, which we also regard as points of $\Teich$, by means of the identification of both ends with $S$. Let $\ML_{<\pi}\subset\ML$ be the set of the laminations in which every closed leaf has weight less than $\pi$. The bending laminations of quasi-Fuchsian structures belong to $\ML_{<\pi}$~\cite{BO04}.

\begin{theorem}\label{thm:hyperbolic}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map $(m_-,b_+)\colon\mathcal{QF}\to\Teich\times\ML_{<\pi}$ is a homeomorphism.
\item The map $(c_-,m_+)\colon\mathcal{QF}\to\Teich\times\Teich$ is a homeomorphism, and it restricts to a $C^1$ diffeomorphism from $\mathcal{QF}\setminus\mathcal F$ onto its image.
\item Let $\rho\in\mathcal{QF}\setminus\mathcal F$ and $v\in T_\rho\mathcal{QF}$. If the first variation of one of the pairs $(m_-,b_+)$, $(c_-,m_+)$, $(c_-,b_+)$ in the direction $v$ vanishes, then $v=0$.
\end{enumerate}
\end{theorem}

Existence in~(a) is due to Lecuire and to Mesbah~\cite[Thm.~C]{Mes23}, and uniqueness was asked by Mess~\cite[end of Sec.~7]{Mes07} and again in~\cite[Question~0.2]{Mes23}. Mesbah proved that the map is injective on a neighbourhood of $\mathcal F$~\cite[Thm.~D and Cor.~6.18]{Mes23}. Existence in~(b) is a theorem of Chen and Schlenker~\cite[Thm.~1.5]{CS22}, who leave uniqueness open; it is also a question of Mess. That $(c_-,b_+)$ is a homeomorphism onto $\Teich\times\ML_{<\pi}$ was proved by Dular~\cite[Thm.~6.1]{Dul25}. By symmetry the theorem holds with the two ends exchanged. For smooth data on convex surfaces the statement that corresponds to~(c) is~\cite[Prop.~3.1]{CS22}.

The proof uses the following theorem of Dular and Schlenker.

\begin{theorem}[{\cite[Thm.~1.2]{DS26}}]\label{thm:DS}
The map $(m_+,m_-)\colon\mathcal{QF}\to\Teich\times\Teich$ is of class $C^1$, and its differential is injective at every $\rho\in\mathcal{QF}\setminus\mathcal F$.
\end{theorem}

The differentiability is due to Bonahon~\cite[Thm.~1]{Bon98}. We study a quadratic form $G_\rho$ on $T_\rho\mathcal{QF}$ that pairs the variation of the metrics with that of the bending. The variation of the bending in the direction $v$ is, up to a sign, that of the metrics in the direction $iv$. This is due to Bonahon~\cite{Bon98} and is also used in~\cite[Sec.~6]{DS26}. Hence Theorem~\ref{thm:DS} implies that $G_\rho$ is non-degenerate. At suitable points close to $\mathcal F$ we compute that $G_\rho$ is negative definite. It is therefore definite on $\mathcal{QF}\setminus\mathcal F$.

\subsection{Pleated surfaces}\label{sec:pleated}
Let $\mathcal R$ be the complex manifold of conjugacy classes of irreducible representations $\pi_1(S)\to\PSL_2(\C)$ in the component that contains the Fuchsian ones. It has complex dimension $2m$, it contains $\Teich$ as a totally real submanifold, and $\mathcal{QF}$ is an open subset. By Goldman~\cite{Gol84} it carries a holomorphic symplectic form $\omega_{\C}$ whose restriction to $\Teich$ is the form $\omega$ of Section~\ref{sec:omega}.

Let $\bar S$ be the surface $S$ with the opposite orientation. In this section left earthquakes are defined by the orientation of $S$, as before, whereas complex projective structures, conformal structures and grafting refer to $\bar S$. With this choice, grafting along a lamination corresponds to $i$ times the left earthquake along it. Indeed, if a leaf is lifted to the geodesic from $0$ to $\infty$ in the upper half-plane and the side on the left is kept fixed, then on the other side the right earthquake and the grafting on $\bar S$ change the developing map by the factors $e^{-t}$ and $e^{-is}$, respectively, and the right earthquake on $\bar S$ is the left earthquake on $S$.

For $m\in\Teich$ and $b\in\ML$ let $\phi(m,b)\in\mathcal R$ be the holonomy of the pleated surface with the metric $m$ and the bending $b$. The map $\phi$ is a local homeomorphism, since it is the composition of Thurston's homeomorphism from $\Teich\times\ML$ to the space of complex projective structures on $\bar S$ and of the holonomy map~\cite[\S4]{Bon98}. Let $\lambda$ be a maximal geodesic lamination that contains the support of $b$. Bonahon~\cite{Bon96} describes the pleated surfaces with pleating locus in $\lambda$ by a complex cocycle $\sigma+i\beta$ on $\lambda$, where $\sigma$ is the shear cocycle of the metric and $\beta$ is the bending cocycle with values in $\R/2\pi\Z$. This is a holomorphic coordinate system of an open subset of $\mathcal R$. We normalize the signs such that the left earthquake along a lamination $l$ carried by $\lambda$ adds $l$ to $\sigma$.

We fix the orientation of $S$ and regard both components of the boundary of the convex core as pleated surfaces that are parametrized by $S$. They are bent to opposite sides of $S$. We name them such that the bending cocycle of the first one is $b_+$ and that of the second one is $-b_-$. Thus $\rho=\phi(m_+,b_+)$ and $\bar\rho=\phi(m_-,b_-)$, where the bar denotes the complex conjugation of $\mathcal R$. The metrics, the conformal structures at infinity and the laminations are carried along with these names, and by the symmetry of Theorem~\ref{thm:hyperbolic} the choice does not matter.

\begin{lemma}\label{lem:pleated}
Let $\rho=\phi(m,b)$. There is an $\R$-linear injective map $A\colon T_m\Teich\to T_\rho\mathcal R$ such that $T_\rho\mathcal R=A(T_m\Teich)\oplus iA(T_m\Teich)$ and such that the following holds for $v=Au+iAt$ with $u,t\in T_m\Teich$. The variation of $b$ is the tangent vector of $\ML$ in the sense of~\cite[\S1]{Bon98}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The variation in the direction $v$ of the metric $m$, defined by a local inverse of $\phi$, is $u$, and that of the bending $b$ vanishes if and only if $t=0$.
\item For $v'=Au'+iAt'$ we have $\omega_{\C}(v,v')=\omega(u,u')-\omega(t,t')+i\bigl(\omega(u,t')+\omega(t,u')\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
By~\cite[Cor.~6 and Prop.~10]{Bon98} the map $\phi$ has an injective tangent map at $(m,b)$, and for every maximal lamination $\lambda$ that contains the support of $b$ the vector $A u=T\phi(u,0)$ is the image of $u$ under the differential of $\sigma\mapsto\sigma+ib$ in the coordinates of $\lambda$. Hence $A$ is linear and does not depend on $\lambda$. By~\cite[proof of Prop.~12]{Bon98} the spaces $A(T_m\Teich)$ and $iA(T_m\Teich)$ are complementary, and the tangent vectors of the curves $\phi(m,b_\tau)$ fill the second one. This proves the first statement and~(a).

By~\cite{SB01} the form $\omega$ has constant coefficients in the coordinates $\sigma$ of $\Teich$. In the coordinates $\sigma+i\beta$ the coefficients of $\omega_{\C}$ are holomorphic functions that are constant for $\beta=0$, and by the identity theorem they are constant on the component of the domain that contains the points with $\beta=0$. Every $\sigma+i\beta$ for which $\sigma$ is the shear cocycle of a hyperbolic metric occurs~\cite{Bon96}. Hence this component contains the path $\sigma+i\tau b$, $0\le\tau\le1$, and therefore $\omega_{\C}(Au,Au')=\omega(u,u')$. Since $\omega_{\C}$ is complex bilinear, (b) follows.
\end{proof}

Let $\rho\in\mathcal{QF}$ and $v\in T_\rho\mathcal{QF}$. For the first boundary component we write $v=A_+u_++iA_+t_+$. For the second one we apply the lemma to $\bar\rho=\phi(m_-,b_-)$ and conjugate. The result is a decomposition $v=A_-u_-+iA_-t_-$ with the same properties, with $m_-$ and $b_-$ in~(a) and with formula~(b), because $\omega_{\C}(\bar v,\bar v')$ is the conjugate of $\omega_{\C}(v,v')$. By construction $u_\pm(v)$ is the derivative of $m_\pm$ in the direction $v$, and
\begin{equation}\label{eq:iv}
t_\pm(v)=-u_\pm(iv).
\end{equation}

\subsection{The quadratic form}\label{sec:G}
For $v,v'\in T_\rho\mathcal{QF}$ let
\begin{equation}\label{eq:G}
G_\rho(v,v')=\omega(t_+(v),u_+(v'))-\omega(t_-(v),u_-(v')).
\end{equation}

\begin{lemma}\label{lem:G}
The bilinear form $G_\rho$ is symmetric, it satisfies $G_\rho(iv,iv')=G_\rho(v,v')$, and it depends continuously on $\rho\in\mathcal{QF}$. If $\rho\notin\mathcal F$, then it is non-degenerate.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:pleated}(b) for both boundary components expresses the same number $\omega_{\C}(v,v')$. The imaginary parts are equal, that is,
\[
\omega(u_+(v),t_+(v'))+\omega(t_+(v),u_+(v'))=\omega(u_-(v),t_-(v'))+\omega(t_-(v),u_-(v')),
\]
and this is the equation $G_\rho(v,v')=G_\rho(v',v)$. By~\eqref{eq:iv} we have $t_\pm(iv)=u_\pm(v)$ and $u_\pm(iv)=-t_\pm(v)$, and hence $G_\rho(iv,iv')=G_\rho(v',v)$. The form is continuous in $\rho$ because $u_\pm$ is the derivative of the $C^1$ map $m_\pm$ and $t_\pm$ is given by~\eqref{eq:iv}.

Let $\rho\notin\mathcal F$, and suppose that $G_\rho(v',v)=0$ for all $v'$. By Theorem~\ref{thm:DS} the map $v'\mapsto(u_+(v'),u_-(v'))$ is an isomorphism from $T_\rho\mathcal{QF}$ onto $T_{m_+}\Teich\times T_{m_-}\Teich$, since both spaces have dimension $4m$. By~\eqref{eq:iv} the same holds for $(t_+,t_-)$. As $\omega$ is non-degenerate, $u_+(v)=u_-(v)=0$, and Theorem~\ref{thm:DS} yields $v=0$.
\end{proof}

\begin{lemma}\label{lem:sign}
There is $\rho\in\mathcal{QF}\setminus\mathcal F$ for which $G_\rho$ is negative definite.
\end{lemma}
\begin{proof}
Let $a$ and $c$ be pants decompositions and let $\alpha=\sum\alpha_ja_j$ and $\gamma=\sum\gamma_jc_j$, with positive weights, be laminations that fill $S$. The function $L_\alpha+L_\gamma$ has a unique critical point $m_0\in\Teich$, and its Hessian at $m_0$ is positive definite; see~\cite{Ker92} and Corollary~\ref{cor:convex}(b). Let $\lambda_a$ and $\lambda_c$ be maximal laminations that contain $a$ and $c$. Let $z$ and $w$ be the coordinates $\sigma+i\beta$ of $\lambda_a$ and $\lambda_c$ near $m_0$, and let $w=f(z)$ be the coordinate change. It is holomorphic, and it is real for real $z$. We regard $\alpha$ and $\gamma$ as real vectors in the two coordinate systems, and we write $\omega$ for the constant form in both of them. Thus
\begin{equation}\label{eq:symplectic}
\omega(f'(z)p,f'(z)q)=\omega(p,q).
\end{equation}
By the choice of signs $e_\alpha=\alpha$ in the first system and $e_\gamma=\gamma$ in the second one. For real $x$ we therefore have, in the first system,
\begin{equation}\label{eq:dL}
d(L_\alpha+L_\gamma)_x(p)=\omega(\alpha,p)+\omega(\gamma,f'(x)p).
\end{equation}
By~\eqref{eq:symplectic} it vanishes at $x=m_0$ if and only if $f'(m_0)\alpha=-\gamma$.

We first construct $\rho$. For real $x$ and small $s\ne0$ put $F(x,s)=\frac1s\operatorname{Im}f(x+is\alpha)+\gamma$. This function extends to $s=0$ analytically with $F(x,0)=f'(x)\alpha+\gamma$. We have $F(m_0,0)=0$, and the derivative of $F(\cdot,0)$ at $m_0$ is $q\mapsto f''(m_0)(\alpha,q)$. It is injective: by~\eqref{eq:dL} and the derivative of~\eqref{eq:symplectic} the Hessian $H$ of $L_\alpha+L_\gamma$ at $m_0$ satisfies
\begin{equation}\label{eq:Hess}
H(p,q)=\omega(\gamma,f''(m_0)(p,q))=-\omega(f'(m_0)\alpha,f''(m_0)(p,q))=\omega(f''(m_0)(\alpha,p),f'(m_0)q),
\end{equation}
where the derivative of~\eqref{eq:symplectic} is taken for the vectors $\alpha,q$ in the direction $p$, and $H$ is non-degenerate. By the implicit function theorem there are points $x_s\to m_0$ with $F(x_s,s)=0$ for small $s>0$. Let $\rho_s$ be the point with the coordinate $z=x_s+is\alpha$. Then $\rho_s=\phi(x_s,s\alpha)$, and its second coordinate $w$ has the imaginary part $-s\gamma$, so that $\bar\rho_s=\phi(y_s,s\gamma)$ with $y_s=\operatorname{Re}f(x_s+is\alpha)$. As $s\to0$, the metrics $m_\pm(\rho_s)$ tend to $m_0$ and the laminations $b_\pm(\rho_s)$ tend to $0$. Since $\phi$ is injective near $(m_0,0)$, it follows that $m_+(\rho_s)=x_s$, $b_+(\rho_s)=s\alpha$ and $b_-(\rho_s)=s\gamma$ for small $s$.

Let $v=p+iq$ in the coordinates $z$, with real $p$ and $q$. Then $u_+=p$ and $t_+=q$. Put $A=f'(x_s)$ and $C=f''(x_s)(\alpha,\cdot)$. In the coordinates $w$ the vector $v$ is
\[
f'(x_s+is\alpha)(p+iq)=(A+isC)(p+iq)+O(s^2)=(Ap-sCq)+i(Aq+sCp)+O(s^2),
\]
where the constant in $O(s^2)$ is uniform for $p$ and $q$ in bounded sets. The real part is $u_-$ and the imaginary part is $t_-$. By~\eqref{eq:symplectic},
\[
G_{\rho_s}(v,v)=\omega(q,p)-\omega(Aq+sCp,Ap-sCq)+O(s^2)=-s\bigl(\omega(Cp,Ap)+\omega(Cq,Aq)\bigr)+O(s^2).
\]
By~\eqref{eq:Hess} the bracket tends to $H(p,p)+H(q,q)$ as $s\to0$. Hence $G_{\rho_s}$ is negative definite for small $s>0$. The structure $\rho_s$ is not Fuchsian because $b_+(\rho_s)\ne0$.
\end{proof}

\begin{proposition}\label{prop:definite}
The form $G_\rho$ is negative definite for all $\rho\in\mathcal{QF}\setminus\mathcal F$.
\end{proposition}
\begin{proof}
By the simultaneous uniformization theorem, $\mathcal{QF}$ is diffeomorphic to $\Teich\times\Teich$, where $\mathcal F$ corresponds to the diagonal, up to the identification of the two ends. This is a closed submanifold of codimension $6g-6\ge6$, and its complement is connected. By Lemma~\ref{lem:G} the signature of $G_\rho$ is constant there, and the assertion follows from Lemma~\ref{lem:sign}.
\end{proof}

If the first variation of $(m_-,b_+)$ in the direction $v$ is zero, then $u_-(v)=0$ and $t_+(v)=0$ by Lemma~\ref{lem:pleated}(a). In this case $G_\rho(v,v)=0$, and hence $v=0$. This is Theorem~\ref{thm:hyperbolic}(c) for the first pair.

\subsection{The conformal structure at infinity}\label{sec:conformal}
Let $\mathcal P$ be the space of marked complex projective structures on $\bar S$ and let $c\colon\mathcal P\to\Teich$ be the map to the underlying conformal structure. The holonomy map $\mathcal P\to\mathcal R$ is a local biholomorphism, and $\mathcal P$ is a holomorphic affine bundle over $\Teich$ with its complex structure. The fibres are Lagrangian for $\omega_{\C}$ by a theorem of Kawai~\cite{Kaw96}; see~\cite[Cor.~6.11]{Lou15}. Every $Z\in\mathcal P$ has a pleated surface with Thurston's coordinates $(m,b)\in\Teich\times\ML$, and its holonomy is $\phi(m,b)$. For $v\in T_Z\mathcal P$ we write $v=Au+iAt$ as in Lemma~\ref{lem:pleated}, and we put
\[
g_Z(v,v')=\omega(t(v),u(v')) .
\]
This form is continuous in $Z$, because $m$ is a $C^1$ function on $\mathcal P$~\cite[Prop.~12]{Bon98} and $t(v)=-u(iv)$.

\begin{lemma}\label{lem:conformal}
Let $W_Z\subset T_Z\mathcal P$ be the kernel of $dc$. The restriction of $g_Z$ to $W_Z$ is symmetric and positive definite.
\end{lemma}
\begin{proof}
The space $W_Z$ is a complex subspace of real dimension $2m$. Since $\omega_{\C}$ vanishes on it, the imaginary part in Lemma~\ref{lem:pleated}(b) is zero, and this means $g_Z(v,v')=g_Z(v',v)$ for $v,v'\in W_Z$.

Let $v\in W_Z$ with $t(v)=0$. Then $v=T\phi(u,0)$ is tangent to a family with constant bending lamination $b$ and constant conformal structure to first order. Scannell and Wolf proved that the grafting map $m\mapsto c(m,b)$ is a real analytic diffeomorphism of $\Teich$~\cite{SW02}; see~\cite[Thm.~1.2]{DW08} for this formulation. Since $dc(T\phi(u,0))$ is the image of $u$ under its differential, $u=0$ and $v=0$. If $u(v)=0$, then $iv\in W_Z$ and $t(iv)=u(v)=0$, and again $v=0$. Hence $t$ and $u$ are isomorphisms from $W_Z$ to $T_m\Teich$, and $g_Z$ is non-degenerate on $W_Z$. As $\mathcal P$ is connected, it suffices to consider one structure $Z$.

Let $Z$ be the Fuchsian structure of $m\in\Teich$, so that $b=0$. The map $c$ is holomorphic and it is the identity on $\Teich$. If $J$ is the complex structure of $\Teich$ as the Teichm\"uller space of $\bar S$, then $dc(Au+iAt)=u+Jt$. Here the orientation of $\bar S$ matters: by Section~\ref{sec:pleated} the vector $iAe_l$ is tangent to the grafting along $l$ on $\bar S$. Therefore $W_Z=\{u=-Jt\}$, and $g_Z(v,v)=-\omega(t,Jt)$. As $\omega$ is a multiple of the K\"ahler form of the Weil--Petersson metric~\cite{Wol83}, this form is definite, and it remains to find its sign for one vector $t$. Take a simple closed curve $a$ and $t=e_a$. The curve $s\mapsto\phi(m,sa)$, $s\ge0$, belongs to the grafting of $m$ along $a$ and has the tangent vector $iAe_a$ at $s=0$. The derivative of the conformal structure along it is $Je_a$. By~\cite[Cor.~3.2]{McM98} grafting along $a$ does not increase the length of $a$. This can also be seen directly: the grafted metric has curvature between $-1$ and $0$ and is not smaller than the hyperbolic metric in its conformal class, and $a$ has the length $L_a(m)$ in it. Hence $\omega(e_a,Je_a)=dL_a(Je_a)\le0$, and $g_Z(v,v)\ge0$ for this $v$. Since the form is definite, it is positive.
\end{proof}

Let $\rho\in\mathcal{QF}$. The ends of the manifold carry projective structures. The complex conjugate $Z_-$ of the one at the second end is a point of $\mathcal P$ with the holonomy $\bar\rho$, with Thurston's coordinates $(m_-,b_-)$ and with $c(Z_-)=c_-$. If $v=A_-u_-+iA_-t_-$, then $\bar v$ has the components $u_-$ and $-t_-$, and hence
\begin{equation}\label{eq:Gminus}
G_\rho(v,v)=\omega(t_+(v),u_+(v))+g_{Z_-}(\bar v,\bar v).
\end{equation}
Let $\rho\notin\mathcal F$, and suppose that the first variation of $c_-$ in the direction $v$ is zero and that that of $m_+$ or that of $b_+$ is zero. Then $u_+(v)=0$ or $t_+(v)=0$, and $\bar v\in W_{Z_-}$. The first summand of~\eqref{eq:Gminus} vanishes and the second one is nonnegative by Lemma~\ref{lem:conformal}. By Proposition~\ref{prop:definite}, $v=0$. This completes the proof of Theorem~\ref{thm:hyperbolic}(c).

\subsection{Global uniqueness}\label{sec:hypglobal}
For $k\in(-1,0)$ each end of $\rho\in\mathcal{QF}$ contains a unique surface of constant curvature $k$ that is isotopic to $S$, and the complement of the convex core is foliated by these surfaces~\cite{Lab91}. Let $I_k^\pm\in\Teich$ be the hyperbolic metrics that are homothetic to their first fundamental forms. Their third fundamental forms have constant curvature $k^*=k/(k+1)<0$. Let $h_k^+$ be the hyperbolic metric homothetic to the one of the upper surface. We fix $m_0\in\Teich$ and define $\beta_k^+\in\ML$ by $E_L^{\beta}(m_0)=h_k^+$ and $\beta=|k^*|^{1/2}\beta_k^+$, as in~\cite[Def.~4.1]{DS24}. By Thurston's earthquake theorem~\cite{Thu86} the map $h_k^+\mapsto\beta_k^+$ is a homeomorphism from $\Teich$ onto $\ML$.

\begin{lemma}\label{lem:approx}
The maps $(I_k^-,\beta_k^+)\colon\mathcal{QF}\to\Teich\times\ML$ and $(c_-,I_k^+)\colon\mathcal{QF}\to\Teich\times\Teich$ are homeomorphisms. For $k\to-1$ they converge, uniformly on compact sets, to $(m_-,b_+)$ and $(c_-,m_+)$.
\end{lemma}
\begin{proof}
The first statement follows from~\cite[Lemma~4.1]{CS22}, which says that $(I_k^-,h_k^+)$ and $(c_-,I_k^+)$ are homeomorphisms from $\mathcal{QF}$ onto $\Teich\times\Teich$. The convergence of $\beta_k^+$ is proved in~\cite[Lemmas~2.3 and~4.3]{DS24}, and that of $I_k^\pm$ is contained in~\cite[Thm.~2.7]{Mes23} and~\cite[Lemma~5.3]{DS26}. We include an argument for $I_k^\pm$. Let $\rho_j\to\rho$ in $\mathcal{QF}$ and $k_j\to-1$. We omit the sign $\pm$. The nearest point projection to a convex set does not increase lengths. For $-1<k_j<k_0<0$ the surfaces of curvature $k_0$ lie outside the convex set bounded by those of curvature $k_j$. Applied to the convex core and to this set, the projection shows for every closed curve $a$ and every fixed $k_0>k_j$ that
\[
L_a(m(\rho_j))\le|k_j|^{-1/2}L_a(I_{k_j}(\rho_j))\le|k_0|^{-1/2}L_a(I_{k_0}(\rho_j)).
\]
The right-hand side is bounded, since $I_{k_0}$ is continuous. Thus the metrics $I_{k_j}(\rho_j)$ stay in a compact subset of $\Teich$. Let $h$ be the limit of a subsequence. Then $L_a(h)\ge L_a(m(\rho))$ for all closed curves $a$. By a theorem of Thurston~\cite[Thm.~3.1]{Thu98}, for two different hyperbolic metrics $h$ and $h'$ on a closed surface there is a closed curve $a$ with $L_a(h')>L_a(h)$. Hence $h=m(\rho)$.
\end{proof}

\begin{lemma}[{\cite[Lemma~4.10]{DS26}}]\label{lem:fibre}
Let $X$ and $Y$ be connected manifolds of the same dimension and let $f_j\colon X\to Y$ be homeomorphisms that converge to a continuous map $f$ uniformly on compact sets. If a fibre of $f$ has an isolated point, then it consists of this point.
\end{lemma}
\begin{proof}
Let $p$ be an isolated point of $f^{-1}(q)$ and suppose that $f(p')=q$ for some $p'\ne p$. Choose a compact neighbourhood $B$ of $p$ that does not contain $p'$ and with $q\notin f(\partial B)$. Let $V$ be a connected neighbourhood of $q$ whose closure is compact and disjoint from $f(\partial B)$. For large $j$ the connected set $f_j^{-1}(V)$ contains $p$ and $p'$ and does not meet $\partial B$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hyperbolic}(a) and~(b)]
Consider $f=(m_-,b_+)$. If $b_+(\rho)=0$, then $\rho$ is Fuchsian, and it is determined by $m_-$. Let $\beta\ne0$ and suppose that a structure $\rho$ in the fibre over $(h,\beta)$ is not isolated in it. Then there are $\rho_j\to\rho$ in the fibre with $\rho_j\ne\rho$. In a chart we may assume that $(\rho_j-\rho)/|\rho_j-\rho|$ converges to a vector $v\ne0$. The maps $m_-$ and $b_+$ have tangent maps in the sense of~\cite[\S1 and Thm.~2]{Bon98}, and therefore the first variation of $(m_-,b_+)$ in the direction $v$ is zero. As $\rho\notin\mathcal F$, this contradicts~(c). Thus all points of the fibre are isolated, and by Lemmas~\ref{lem:approx} and~\ref{lem:fibre} the fibre has at most one point. Hence $f$ is injective. Its image is $\Teich\times\ML_{<\pi}$ by~\cite[Thm.~C]{Mes23}, and it is a homeomorphism onto the image by invariance of domain.

Let $f=(c_-,m_+)$. This map is of class $C^1$, and by~(c) its differential is an isomorphism on $\mathcal{QF}\setminus\mathcal F$. If a fibre contains a point of this set, then the point is isolated in the fibre, and the fibre has no other point by the two lemmas. The remaining fibres lie in $\mathcal F$, where $c_-$ is injective. Thus $f$ is injective. It is surjective by~\cite[Thm.~1.5]{CS22}, and again invariance of domain completes the proof.
\end{proof}

\begin{remark}\label{rem:adscompare}
For anti-de Sitter spacetimes the complex structure of $\mathcal R$ is replaced by a multiplication by an element $j$ with $j^2=1$. The form that corresponds to $G_\rho$ then satisfies $G(jv,jv)=-G(v,v)$, so that it is never definite, and the argument does not apply. The proof of Theorem~\ref{thm:mixeduniqueness} is different. Conversely, that proof uses the convexity of length functions and we do not know an analogue for quasi-Fuchsian manifolds.
\end{remark}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}